%% file: hadamard-matrix-recovery-v1.0.0/main.tex
\documentclass[11pt,letterpaper]{article}
\usepackage[hmargin=.9in,top=.88in,bottom=.85in,headheight=15pt,headsep=16pt,footskip=26pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,fancyhdr,xcolor,array,booktabs}
\usepackage[expansion=false]{microtype}
\ifdefined\pdfgentounicode\input{glyphtounicode}\pdfgentounicode=1\fi
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\definecolor{ink}{HTML}{174B67}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Polynomial-time recovery of Hadamard matrices from random erasures and sign flips},pdfauthor={Jeffery Kline}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\newcommand{\E}{\mathbb E}
\newcommand{\op}{\mathrm{op}}
\newcommand{\R}{\mathbb R}
\newcommand{\ip}[2]{\langle #1,#2\rangle}

\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\cK}{\mathcal K}

\newcommand{\one}{\mathbf 1}
\newtheorem{flipcor}{Corollary}
\newcommand{\paperpart}[2]{\renewcommand{\thesection}{#1}\section{#2}\label{part#1}}

\makeatletter\newcommand{\inlinetable}{\def\@captype{table}}\makeatother

\newcommand{\Lip}{\operatorname{Lip}}

\newcommand{\av}{\mathrm{av}}
\newcommand{\cH}{\mathcal H}
\newcommand{\abs}[1]{\lvert #1\rvert}

\newcommand{\Eav}{\mathop{\mathrm{av}}}
\newcommand{\tr}{\operatorname{tr}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Polynomial-time recovery of Hadamard matrices\\[4pt] from random erasures and sign flips\par}
\vspace{11pt}
{\large Jeffery Kline}\par
\vspace{5pt}
{\small\color{ink} Version 1.0.0 \enspace $\cdot$ \enspace 25 December 2026 \enspace $\cdot$ \enspace \href{https://doi.org/10.5281/zenodo.25633195}{doi:10.5281/zenodo.25633195}\\[2pt] First public release and DOI: 25 December 2026 (UTC)\par}
\end{center}
\begin{abstract}
A Hadamard matrix is a square matrix of signs with orthogonal rows. We give randomized polynomial-time algorithms for exact recovery of any fixed Hadamard matrix from $57.5\%$ random erasures or $14.257\%$ random sign flips. Earlier polynomial-time guarantees cover a vanishing fraction of erased or flipped entries. The flip decoder needs neither the locations of the errors nor the flip rate. Both guarantees hold when entries are corrupted independently at a common rate or a prescribed number of entries are chosen uniformly. As the order $n$ grows, the probability of success tends to one uniformly over the original matrix.

Both algorithms alternate spectral estimates, which use orthogonality, with entrywise estimates, which use the sign constraint. We prove a joint Gaussian limit for a basis of scores generated by repeated use of the same observations. For flips, a small average error can hide a completely wrong row. Under independent corruption, an expansion into diagrams of squares shows that any fixed mean-one polynomial score built from the algorithms' spectral and entrywise steps has bias $O(n^{1/4})$ in Frobenius norm. Combining this bound with control of fluctuations along rows and columns gives a linear objective whose unique maximizer over a convex relaxation is the original matrix. Parts of the proofs are formalized in Lean~4: this bias bound, including its expansion into diagrams, and several algebraic and numerical steps of other proofs.

Both algorithms achieve exact recovery at every fixed corruption rate below the corresponding threshold for vanishing average error in two classes of fixed estimators. For erasures at or above the threshold rate, with at least a $(\log n)^{-K}$ fraction of entries observed for some fixed $K$, we also prove lower bounds on the squared error and on the sign errors of direct rounding for scores built from the same entrywise and matrix products, of slowly growing degree, even when their scalar coefficients and a final row and column fit are chosen after seeing the data. The optimal rates for polynomial-time recovery remain open.
\end{abstract}

\section*{Introduction}
\addcontentsline{toc}{section}{Introduction}
A real Hadamard matrix of order $n$ is an $n\times n$ matrix $H$ with entries $\pm1$ and $HH^\top=nI$. Suppose we receive a damaged copy of $H$ and want to restore $H$ exactly with a randomized polynomial-time algorithm. We give algorithms for two kinds of damage. An \emph{erasure} deletes an entry and tells us which one; a \emph{flip} reverses a sign and leaves no mark. In both cases the damaged positions are random, $H$ is fixed before the damage, and the output must equal $H$ at every position. Throughout we report the fraction of entries corrupted, so $57.5\%$ erased leaves $42.5\%$ observed, and $14.257\%$ flipped means that $14.257\%$ of the received signs are wrong.

The two kinds of damage pose different problems. The erasure decoder knows where its observations are reliable, whereas the flip decoder receives a full sign matrix and must decide which signs to trust. Both decoders nevertheless use the same two properties of $H$: its rows are orthogonal, and its entries are signs. No distribution on $H$, construction of $H$ or symmetry assumption enters either guarantee. The table lists the two results and the final correction step of each decoder.

\begin{center}\small
\begin{tabular}{@{}llll@{}}
\toprule
Fraction corrupted & Locations & Final correction & Guarantee\\\midrule
$57.5\%$ erased & known & reserved observations & Theorem~\ref{thm:recovery}\\
$14.257\%$ flipped & hidden & convex optimization & Theorem~\ref{thm:main}\\
\bottomrule
\end{tabular}
\end{center}

Earlier work treats two separate questions: when the damaged copy determines $H$, and whether $H$ can be found in polynomial time. On the first question, a random sample of $O(n^2/\log n)$ entries determines a fixed Hadamard matrix with high probability~\cite{unique}, and the same work gives uniqueness of the nearest Hadamard matrix under independent flips of probability at most $1/2-\sqrt{2C/\log n}$ for an absolute constant $C$~\cite[Remark~1.8]{unique}. These counting arguments leave the running time open. On the second question, the earlier polynomial-time guarantees cover a vanishing fraction of damaged entries: inversion handles $O(n^2/\log n)$ random erasures~\cite{geometric}, and a cubic score handles independent flips of probability at most $c/\log n$~\cite{kol}. When the damage is arbitrary rather than random, a deterministic test recovers the matrix from fewer than $n/2$ flips~\cite{kolrad}.

Our decoders handle a constant fraction of damaged entries by alternating spectral and entrywise steps, and the iterations reuse the same observations. Each iteration modifies the singular values of the current estimate, then estimates each sign from the resulting entry and the original observation. Both steps remove the component along the incoming error. Because the iterations read the same random array, the correlations between iterations matter throughout the proof. Theorem~\ref{thm:joint} describes the joint empirical law of a basis of scores from the same random array. For the chosen spectral steps, multiplying by the true signs gives a limiting scalar channel $1+\sqrt{s}\,G$ with $G$ standard normal, so the design of the next step reduces to a one-dimensional calculation.

A small average error is not yet exact recovery, which requires every entry to be correct, and here the two problems differ. For erasures we can reserve correct observations to repair a small global error. For flips the same strategy runs into a difficulty: even if the mean squared error is small, the score can be unreliable on whole rows. We instead maximize the inner product of the score with a matrix whose entries have magnitude at most one and whose operator norm is at most $\sqrt n$. Every competing matrix defines, through its difference from $H$, a direction of total absolute mass one, and Lemma~\ref{geom} bounds the Frobenius norm of that direction by $\sqrt{3/n}$. Consequently a bias of Frobenius norm $o(\sqrt n)$ has negligible effect on \emph{every} comparison.

Theorem~\ref{mom} gives a stronger bias bound, $O(n^{1/4})$. It expands the full polynomial program into products indexed by squares and estimates the sum of the squared biases over all positions. A bound on this sum still allows individual positions to remain exceptional. The fluctuations need separate treatment: we estimate the quality of entire rows and columns and use a second score on the few unreliable lines. Together these steps give a positive objective margin large enough for approximate convex optimization followed by rounding.

The corruption rates $57.5\%$ and $14.257\%$ lie below thresholds that come from optimizing average error over estimators of fixed size, and we prove matching lower bounds within those classes, including estimators with memory. The same square expansion lets us study a separate class of erasure estimators in which the degree grows and the coefficients can be fitted to the observations. These bounds help explain the difficulty of recovering from a vanishing observation density, but they leave room for other polynomial-time algorithms.

\section*{Exact recovery for arbitrary Hadamard matrices}
\addcontentsline{toc}{section}{Exact recovery for arbitrary Hadamard matrices}
The introduction described the two recovery problems informally; this section states the two recovery theorems precisely. Let $\mathcal H_n$ be the set of real $n\times n$ sign matrices satisfying $HH^\top=nI$. We take limits through orders for which $\mathcal H_n$ is nonempty. The target $H\in\mathcal H_n$ is chosen before the observations are generated, and the output must agree with $H$ at every labelled position. A uniform corruption fraction $f$ means a uniformly random set of $\lfloor f n^2\rfloor$ cells.

In the erasure problem the locations of the missing entries are known. We delete $57.5\%$ of the entries uniformly at random, and the remaining $42.5\%$ are correct.

\begin{theorem}[Random erasures]\label{thm:recovery}
There is a randomized algorithm of polynomial bit complexity such that
\[
 \sup_{H\in\mathcal H_n}\Pr\{\widehat H\ne H\}=o(1)
\]
when the observations form a uniform sample without replacement of $\lfloor17n^2/40\rfloor$ cells, or when each cell is observed independently with probability $17/40$. More generally, such an algorithm exists for each fixed density $\beta>p_*$ up to one, where $p_*$ is defined in Part B, equation~(1).
\end{theorem}

The erasure model counts deletions and the theorem counts observations: deleting $\lfloor23n^2/40\rfloor$ entries leaves $\lceil17n^2/40\rceil$. If necessary we discard one uniformly chosen observation to obtain the sample in the theorem, and sampling its index with $O(\log n)$ random bits to total variation error $o(1)$ suffices. Part R gives a simpler proof at density $3/7$.

In the flip problem the locations of the wrong signs are hidden. We receive the entire array $Y=H\circ(\one-2M)$, where $\circ$ denotes entrywise multiplication, $\one$ is the all-ones matrix and $M$ is the hidden flip mask. We write $\ip AB=\operatorname{tr}(A^\top B)$ and use $\norm{\cdot}_1,\norm{\cdot}_{\max}$ for the sum and maximum of absolute entries.

\begin{theorem}[Random sign flips]\label{thm:main}
Let $r_{\rm B}=(1-\sqrt{q_{\rm B}})/2$, with $q_{\rm B}$ as in Theorem~\ref{thm:channels}. One randomized polynomial bit-time algorithm, given only $Y$, has
\[
 \sup_{H\in\mathcal H_n}\Pr\{\widehat H\ne H\}=o(1)
\]
uniformly over the following two models for each fixed $0\le r_0<r_{\rm B}$.
\begin{itemize}
\item The entries of $M$ are independent Bernoulli variables of common probability $r\le r_0$.
\item The support of $M$ is uniform among all sets of $k$ cells, for any integer $0\le k\le r_0 n^2$.
\end{itemize}
The same algorithm works for every such $r_0$ and takes only the corrupted signs as input.
\end{theorem}

To make the threshold concrete, the enclosure $.510\le q_{\rm B}\le .511$ gives
\[
 .14257 < (1-\sqrt{.511})/2\le r_{\rm B}\le (1-\sqrt{.510})/2<.14293 .
\]
In particular the theorem covers $14.257\%$. A separate rational calculation in Part V, Section~\ref{ten}, gives a short initial sequence of estimates at $10\%$ without the numerical enclosure or the general existence argument for that sequence.

The final correction of the flip decoder is convex optimization, and a margin condition explains why optimization can recover the exact signs. Define
\[
   \cK=\{A\in\R^{n\times n}:\norm{A}_{\max}\le 1,\ \norm A_{\op}\le\sqrt n\}.
\]
The algorithm generates a list of scores, and with high probability one score $C$ satisfies $\ip C{H-A}\ge .01\norm{H-A}_1$ for every $A\in\cK$. A feasible maximizer to additive error $.0002$ then has total absolute error at most $.02$, so rounding every entry recovers $H$. A reserved validation report selects among the candidates. The time guarantee is asymptotic: the degree bounds and required orders in the proof are too large for practical use.

\section*{From estimation to exact recovery}
\addcontentsline{toc}{section}{From estimation to exact recovery}
The thresholds $p_*$ and $r_{\rm B}$ in the two recovery theorems come from optimizing average error over fixed estimators, which we now describe. For the next result let $O$ be the mask of independent observations, with $0<p<1$. For erasures we consider two classes of estimators. Both start from $O\circ H$, and both allow finite memory and restriction to the observed and missing sets. They differ in the operations they allow. Part B allows odd entrywise products and alternating matrix products, with prescribed caps on inputs. Part L allows odd Lipschitz entry functions, odd Lipschitz singular value maps and alternating products of bounded spectral transforms. The exact gate definitions in those parts apply throughout. A sign decision keeps the observed signs and takes the sign of the score elsewhere, and the limiting distribution of its score on missing cells must give zero mass to zero.

\begin{theorem}[Optimal errors for fixed estimators]\label{thm:risk}
For each fixed estimator the mean squared error per cell has a deterministic limit in probability, uniformly over $H$. So does the fraction of sign errors for regular decisions. In either class let $D(p)$ and $L(p)$ be the respective infima of these limits. The two classes give the same pair. There is a threshold
\[
 0.42480\le p_*\le 0.42499
\]
such that both infima are positive for $p\le p_*$ and both vanish for $p>p_*$. For $0<p\le0.42480$,
\[
 D(p)\ge 0.36976366,\qquad L(p)>0.136 .
\]
Part D gives the exact formulas at all densities in $(0,1)$.
\end{theorem}

Two remarks help in reading the theorem. First, the sign bound counts errors on the entire grid, so at $p=0.42480$ the conditional error rate among missing signs exceeds $0.136/0.5752$, or 23.6\%. Second, the order of optimization matters. Theorem~\ref{thm:risk} takes the limit for each fixed estimator before optimizing, whereas Theorem~\ref{thm:recovery} uses a growing list of candidates, correction and validation.

Independent flips at a common rate show a transition of the same kind. For this model the fixed estimators start with the posterior scores of Part N. Denote the transition for arbitrarily small limiting error by $r_{\rm B}=(1-\sqrt{q_{\rm B}})/2$, where $q_{\rm B}$ is defined in Theorem~\ref{thm:channels}: both error infima vanish for $r<r_{\rm B}$ and are positive for $r_{\rm B}\le r<1/2$. We prove
\[
 \frac{1-\sqrt{.511}}2 \le r_{\rm B}\le \frac{1-\sqrt{.510}}2 .
\]
The resulting transition lies between $14.257\%$ and $14.293\%$. Part N compares observation channels more broadly. At equal mean squared reliability, erasures give the smallest attainable limiting squared error and flips give the largest. Part N also bounds the transition for additive Gaussian noise.

The estimators so far are fixed. Theorem~\ref{lower} also gives lower bounds when the data choose the coefficients. It treats erasures and uncapped polynomial scores built from the same two products, and it permits data-dependent scalar coefficients throughout and an additive row and column fit at the output. For $(\log n)^{-K}\le p\le p_*$ and degree $d=o(\log n/\log\log n)$, the squared error is at least $D(p)-o(1)$ with high probability, simultaneously for all these choices. As $p\to0$ the best error for $d\ge4$ is $1-p-p^3+O(p^4)$, and a single cubic matrix product accounts for the leading improvement over filling the blanks with zero. For $d=o(\log n/(\log\log n)^2)$ a separate argument rules out exact recovery by direct rounding, even for arbitrarily small scores. These lower bounds leave open what subsequent error correction or convex optimization can achieve.

\section*{How the erasure decoder works}
\addcontentsline{toc}{section}{How the erasure decoder works}
This section describes the erasure decoder. It starts from an unbiased array, alternates matrix steps that exploit orthogonality with entry steps that exploit the signs, and ends by correcting and checking its estimate. At density $17/40$ the decoder first generates a mask of density $p=0.424995$ for estimation. The difference of $0.000005$ pays for all later observations, and Part R, Section~4 shows how to generate all the masks jointly from the available data.

\paragraph{Start with an unbiased array.}
Fill missing cells with zero and rescale the observed signs to get $X_0=O\circ H/p$. In coordinates relative to the true signs, the entries of $X_0$ are independent with mean one and variance $(1-p)/p$. Only the proof uses those coordinates.

\paragraph{Exploit orthogonality.}
A matrix step takes a linear combination of $X(X^\top X/n)^i$; a cubic step, for example, uses the two arrays $X$ and $XX^\top X/n$. Such a step changes the singular values while retaining the singular vectors. Its coefficients enforce unit signal and zero projection on the incoming error. After this correction, the empirical law of the entries multiplied by the true signs is that of $1+\sqrt{s}\,G$ in the limit, where $G$ is standard normal and independent of the observation indicator. The calculation makes no assertion that successive Gaussian variables are independent.

\paragraph{Exploit the signs.}
An entry step uses an odd polynomial to estimate a missing sign from that Gaussian channel, while the known signs are available on the other branch. Again we remove the incoming error component and normalize, which gives the input to the next matrix step. Two ordinary least squares calculations determine the variance update
\[
  v \ \xrightarrow{\ \text{matrix degree }2d+1\ }\ s_d(v)
  \ \xrightarrow{\ \text{entry degree }2k+1\ }\ w_k(s_d(v),p).
\]
If at every positive variance some pair of degrees lowers the variance, finitely many steps reach any fixed positive tolerance. The converse takes more work: Part B shows that a variance where every pair fails to improve also bounds what a program with memory can do. Extra input directions can be projected away in one calculation and averaged out in the other.

\paragraph{Correct and check.}
Round the estimate, then use independent observations to correct it. Three independent estimates $Y_1,Y_2,Y_3$ of $U=H/\sqrt n$ give the update
\[
 Y_1+Y_3-Y_1Y_2^\top Y_3 .
\]
Expanding about $U$ cancels the linear errors of the two outside factors, and the remaining middle error is spread across the grid. Part A bounds the probability that rounding fails, including the case of a few badly estimated rows and columns. Finally, check exact orthogonality and the reserved validation entries.

\paragraph{What the computations certify.}
For the simpler $3/7$ theorem, 71 rational updates at internal density $0.428$ suffice to enter a regime where a cubic estimate works. For $17/40$, the 480 comparisons of Part F bound the optimal variance map and certify existence of suitable finite degrees. These are asymptotic certificates; they give no useful estimate of a practical matrix order.

\section*{Relation to earlier work}
\addcontentsline{toc}{section}{Relation to earlier work}
This section places the results among earlier work, first on Hadamard recovery and then on convex decoding, denoising, lower bounds and universality.

For random erasures, Kline~\cite[Theorem 1]{geometric} recovers a Hadamard matrix from $O(n^2/\log n)$ uniformly random erasures with one inversion and thresholding at $1/2$. The present proofs do not use that theorem. A note in Kolpakov's repository~\cite{kol} proves that rounding $(2n-1)X-XX^\top X$ corrects independent sign flips of probability at most $c/\log n$ with high probability, uniformly over the original Hadamard matrix. This also gives a decoder for independent erasures of probability $r\le 2c/\log n$: fill each blank with an independent fair sign, and the resulting signs differ from the target independently with probability $r/2$. Corollary~\ref{cor:flip} analyzes the same score at fixed flip rates. Theorem~\ref{thm:main} uses a sequence of spectral and entrywise estimates followed by convex optimization.

Other work treats errors in arbitrary positions and the uniqueness of the target. For fewer than $n$ arbitrary erasures, \cite[Proposition 5.2]{stuck} gives polynomial-time unique decoding. With at most $cn$ erasures, $c\ge1$, the same work bounds the list size and gives a deterministic listing algorithm in time $2^{20c^2}n^{O(1)}$~\cite[Theorem 5.5 and Proposition 5.6]{stuck}. For sign errors, a note in Kolpakov's repository~\cite{kolrad} gives a deterministic polynomial-time decoder for fewer than $n/2$ flips in arbitrary positions and shows that this radius is sharp for labelled matrices. For random samples, $O(n^2/\log n)$ \emph{observations} already determine a fixed target with high probability~\cite{unique}, but that counting argument leaves the running time open.

Other authors have studied algorithms that search for or complete Hadamard matrices. Arag\'on Artacho, Borwein and Tam~\cite[Proposition 4.4 and Remark 4.6]{dr} search for Hadamard matrices with orthogonality and sign projections and remark that completion with known entries fits the same framework. Peres et al.~\cite{peres} train equivariant networks for erased entries. Lv and Xiao~\cite[Section 5.4]{lvx} test a penalty method for completion. Their success criterion measures numerical orthogonality. Here recovery requires equality to the original labelled matrix.

Convex programs also decode in other settings. Linear programming decodes a constant fraction of arbitrary errors in random real codes~\cite{ct}, and principal component pursuit removes a constant fraction of corrupted entries from low-rank matrices~\cite{rpca}; see also the deterministic recovery conditions of~\cite{cspw}. Semidefinite programs recover a rank-one sign matrix $xx^\top$ exactly from noisy observations of its entries in $\mathbb Z_2$ synchronization and community detection~\cite{bandeira,abh}. In contrast, the target in Part V has full rank, and the constraint set uses only the entry bound and the operator norm that every Hadamard matrix satisfies.

Removing the incoming noise direction has precedents in orthogonal approximate message passing~\cite{mp}. He et al.~\cite[Conjecture 1]{he} conjecture Gaussian state evolution for alternating entrywise and spectral denoising of rotationally invariant signals in independent additive noise, and Kline~\cite{ged} proved this conjecture. Our normalization to unit signal changes their extrinsic variance $\Phi=(1/e-1/v)^{-1}$ to $\Phi/(1-\Phi)$ in the matrix step. The corresponding Gaussian spectral calculation is related to~\cite{troiani,sem}.

Lower bounds for first-order methods in Gaussian models~\cite{cmw} and fixed-budget optimality in spiked models~\cite{dlm} are precedents for optimizing over algorithms with memory. Schramm and Wein~\cite{schw} and Montanari and Wein~\cite{monw} give lower bounds on the mean squared error of every polynomial of a given degree in planted signal-plus-noise models with random signals. Theorem~\ref{lower} differs in three ways: the target is fixed and deterministic, the scores are built only from the entrywise and matrix products used here, and their scalar coefficients and final row and column fit may depend on the data.

Our treatment of repeated observations relates to earlier universality results, which include semi-random designs~\cite{dls}, tensor networks~\cite{wzf} and nonseparable functions including spectral maps~\cite{lwf}. Speicher and Wendel~\cite{sw} study entrywise functions under orthogonal invariance. Jones and Pesenti~\cite{jp} and Gorini et al.~\cite{gjkp} use diagrams with two free indices. Here two evolving matrices in a product may depend on the same cell mask, and Parts T and C control both matrix and entrywise multiplication for each fixed Hadamard target, without averaging over its choice.

\section*{Guide to the proof}
\addcontentsline{toc}{section}{Guide to the proof}
The proofs are divided into Parts, listed with their page numbers in the table at the end of this section.

The common calculation is in Parts T and C, which give the tensor estimates and the multiplication rules. For erasures, Part R illustrates the descent, correction and validation at observation density $3/7$, Part A supplies the correction estimate, and Parts B and F give the sharper density $17/40$. Parts D and L determine the limiting risks, and Part N extends the comparison to noisy observations.

For exact recovery from flips, Part S proves the square expansion independently of the threshold calculation. Part V identifies its constants using Part C, constructs a polynomial path from Part N and proves the objective margin. Its last section implements the decoder with two validation steps and conditions on the count of flips. For a route through the numerical calculation at $10\%$, start with the four pairs in Section~\ref{ten} of Part V.

The lower bounds beyond fixed programs are in Part G, which uses the quantitative estimates of Part S and the formal projections of Parts B, D and F. It first treats squared loss and then direct sign decisions, and it is independent of the convex optimization argument.

\medskip
\noindent Sections are numbered within each part. Equation numbers in Parts T through N are also local.
\begin{center}\small
\begin{tabular}{@{}llr@{}}
\toprule
Part & Purpose & Page\\\midrule
T & Bounds for contractions of deterministic tensors & \pageref{partT}\\
C & Joint entry law (Theorem~\ref{thm:joint}) and multiplication rules & \pageref{partC}\\
R & Direct decoder, bit complexity and validation & \pageref{partR}\\
B & Variance threshold and lower bound with memory & \pageref{partB}\\
F & Numerical bounds and proof of Theorem~\ref{thm:recovery} & \pageref{partF}\\
D & Formulas for squared and sign errors & \pageref{partD}\\
L & Lipschitz approximation and completion of Theorem~\ref{thm:risk} & \pageref{partL}\\
A & Proof of the correction estimate & \pageref{partA}\\
N & Noisy observations (Theorem~\ref{thm:channels}, Corollary~\ref{cor:gauss}) & \pageref{partN}\\
 & One cubic step under sign flips & \pageref{sec:flips}\\
S & Squares and the bias of polynomial scores (Theorem~\ref{mom}) & \pageref{partS}\\
V & Convex objective and proof of Theorem~\ref{thm:main} & \pageref{partV}\\
G & Adaptive erasure scores of growing degree (Theorem~\ref{lower}) & \pageref{partG}\\
\bottomrule
\end{tabular}
\end{center}

\paperpart{T}{Coefficient tensors for the two products}

All trees here have fixed finite size. A negligible scalar means $O(n^{-\delta})$ for some $\delta>0$ depending on the fixed trees, uniformly in the real sign Hadamard $H=\sqrt n\,U$. The exponent may decrease in a finite induction.

\subsection*{Objects and claims}

A tensor is a physical array indexed by two output ports $i,j$, each ranging over $[n]$, whose entries are vectors in a tensor power of $\mathbb R^{n^2}$, one factor per leaf. All products of entries at disjoint subtrees are tensor products. Leaves always carry whole cells, never permute the two coordinates within a leaf.

\begin{itemize}
\item A B atom is the leaf $B_{ij}=e_{ij}$, or, with $k\ge2$, an unordered product of factors $P^a$ at the same cell, $B_{ij}=H_{ij}^{k-1}\bigotimes_{a=1}^k P^a_{ij}$. Factors are A words and at most one leaf.
\item An oriented string of B atoms is
\[
 n^{-(l-1)/2}U\prod_{t=1}^l (U^\top B_t)^{s_t},                         \tag{1}
\]
where $+$ means unchanged and $-$ means transpose on physical indices. An A word has $l\ge2$, or $l=1$ and negative orientation. The positive singleton is a B atom.
\end{itemize}

For two tensors of equal leaf count choose a bijection of the leaves. Write $G_{ij,ab}$ for the resulting inner product of their rows of coefficients at cells $ij,ab$. An isomorphism must preserve all oriented orders in A and match the unordered factors in B recursively. For isomorphisms $G$ is exactly the identity, since every tensor has orthonormal output rows. This follows inductively from the product at B and the following form of (1). Treat a positive atom as traversed from first to second port and a negative one from second to first. Between successive traversed atoms place an orthogonal matrix divided by $\sqrt n$, the matrix being $U^\top$ for $++$, $U$ for $--$ and identity for opposite signs. The two exterior matrices are identity at positive ends and $U$ at negative ends (left and right multiplication). Thus a free internal link in a squared norm gives $\|U\|_F^2/n$ or $\|I\|_F^2/n$, both one.

We prove the following simultaneously.

\textbf{A comparison.} For A words, outside isomorphisms,
\[
 n^{-2}\sum_{ij}|G_{ij,\pi(i)\sigma(j)}|
 \quad\text{and}\quad n^{-2}\sum_{ij}|G_{ij,\sigma(j)\pi(i)}|              \tag{2}
\]
are negligible for all permutations $\pi,\sigma$. For isomorphisms the swapped average is also negligible by the identity formula.

\textbf{B comparison.} For B atoms subtract the identity from $G$ if the matching is an isomorphism, and denote the result by $E$. Its inner products divided by $n^2$ with both types of arrays
\[
 T_{ia}S_{jb},\qquad T_{ib}S_{ja}                                     \tag{3}
\]
are negligible for arbitrary real contractions $T,S$ in operator norm. Row and column indices of this $n^2$ square array are $ij,ab$. Moreover $E$ splits as a matrix with negligible Frobenius norm divided by $n$, and a matrix with absolute row and column sums bounded by two, with (3) negligible separately for each.

\subsection{Bounds under reshaping}

Regard any split of all indices into left and right as a matrix, grouping entire leaves. Use operator norm. In addition to orthonormal output rows we need three bounds.

\begin{enumerate}
\item With both ports on one side and a nonempty set of leaves opposite, the bound is one.
\item With one port on each side the bound is $\sqrt n$. For B with leaves on both sides the bound improves to one.
\item For A with the two output indices fixed to specified values, every split with leaves on both sides has bound $1/\sqrt n$.
\end{enumerate}

Here and below, a statement about a split applies in either direction. For a single leaf the assertions follow directly. For a composite B the first assertion follows by retaining a factor with a leaf opposite the ports. In each row at fixed cell the other factors, each a unit vector, have operator norm at most one. Explicitly, for a vector on the opposite leaves the sum of squared output norms is bounded by applying the retained factor separately for each cell and the identity on the other opposite leaves, then summing over cells. This is the square of the norm of that factor's reshaping tensored with identity, applied to the vector, at most its squared norm. Without splitting any leaves the second assertion follows by orthonormality.

For a mixed B (leaves on both sides), with ports separate, view the array as $n$ by $n$ blocks. A factor with leaves on both sides has block norm at most $1/\sqrt n$ by assertion 3 on smaller A words. Two such factors suffice by the crude $n$ times maximal block norm. A whole factor on the left gives orthogonal output ranges within any block row for different block columns. A whole factor on the right gives orthogonal input subspaces within each block column. Both together suffice with block norm one. With one of these orthogonalities and a mixed factor one loses at most $\sqrt n$ against maximal block norm, also enough. The scalar signs do not affect these estimates.

For a string write L or R at an atom with all its leaves left or right, and M at a mixed atom. Choose opposite sides for the two ports on each internal link. Operator norms then multiply with a cost $n^{-1/2}$ per link. Indeed a directed line with its edges individually oriented by these choices has no directed cycles, so these maps compose in a topological order, with identities on the unused legs. Count costs in powers of $\sqrt n$. A pure atom costs one exponent per port placed on the same side as its leaves (zero, one or two by orthonormality). A mixed one costs zero whatever the two ports by the B bounds. A fixed exterior port costs zero in these rules, also after contracting with any unit vector there. The latter follows for pure atoms from orthonormality and for mixed atoms by the unpinned estimates. Minimize each link separately. After its normalization an internal link costs zero for LL or RR, and saves one exponent for every other combination. A free exterior port contributes one only for a pure atom on its side.

Consequently with both ports left and at least one right leaf the total exponent is at most zero. Each contributing end must encounter a saving before reaching a right leaf, with distinct links for two contributing ends. For split ports the total is at most one. With both ports fixed and leaves split, a string of length at least two has a saving on some link. This proves the three claims except assertion 3 for a negative singleton.

There both pins are rotated into flat vectors. If leaves split, choose two distinct factors with a left leaf in the first and a right leaf in the second. This is possible since there are at least two factors. Group the remaining factors with either of them. Writing the blocks of the two groups as $P_x,Q_x$ for cells $x$, the two-pinned matrix is
\[
 n^{-1}\sum_x \pm P_x\otimes Q_x .
\]
Its norm is at most $1/n$ by the row-times-column factorization, since $\|\sum P_xP_x^\top\|,\|\sum Q_x^\top Q_x\|\le1$ by assertion 1 for the factors with a leaf on the indicated side (and the same argument retaining a factor for each group). Indeed stack $I\otimes Q_x$ vertically and $P_x\otimes I$ horizontally, putting the signs on one side. This proves even the stronger $1/n$ here.

\subsection{B comparison assuming A comparison for the factors}

A leaf can only be compared with a leaf. For composites draw the bipartite graph of the two lists of factors, one edge for each nonempty intersection under the leaf matching. A multiple-leaf intersection is a single edge carrying all these leaves.

If a component contains a simple path of three edges, contract the two endpoint factors of the first edge of this path along their full common set. Denote the result by $D_{x,y}$ at the two physical output cells $x,y$. Then
\[
 \sum_{x,y}\|D_{x,y}\|_F^2\le n^2 .
\]
This is matrix multiplication on the common leaves, with one side's operator norm at most one by assertion 1 and the other side's Frobenius norm $n$. The contraction of the rest, leaving the dangling leaves open, has norm at most $1/\sqrt n$ at fixed $x,y$. Indeed first contract the third edge of the path. Its nearer endpoint has a leaf on the second edge, hence is mixed and has the pinned saving in assertion 3. The other factor has norm one. Combining subgraphs by contracting all their common edges never increases the product of Frobenius norms. Cauchy now gives negligible normalized Frobenius norm of $G$.

Otherwise components are stars or single edges. A star with two or more edges gives a scalar of magnitude at most $1/\sqrt n$ by splitting its center at fixed pins. If such a star occurs there must be another component since both sides have at least two factors. For that other component the overlap over cells $x,y$ has squared sum at most $n^2$, since on each side the tensor product at the same cell has orthonormal rows. Again we get negligible normalized Frobenius norm.

When all edges are single matched components, $G$ is the entrywise product of at least two cross Grams of contractions, up to signs. Its absolute row and column sums are at most one by Cauchy. For a nonisomorphism let $G_1$ be any mismatched factor. This is either a mismatched A comparison or a leaf versus a negative singleton on a leaf in either order. In the latter case the entries are $U_{ib}U_{aj}$ or those of the transposed cross Gram, of absolute value $1/n$, so both bounds in (2) still hold. In testing (3), bound the product of the other factors in Frobenius norm by $n$. The squared norm of $G_1$ multiplied entrywise by the test array, divided by $n^2$, is negligible by (2). In fact squared entries of each contraction form a doubly substochastic matrix. Complete the deficits to doubly stochastic and use a convex combination of permutations, or the bipartite matching theorem. Squared Gram entries are bounded by their absolute values. This proves (3) and its stated decomposition. For an isomorphism subtraction is exact.

\subsection{A comparison across internal cuts}

For a swapped matching reverse the second string, exchanging its traversal ports, so its left pin now corresponds to the first string's left pin. Equivalently take its physical transpose. We compare the resulting arrays in corresponding external positions, permitting a separate arbitrary permutation at each end.

Fix an internal link of the first string and partition the leaves into a prefix and a suffix there. If the second string has length at least two, this must induce an identical prefix cut on it, or (2) is negligible. To see this, leave the first port free on the prefix side and fix the other one. The first array reshaped over this cut has rank at most $n$, Frobenius norm $\sqrt n$, thus nuclear norm at most $n$. The second has operator norm at most $1/\sqrt n$ if the left free port gives total exponent at most $-1$ in Section~1. We can instead free the right port on the suffix side and fix the first. In either estimate arbitrary signs depending on the free label (for this fixed other label) and its permutation preserve operator norm. Duality then gives a bound $\sqrt n$ for the sum of absolute overlaps over the free label, as desired.

For clarity, let $b$ count saving links in the second string. The two exponents for these choices are $\mathbf1_{\text{first atom L}}-b$ and $\mathbf1_{\text{last atom R}}-b$. Since the split is nontrivial, $b\ge1$. Unless $b=1$ and the first and last atoms are L and R respectively, some choice works. In that exception there is exactly one transition from L to R with no mixed atom. This is the required prefix cut.

If the second string is a negative singleton, the two-pinned estimate $1/n$ in Section~1 against the rank-$n$ first string at both pins fixed gives $1/\sqrt n$ pointwise. Interchange the strings as necessary. Thus for two nonsingletons all cuts must agree in both directions. Their ordered lists of leaf sets coincide.

\subsection{Matched strings and the negative singleton}

For aligned strings of length at least two, their overlap is a chain of the B cross Grams, one per position. Replace each by the cell identity for isomorphisms or zero otherwise. The error in (2) is negligible. Here are the details so the absolute values at the endpoints are accounted for.

\paragraph{Transferring a boundary matrix.}
Read the two strings from either end. At a paired position write $i,a$ for the two ports facing the starting end and $j,b$ for the two ports facing the far end. Write $K_{ij,ab}$ for the cross Gram in this order. Each of the two pairs of ports may have been reversed relative to the physical order. As an $n^2$ by $n^2$ matrix, $K$ is a contraction by the two row isometries, since a port reversal permutes its rows or columns. The same bound holds for each proposed replacement.

The transfer across one paired position and the transfer across one pair of links are respectively
\[
 {\cal T}_K(A)_{jb}=\sum_{i,a} A_{ia}K_{ij,ab},
 \qquad {\cal L}(A)=n^{-1}P^\top A Q
\]
for orthogonal $P,Q$ determined by the links. Write $\|\cdot\|_*$ for the sum of singular values. Then
\[
 \|{\cal T}_K(A)\|_{\rm op}\le \|A\|_*\le n\|A\|_{\rm op}.
\]
Indeed for $A=uv^\top$ and unit $u,v,x,y$, testing the output against $x,y$ gives the pairing of $K$ with $u\otimes x$ and $v\otimes y$, of magnitude at most one. Sum over a singular value decomposition. Each link pair divides both norms by $n$. The same estimates hold reading backwards.

\paragraph{Testing one error.}
Telescope the replacements. Fix the position of the error $E$ in a term and start at an end different from that position, possible since the length is at least two. Fix the external label there and its mate. The initial matrix is the outer product of the two exterior unit vectors, of trace norm one. Thus the first position produces operator norm at most one. The following link pair reduces it to at most $1/n$. Each further position followed by its link pair preserves this last bound. Consequently the boundary matrix arriving at $E$ from the fixed end has the form $A/n$ with $\|A\|_{\rm op}\le1$.

At the other end sum the free label against its matched label with arbitrary signs, which may depend on the fixed label. The boundary matrix is a signed permutation between two orthogonal exterior transformations, hence a contraction. If this end is already the error position, use that matrix directly. Otherwise each position followed by its link pair still gives a contraction. Call the arriving matrix $D$. The signed sum for the telescoping term is therefore
\[
 n^{-1}\sum_{ijab} E_{ij,ab} A_{ia}D_{jb},
\]
in traversal coordinates. In physical coordinates this is one of the two tests in (3), allowing transposes and exchange of the test matrices. Thus it is $O(n^{1-\delta})$ for some $\delta>0$, uniformly in the fixed label and the signs. Choose the signs of the individual overlaps of this term to sum their absolute values. Summing over the $n$ fixed labels and dividing by $n^2$ proves the required saving. There are only finitely many terms.

\paragraph{Evaluating the identity chain.}
A zero replacement kills the term. For a cell identity there are exactly two transfers, depending on whether the traversals use the same physical port first.
\[
 \delta_{ia}\delta_{jb}\quad A\mapsto(\operatorname{tr}A)I,\qquad
 \delta_{ib}\delta_{ja}\quad A\mapsto A^\top .
\]
For a pointwise bound fix both exterior labels and both mates. If the second transfer occurs, read from an end such that at least one link follows a chosen occurrence. Start with trace norm one. A trace transfer followed by a link pair leaves trace norm at most $|\operatorname{tr} A|\le\|A\|_*$. A transpose transfer followed by a link pair divides trace norm by $n$. Hence the matrix before the last position has trace norm at most $1/n$. That position produces operator norm at most $1/n$, and testing on the final exterior unit vectors gives the same pointwise bound.

If all directions agree, the paired links are identical. Each interior trace transfer followed by a link pair sends $A$ to $(\operatorname{tr} A)I/n$. Its trace is unchanged. The resulting scalar is the product of the two exterior vector inner products. With unswapped pins this is the cell delta for an isomorphism. For a reversed second string with agreeing traversal directions, the original exterior conventions are complementary at each end. Indeed reversal toggles the orientation while interchanging left and right, and reverses each internal link by transposition. Each exterior inner product then has magnitude $1/\sqrt n$ by flatness.

It remains to compare two negative singletons. For a B isomorphism this gives exactly the cell delta, whose swapped average is at most $1/n$ since each first label fixes the second. Otherwise test the B error against the signed matching of rotated outputs and divide by $n^2$. The test is an orthogonal matrix, so the Frobenius-small part is harmless. For the bounded-absolute-row-sum part, each test entry, up to the fixed choice of port pairing, is
\[
 n^{-2}\sum_{ij} d_{ij} r_{ac}(i) s_{be}(j),
\]
where $|d_{ij}|\le1$ can carry arbitrary signs, $r,s$ have sign entries, and $a,c$ and $b,e$ pair the ports across the two atoms. This follows by multiplying the four flat exterior entries including their two separate permutations. Truncate the singular value expansion of $d$ at singular values $\ge n^{1-\epsilon}$. The discarded matrix gives entrywise error $\le n^{-\epsilon}$ by the two sign-vector norms. There are at most $n^{2\epsilon}$ terms left. Each term has coefficient at most one after factoring out $n$ and writing the two Euclidean unit vectors at scale $\sqrt n$. Every such scaled singular vector has sup norm at most $n^\epsilon$ by the coordinate equations and the row and column norms of $d$. Thus each separated test is a product of two rotated diagonal-permutation matrices of norms at most $n^\epsilon$. By (3) its cost after division by $n^2$ is negligible even after summation, taking $4\epsilon$ smaller than the exponent already obtained for the B comparisons. The discarded part costs at most $2n^{-\epsilon}$. This completes the induction. At an equal number of leaves prove B first using smaller A factors, then A using B.

\paperpart{C}{The joint law under repeated use of one mask}

The argument below concerns every preselected sign Hadamard, uniformly over its entries as a deterministic input. All depths and degrees are fixed, independently of $n$.

\subsection*{The law}

Write $U=H/\sqrt n$. On physical arrays use the two products
\[
 X\diamond Y=XU^\top Y/\sqrt n,\quad X^*=UX^\top U,\qquad
 (X\bullet Y)_{ij}=H_{ij}X_{ij}Y_{ij}.
\]
Both units are $H$. The first algebra becomes ordinary matrix multiplication and transpose after applying $X\mapsto U^\top X/\sqrt n$. The second becomes ordinary cell multiplication after multiplying cellwise by $H$ (the sign gauge).

Take independent standardized Bernoulli variables $\xi_{ij}$ of one fixed nondegenerate parameter. The following formal labels specify the product rules. Their ideal injective realizations are defined in Section~1. Sections~2--5 justify the indicated Wick calculations to vanishing normalized error on ideal inputs.

\begin{itemize}
\item The primitive B atom is $H\circ\xi$ with $\circ$ ordinary entrywise product. Another B atom consists of at least two factors, each an A word except for at most one primitive. In the sign gauge take their scalar Wick product. This means the ordinary product of probabilists' Hermite polynomials of each distinct gauged A at its multiplicity and of the optional multiplier $\xi$. Divide by the square root of the product of the multiplicity factorials. Return from the gauge by multiplying by $H$. These atoms are unordered.
\item A words are the ordered strings of Part T with orientations denoting plain or adjoint, using $\diamond$ and \textbf{matrix Wick subtraction}. Sum over simultaneous deletions of disjoint adjacent pairs of identical atoms in opposite orientations with sign $(-1)$ per pair, evaluating the remaining string, with empty string $H$. As before A excludes the empty string and the positive singleton.
\end{itemize}

\begin{theorem}[Joint law under reuse of one Bernoulli array]\label{thm:joint}
Fix a nondegenerate Bernoulli parameter and a finite list $P_1,\ldots,P_k$ of distinct A words in the preceding recursion, independent of $n$. Let $W_r=[P_r]/\sqrt{a(P_r)}$ be their ideal realizations from Section~1, using the same standardized array $\xi$ for every leaf. For every polynomial $f$ in $k+1$ variables,
\[
 \frac1{n^2}\sum_{i,j}
 f\big(H_{ij}(W_1)_{ij},\ldots,H_{ij}(W_k)_{ij},\xi_{ij}\big)
 \ \xrightarrow{\Pr}\ \mathbb E f(G_1,\ldots,G_k,\xi_0),
\]
uniformly over preselected sign Hadamards $H$ of order $n$. Here $G_1,\ldots,G_k$ are independent standard real normals and $\xi_0$ is an independent copy of one standardized multiplier. The same convergence holds for bounded continuous $f$.
\end{theorem}

Thus even after separating the cells by the two values of the multiplier, the A coordinates have the same limiting Gaussian law. The positive singleton is deliberately excluded. For example, the gauged primitive equals the multiplier itself. The assertion concerns empirical distributions, with no claim of independence between cells at finite order.

Sections~1--4 justify the two multiplication rules. Section~5 proves Theorem~\ref{thm:joint} and gives a polynomial-error approximation for compositions with prescribed truncations. The gauge is for analysis only. The algorithm works in physical coordinates. For uncapped polynomial compositions we will also need the moment estimates in Part S.

\subsection{Ordered chaos arrays and boundedness}

For a raw tensor $P$ of Part T let $[P]$ mean sum over its leaf cells, required \textbf{pairwise different}, against the product of the corresponding physical inputs $H_{ij}\xi_{ij}$ at the leaf cells. This is a multilinear polynomial array. Normalization for errors is $\|X\|_{\rm av}=\|X\|_F/n$. If a coefficient tensor has Frobenius norm $o(n)$ with a power saving, so does the square-root expected squared Frobenius norm of its injective evaluation. Indeed distinct sets of cells give orthogonal monomials of variance one, and at most the factorial of the degree orders a set. Throughout, small means negligible by some power as in Part T. For random errors small in $\|\cdot\|_{\rm av}$ means bounded by a negative power with probability tending to one.

Each $[P]$ has maximum absolute entry and operator norm divided by $\sqrt n$ at most $n^\epsilon$ with probability tending to one, for every fixed $\epsilon>0$. Here is a proof included to justify propagation of errors. Give the leaf positions distinct colors by independently coloring every physical cell uniformly with one of $d$ colors at degree $d$. Restrict each position to its own color. Averaging over the coloring and multiplying by $d^d$ gives exactly the injective evaluation. The restricted sums use independent variables in different positions. For fixed coloring the maximum operator norm of deterministic tensor reshapings separating the two output ports, with any distribution of whole leaves to the two sides, is at most $\sqrt n$ by Part T Section~1, since the color restrictions are coordinate projections. For one fixed cell the analogous bound is one by its coefficient norm.

For detail, consider a linear series $\sum\xi_s M_s$ of rectangular matrices of polynomial dimensions. For any fixed integer $p$ the $2p$ moment of its operator norm is bounded by a constant depending on $p$ and the multiplier bound, times the sum of the dimensions times
\[
 \max(\|\sum M_s M_s^\top\|,\|\sum M_s^\top M_s\|)^p.
\]
To see this first replace by differences with independent copies by Jensen, condition on absolute differences, and compare their independent signs to standard normals by averaging the absolute normals and dividing by $\mathbb E|g|$, again using Jensen. For symmetric dilations $A_s$ of the resulting bounded multiples of the matrices, put $Z=\sum g_s A_s$. Gaussian integration by parts writes $\mathbb E\operatorname{tr} Z^{2p}$ as a sum over $0\le l\le2p-2$ of $\mathbb E\sum_s\operatorname{tr}(A_s Z^l A_s Z^{2p-2-l})$. In an eigenbasis of $Z$, weighted arithmetic-geometric mean on absolute eigenvalues bounds each sum by $\|\sum A_s^2\|\operatorname{tr}|Z|^{2p-2}$ (direct for $p=1$). Induction proves the estimate. Apply it successively, conditioning on other colors, replacing the coefficient list each time by its two horizontal and vertical concatenations and using the sum for the maximum. The final matrices are exactly the reshapings just bounded. The dimension losses are $n^{O_d(1)}$ independent of $p$. Jensen for the coloring average and sufficiently large fixed $p$ prove the assertions including a union bound over cells.

Use the \textbf{ideal realization} of a nonempty label $P$ given by $[P]/\sqrt{a(P)}$ where $P$ is the raw coefficient tensor, and $a(P)$ is its number of tree automorphisms on leaves. Thus $a$ multiplies over a string, and at a B product also includes each multiplicity factorial. Use $H$ for the empty label. The normalizations are fixed. We occasionally allow a scalar product with just one factor, giving that factor itself. The rest of the proof shows the two multiplication rules for these arrays, to small error in $\|\cdot\|_{\rm av}$.

\subsection{Multiplication conventions and injectivity}

Expand a product of two injective sums by the partial matching of equal cells between the two lists. On each matched pair use $(H_{ij}\xi_{ij})^2=1+\lambda H_{ij}(H_{ij}\xi_{ij})$ for the fixed standardized Bernoulli law. Integrated matches cancel both signs. A retained match places its bounded factor $\lambda H_{ij}$ on its fixed block in the estimates below. A match is thus either integrated (summed over its common index) or retained (the common index is still a leaf). The external unmatched and retained cells must be pairwise different in the resulting sum. All remaining restrictions on integrated indices are accounted for by keeping each input coefficient tensor zero on its own internal collisions. Indeed all integrated indices occur in both inputs. There are constantly many patterns. To bound a resulting coefficient in Frobenius norm one can drop the final output distinctness projection.

A retained index in a contraction identifies two equally named indices with its value still recorded. In a matrix multiplication of reshaped tensors this is a direct sum over those fixed values. Operator norms for the direct sum are bounded by the maximum block norm, and the sum of squared Frobenius norms on one input over these fixed values is its original squared Frobenius norm. More explicitly, if each fixed block has form $L_x R_x$, the squared norm sum is bounded by $\max_x\|L_x\|_{\rm op}^2\sum_x\|R_x\|_F^2$, also with the roles interchanged. Fixing a retained coordinate in an operator norm estimate can be done by slicing on either side of the corresponding reshaping.

Any operator estimate on a raw tensor remains valid up to a degree-dependent constant with injectivity imposed. Use the coloring average of Section~1, with the color projections on individual leaf coordinates. For a fixed retained coordinate one can still slice after coloring. Frobenius norm does not increase from setting coefficients to zero.

Here are details that justify disregarding input internal collisions for the leading matches. The difference of raw and injectively restricted coefficient tensors is small in Frobenius norm divided by $n$ for every label. Induct on the construction of the tree.
\begin{itemize}
\item Within a scalar product combine factors one at a time. Errors internal to a factor stay small since at each output all other factors have norm one. A collision across a new A factor and the rest costs little by fixing a common leaf. At each fixed output the squared norm of the slice on the A side is at most $1/n$ by the two-pinned split in Part T, or $1/n^2$ by flatness for a negative singleton leaf. The other factor's squared slice norms sum to one. Start with the primitive if present.
\item Within a matrix string join the first atom to the remaining string. In traversed coordinates, the joining link is an orthogonal matrix divided by $\sqrt n$. The exterior matrices are isometries. Treating the leaves as additional external indices, the one-port bound $\sqrt n$ on either side cancels the link cost when propagating a Frobenius error in the other factor. For a cross collision fix one common cell. The first B's one-port slice norm is at most one by putting this leaf on the opposite side from its other leaves in the one-port reshaping, or by the explicit leaf identity when it is the only leaf. The other string's squared slice norms sum to $n^2$. The link therefore saves $1/\sqrt n$ in norm. A negative singleton rotation preserves Frobenius norm.
\end{itemize}

Union bounds on squared coefficients over the finitely many pairs finish this induction. The same propagation bounds permit replacing injective inputs by raw inputs before evaluating any specified contraction with no retained indices, with small error in Frobenius norm divided by $n$. Indeed for a scalar operation use the fixed-output norm bound of one on the other side, and for matrix operations use the one-port bound with integrated leaves on the contracted side of the reshaping together with the joining port. This replacement is made \textbf{before} restriction of the remaining free leaves to mutually different labels.

\subsection{Entry multiplication}

Multiply an ideal A label by an ideal scalar product of a list as above. The empty matching supplies the raw enlarged list with injection. Any match using a proper nonempty subset of the A leaves saves $1/\sqrt n$ by the mixed pinned bound on that side, with the subset on the contracted side. This also works with retained positions by slicing. When all A leaves match but some are retained, put one retained leaf on the uncontracted side and another matched leaf on the contracted side if the degree exceeds one, again slicing retained leaves. With degree one the A coefficient at a fixed leaf and output has magnitude $1/n$. These estimates apply to the injectively restricted inputs.

If all A leaves are integrated, use the raw inputs by Section~2. If a factor in the other list is only partially matched, the pinned bound on that factor gives $1/\sqrt n$ by splitting its matched and unmatched leaves. If the match consumes several whole factors, the A factor on the first side has a split with the same saving. Thus only a match to one entire factor remains. Mismatched labels or nonisomorphic leaf correspondences give small error by the diagonal comparison (2) of Part T and boundedness by one. A primitive matched with a negative singleton has the explicit $1/n$ bound. An isomorphism yields one at that cell and there are $a(A)$ such matches per occurrence. Removing the two identical factors preserves the sign gauge, including when the result is the unit $H$. With the factorial normalizations, an A label of current multiplicity $h$ therefore has creation coefficient $\sqrt{h+1}$ and annihilation coefficient $\sqrt h$ (the latter absent at zero). This is exactly the normalized Hermite rule. For the optional primitive, multiplying it into a list of A factors gives the product label up to small error by the same partial-match bounds on the A factors, or one may begin with the primitive and multiply only A factors. Powers of the multiplier reduce by its two-point identity.

\subsection{Matrix multiplication}

Work on a first oriented B and a nonempty oriented string, counting also the positive singleton as a string. Move exterior orthogonal matrices outside the estimates. Multiplication joins the free traversal ports by an orthogonal link with cost $1/\sqrt n$. The empty matching creates the concatenated string. With any nonempty match that leaves a first-atom leaf unmatched or retained, the first B has one-port operator norm at most one after slicing, by exactly the split argument of Section~2 (choose the two sides to include at least one matched and one unmatched or retained leaf, or use the single retained primitive). Thus these contributions are small.

It remains to integrate all the first B leaves into a subset of the other string. Use raw tensors for this by Section~2. In the other string put the selected leaves and joining port left, and the remaining leaves and final port right. By the link count of Part T Section~1 this reshaping has norm at most one unless the selected leaves are precisely a prefix of whole atoms. Indeed the exponent is the number of agreeing exterior ports minus the number of saving links. If there are two agreeing ends and just one saving link there is a single L-to-R transition, and if there are no savings a nonempty selection giving positive exponent must be the full string. A mixed singleton also has exponent zero. The bound of one gives a power saving using the first atom's Frobenius norm and the link.

Suppose the selected prefix has length $k$. Pair the first B against that prefix before appending the rest. In traversal indices the end-to-end matrix to estimate is
\[
 D_{ij}=n^{-1}\sum_{u,v} M_{uv}\langle B_{iu},P_{vj}\rangle,
\]
where $M$ is the link's unscaled orthogonal matrix and $P$ the prefix with internal normalizations and without exterior rotations. Here $B$ likewise has traversed ports. For unit external vectors, absorb $M$ into one linked port. At each of the $n$ joining labels, both row combinations have norm one by the output isometries. Thus $|x^\top Dy|\le n/n=1$. We need the error small in $\|D\|_F/\sqrt n$, because the physical product of this segment before exterior rotations is $\sqrt n D$. Appending a raw suffix preserves the required estimate by the one-port bound on the suffix.

For $k\ge2$ test $D$ against any contraction $N$ by trace pairing. After absorbing $N,M$ into the two prefix exterior ports, split the prefix at an internal link. The prefix tensor has rank at most $n$ across the cut (with its exterior ports on opposite sides), Frobenius norm at most $n$ and nuclear norm at most $n^{3/2}$. The B tensor has operator norm at most one across the corresponding cut since both leaf sets are nonempty. Thus $|\langle N,D\rangle|\le\sqrt n$, sufficient by testing with $N=D$.

For $k=1$ use the B comparison (3) of Part T against $M,N$. A nonisomorphism has negligible trace pairing divided by $n$, so the normalized Frobenius estimate follows. For an isomorphism the cell delta gives $I$ for $D$ at opposite orientations (link $I$), or a possibly transposed orthogonal matrix divided by $n$ for equal orientations. The first case is exactly deletion of the adjacent pair. This can also be seen before stripping rotations by replacing the two physical arrays with the same formal entries of covariance equal to the cell delta, contracting their product in $U^\top X/\sqrt n$ coordinates, where the covariance is the cell delta divided by $n$. The remaining free label tensor is restricted to injective tuples as usual. There are $a(B)$ isomorphisms, canceled by the two normalizations of matched atoms. The rule is therefore prepend, plus remove an initial identical atom of opposite orientation if present. Empty-string multiplication is exact. This proves the matrix Wick rule.

\subsection{Consequences and implementation}

Multiplying ideal gauged A arrays entrywise one at a time, beginning with the optional multiplier, gives the scalar recursion to small error. Errors are only propagated against a single ideal factor at a time, bounded by $n^\epsilon$ in maximum norm for every fixed $\epsilon>0$ with high probability. Thus all finite gauged monomials have the stated Hermite expansions to small error. For any nonempty resulting label the gauged empirical mean tends to zero in mean square. Its coefficient is the average of the raw output rows weighted by $H_{ij}$, restricted to distinct leaves. Its Euclidean norm is at most $1/n$ by orthonormality, and evaluation costs at most a fixed factorial in second moment. Powers of $\xi$ reduce to affine functions by the two-point identity, and the absolute empirical mean of an error is bounded by its $\|\cdot\|_{\rm av}$ norm. The constant term equals the desired independent moment. This proves the moment assertion of Theorem~\ref{thm:joint}. The limit law has a moment generating function near the origin and is moment determinate. Along any sequence of targets, every subsequence has a further subsequence with simultaneous almost sure convergence of all monomial moments, by diagonal extraction. The method of moments then gives weak convergence there. This proves the bounded continuous assertion in probability, uniformly since the sequence of targets was arbitrary.

\paragraph{Orthonormality.} With the unit included, the labels give an asymptotically orthonormal family. In the sign gauge a B atom is a normalized Hermite product in the A variables, possibly times the standardized primitive. These products, the single A variables and the constant are orthonormal in the limiting law. Thus for a fixed finite sum of distinct ideal labels $Q$ we have
\[
 n^{-2}\Big\|\sum_Q a_Q Q\Big\|_F^2
 \ \longrightarrow\ \sum_Q a_Q^2
\]
in probability. The label of a positive singleton matters here. It represents a B atom, which need not be Gaussian or independent of the mask. To obtain the Gaussian channel in Part R we will remove every such component.

Likewise any fixed ordinary matrix polynomial in one ideal positive linear combination of B atoms and its adjoint, with fixed coefficients, has the formal matrix Wick expansion to small error. Evaluate each monomial by multiplying from right to left. Each left factor is a fixed combination of controlled ideal arrays, so the error propagation uses only the operator bound of Section~1. Matrix and scalar polynomials in these two conclusions are applied directly to \textbf{ideal} inputs.

Here is one precise way to compose the two conclusions when only approximate inputs are available. For a matrix polynomial of maximum degree $D$ on physical arrays replace its input $X$ by
\[
 X(I+X^\top X/(n R^2))^{-1}.
\]
This caps the operator norm divided by $\sqrt n$ at $R$. The map is Frobenius Lipschitz with constant one. Indeed dilate to the symmetric block matrix with off-diagonal blocks $X,X^\top$, and apply the scalar function $s/(1+s^2/(n R^2))$ of Lipschitz constant one. In eigenbases of the two dilations the squared distance is a sum of squared eigenvalue differences weighted by squared overlaps, before and after the map. At a controlled ideal input the cap changes normalized Frobenius norm by at most $n^{-2a+o(1)}$ for $R=n^a$ with any fixed $a>0$. For a scalar polynomial cap entries by box clipping to $[-R,R]$, also nonexpansive. These caps allow a positive-power approximation error to persist through any fixed finite composition. More precisely, if the current normalized error is at most $n^{-b}$ with high probability, take $0<a<b/(2D+2)$ and use an integer threshold within a factor two of $n^a$. The propagated perturbation between the \textbf{two capped} inputs costs $O(n^{aD-b})$ by telescoping products. Separately, changing the ideal input to its cap costs only $n^{-2a+o(1)}$ in the polynomial, since both ideal and capped ideal norms are controlled at every positive power. Add the proved intrinsic multiplication error. All bounds are in probability, and the next positive power can be smaller. Fixed masks and bounded linear combinations cost only constants. The exponents in this proof and Part T can be chosen rational and strictly positive for each of finitely many uses. Equivalently one may enumerate a finite menu of sufficiently slow rates or use a diagonal uniform implementation as specified in the decoder proof.

This is the restricted composition statement we need. No claim that a small normalized Frobenius perturbation alone preserves uncapped higher powers is used.

\paperpart{R}{A direct decoder at density 3/7}

All analysis is for arbitrary fixed real sign Hadamards, uniformly. The constants are for existence, with no claim of useful finite-order runtime.

\textbf{Theorem.} A common randomized polynomial bit-time algorithm given $n$ and the locations and signs of a uniform sample of $\lfloor 3n^2/7\rfloor$ entries of a preselected $n$ by $n$ sign Hadamard matrix $H$ recovers it exactly with probability $1-o(1)$. The conclusion also holds for independent observations at density $3/7$. It requires neither extra labels nor any structural assumption on $H$.

\subsection{Two projections}

Use the same Bernoulli mask $O$ of density $p=107/250$ in every iteration of the estimator. Standardize it to $\xi=(O-p)/\sqrt{p(1-p)}$ for analysis. Let $U=H/\sqrt n$. Ideal expressions below are finite formal orthonormal expansions. We use the unit $1$ to denote the physical $H$ and the formal vacuum, with the correspondence of Part C. In particular the physical matrix powers used here are
\[
 Z_i=X(X^\top X/n)^i.
\]
They do not involve the unknown $U$, because $X$ corresponds to $U^\top X/\sqrt n$ in the matrix algebra. All variables are on the sign scale.

Begin with $X_0=O\circ H/p$, an ideal unit plus $\sqrt{v_0}$ times the primitive positive B atom, with $v_0=(1-p)/p$. At a matrix step the input has formal expansion
\[
 x=1+\sqrt v\,c
\]
where $c$ is a unit linear combination of positive B atoms. In formal matrix Wick coordinates $c$ and $c^*$ are orthonormal letters. Their tensor words are orthonormal, because positive and negative orientations are disjoint and the coefficient vector has norm one. In the multiplication proved in Part C, applying $c$ on the left prepends it and also removes a leading $c^*$ if present. The analogous rule holds for $c^*$. This follows by multilinearity from the atomic rule, and the deletion term uses the squared coefficient sum one. It is a statement about the formal expansions, with approximation of the physical operations in normalized Frobenius norm supplied by Part C.

Project $1$ onto the span of $z_i=x(x^*x)^i$, $0\le i\le d_m$, with projection $P$ and squared residual $e$. The Gram matrix on these vectors and their inner products with $1$ are
\[
 \langle z_i,z_j\rangle=h_{2(i+j+1)},\qquad \langle 1,z_i\rangle=h_{2i+1},
\qquad h_0=1,\quad
 h_k=h_{k-1}+v\sum_{0\le u\le k-2,\ u\ \mathrm{even}} h_u h_{k-2-u}.
\]
Indeed $h_k$ is the vacuum coefficient of an alternating product of $k$ copies of $x,x^*$ in either initial orientation. In the prepend-and-remove rule the leftmost slot is a unit or is paired with the opposite orientation enclosing an even length alternating subproduct. Interior and exterior products each return to vacuum. Equivalently successive removals are noncrossing pairs of opposite symbols. The inner product formula follows by adjointness of prepend plus removal. The vectors and vacuum are independent since the longest alternating word in each vector has strictly increasing length and nonzero coefficient.

For later use, in either Hilbert space let $y=1+u$, $u\perp1$, $\|u\|^2=v$, with $y$ in the projection space. If $0<e<v/(1+v)$, set
\[
 t=\frac{ve}{v-e},\qquad g=\frac{vP-e y}{v-e},\qquad z=\frac{g}{1-t}.       \tag{1}
\]
Then $g\perp u$, $\langle g,1\rangle=\|g\|^2=1-t$, and $g$ is the projection of $1$ onto the part of the space perpendicular to $u$. These identities follow from $\langle P,y\rangle=1$ and $\|P\|^2=1-e$ (for the last identity test against vectors in that part). Thus $z$ is the least-norm vector in the space with mean coefficient one and zero coefficient against $u$. Its squared distance to the unit is $t/(1-t)$.

Apply (1) with $y=x$. In every word in $x,x^*$ the single positive letters occur only in the direction $c$, since the only operations in the letter expansion are concatenation and deletion of matched pairs. The constraint $z\perp c$ removes this entire direction. Thus $z$ has mean coefficient one and its remaining terms are A words. Let
\[
 s=t/(1-t).
\]
In sign gauge its formal scalar model is $R=1+\sqrt s\,G$ with $G$ standard normal independent of $O$. This is exactly the calculation of scalar polynomials of the ideal output under Part C. It is unnecessary to assume that this $G$ is independent of outputs of previous steps. Only its independence of the primitive multiplier is used.

Next project the unit in this scalar model onto the span of $O$ and $(1-O)R^{2i+1}$, $0\le i\le d_s$, \textbf{also including the observed part $O R$}. The projection $P'$ is $O+(1-O)f(R)$ with $f$ the best odd polynomial in that span for the unobserved channel. Indeed the unit can be fitted exactly on the observed cells, and the mask is independent in the formal model. The error is $e'=(1-p)e_s$, where $e_s$ is the squared residual of projecting one onto the odd powers of $R$. The latter Gram is determined by $m_k=\mathbb E R^k$, with $m_0=m_1=1$ and $m_k=m_{k-1}+(k-1)s m_{k-2}$ by Gaussian integration by parts. Apply (1) with $y=R$, $v$ there replaced by $s$. The normalized output $W$ has unit mean, zero coefficient against $G$, and variance
\[
 w=\frac{1}{1/e'-1-1/s}.                                                \tag{2}
\]
Here $e'\le(1-p)s/(1+s)$ by the linear estimator. Since the only first Gaussian direction is $G$, the normalized output has no pure linear A component. The nonconstant terms are precisely of allowed positive B types, including the primitive when present. In physical coordinates the projection uses the observed signs and on missing cells the same odd polynomial on the physical matrix output, because odd powers commute with sign gauge. The $R$ term in (1) uses the estimate on \textbf{all} cells. No operation evaluates with a hidden sign.

If $w\le v'\le v_0$, replace $W$ by
\[
 W+\sqrt{\frac{v'-w}{v_0-w}}\,(X_0-W).                                 \tag{3}
\]
Here $X_0$ in the gauge is $O/p$. Both vectors have unit mean and zero linear Gaussian coefficient. By the least-norm characterization, $W$ is orthogonal to their difference. This gives variance exactly $v'$ without reintroducing a pure linear term. Use (3) only with $w<v_0$.

\subsection{Exact descent}

Take $d_m=12,d_s=3$ (degrees 25 and 7). Starting at $v_0$, calculate $s$ by the matrix projection. If $s\le1/1000$ stop this phase. Otherwise use (2) and $v'=\lceil10^6 w\rceil/10^6$ in (3). The finite verifier \texttt{certify.py} checks the inequalities needed for each projection and strict descent. The result is 71 updates ending at $v=17/10^6$, where the matrix test passes. All projection residuals are computed by successive Schur complements in the Gram with the unit last. The program uses exact fractions throughout, including the ceiling. Only the proof of descent uses this finite calculation. The projection coefficients are obtained by linear solves in the same positive definite Grams.

From that last \textbf{matrix input} one may instead continue for as many fixed extra steps as desired using $d_m=d_s=1$, without (3). For $0<v\le1/1000$ the candidate
\[
 y=(2+2v)x-xx^*x
\]
has vacuum coefficient one, zero coefficient on $c$, and squared error $v+3v^2+v^3$. This follows by expanding the word rule (one negative singleton, three length-two words and one length-three word). Its existence shows the strict projection improvement over projecting on $x$ alone, since the space contains a vector orthogonal to $x-1$ with positive mean. Thus (1) applies and $0<s\le 2v$. The scalar candidate $(3R-R^3)/2$ gives $e'\le(27s^2+15s^3)/4$. Formula (2) yields $0<w\le 100v^2$, so the input variances tend to zero. End by applying the cubic matrix step to produce the last estimate before any reinsertion of observations.

For each fixed number of extra steps the ideal final estimate differs from $H$ by normalized squared Frobenius norm $s+o_{\Pr}(1)$ by Part C. The same holds for the implementable version in Section~3, since its discrepancy tends to zero in normalized norm. Sign rounding, with arbitrary fixed tie rule, costs at most this fraction of errors. This proof needs only the \textbf{global} error count.

\subsection{Polynomial implementation, including arbitrarily long fixed runs}

At each stage use the caps of Part C Section~5 on the input of the appropriate polynomial. A scalar step acts on a sign-gauged mixture of A words with constant mean, using the two-point mask algebra. A matrix step acts on a unit plus a positive B combination. Each stage maps the corresponding ideal input to the stated finite expansion up to a negative power in normalized norm. These are exactly the admissible compositions of that lemma. Because the degrees and stage counts are fixed in any given run, there is a joint choice of finitely many positive rational exponents giving negative-power errors throughout. The first input is exact. Powers may be chosen successively smaller as in Part C. This existence statement can be used without extracting constants in the proof.

For specificity enumerate all positive integers $T\le\lceil\log_2 n\rceil$ for the number of extra steps and all binary descriptions of length at most $\lfloor\log_2 n\rfloor$ of finite lists of positive rational cap exponents at most one, with one exponent per stage. Use any fixed self-delimiting binary encoding with numerator and denominator in unary, so each finite list occurs eventually and the integer thresholds $\lceil n^a\rceil$ are computable by integer powering. Every fixed desired run is included for all sufficiently large orders. The enumeration can ignore malformed descriptions.

Compute scalar coefficients to error at most $2^{-n}$ and round the output of each stage to the $2^{-n}$ grid. For fixed runs all coefficients are constants rational or square roots and arithmetic combinations of rationals, by the explicit recursions, and the square roots can use rational bisection. Their errors times polynomial-size stage inputs are negligible. On dyadic-grid inputs the rational resolvent cap can be evaluated exactly by linear solves. After clearing denominators the matrices have entries with $O(n+\log n)$ bits for fixed runs, and minors have $O(n^2+n\log n)$ bits. Fixed-degree powers of the rational cap use a common determinant denominator to a fixed power. Round before the next stage. Caps and fixed degrees bound intermediate magnitudes by powers of $n$ in each fixed run. These operations take polynomial bit time with an absolute exponent independent of the fixed run (for example bare integer arithmetic, fraction-free elimination and common-denominator products suffice). Impose a timeout of $n^{40}$ bit operations per candidate, abandoning that candidate on timeout. This eventually leaves every fixed run untouched, including its constant-size rational precomputation. Thus no uniform conditioning of systems for growing $T$ or degree is needed.

\subsection{Final correction and probability}

Reserve independent masks of rate $b_j=2^{-j-\lceil\log_2(64t)\rceil}$, three at each correction stage, where the integer $t\ge 2^{14}$ is another fixed candidate parameter enumerated, say up to $\max(2^{14},\lceil\log_2 n\rceil)$. Use the same roles for all runs with the same $t$. To avoid paying for multiple $t$, generate at the largest required rate ($t=2^{14}$) and thin separately down to each smaller rate, keeping independence across stages within each run. The stage count is $4\lceil\log_2\log_2(n+2)\rceil+4$. Given a sign guess with error fraction at most $t^{-39}$ apply the three-mask correction of Part A. For fixed sufficiently large $t$, the bound on its failure probability is at most $\epsilon(t)$ with $\epsilon(t)\to0$ as $t\to\infty$, uniformly in sufficiently large $n$. Indeed the same sum of bounds over the infinite schedule applies. The stage count suffices to bring $t^{-39(4/3)^j}$ below $n^{-2}$. One can implement the stage count with integer bit lengths rounded up or use a larger count, since exact signs are absorbing.

Keep only exact sign Hadamards agreeing with an independent validation mask of density $2^{-14}$. A competitor to $H$ differs in at least $n$ cells by the real trade bound of \'O Cath\'ain and Wanless~\cite[Theorem 4 of the preprint]{ocw}. We recall the argument. If $a$ rows differ, each row difference is in the span of the corresponding original rows by orthogonality to the unchanged rows. Its squared maximum entry is at most $a/n$ times its squared Euclidean norm by Cauchy. Thus each changed row differs on at least $n/a$ entries. Validation rejects every false candidate with probability $1-o(1)$ by a polynomial union bound since the candidates are generated before validation. Return any survivor, or failure if none.

For each fixed $t$ take a sufficiently long fixed run that ends with $s<t^{-39}/2$. Its warm start is good with probability $1-o(1)$ uniformly, and it receives fresh correction masks. The upper limit of the failure probability for the whole algorithm is at most $\epsilon(t)$, for every such $t$, hence zero.

All roles together cost at most
\[
 107/250 +6/(64\cdot 2^{14}) +2^{-14}<3/7 .
\]
To realize these independent masks from the actual sample, first generate them on an auxiliary grid of $n^2$ cells. Their union has a binomial size with mean at most $n^2$ times the displayed cost. If the union exceeds the available count, report failure. The positive slack and binomial concentration give exponentially small probability of this event in either model. Otherwise inject the union uniformly into the available locations, transferring all roles at a cell together. Conditional on the auxiliary masks and the available count, averaging over the uniform available set makes this an injection into a uniform subset of the full grid. It therefore agrees in law on success with using an independent uniform permutation of the grid. In the ideal experiment use such a permutation even on overflow. The permuted masks then have their original joint product law. Apply this relabeling before any computation involving row or column structure. Rational sampling and shuffling use bounded rejection with $n+1$ trials per draw, paying $o(1)$ further failure over polynomially many draws. Small orders and lists shorter than $n$ can return failure. The probability guarantee is uniform over preselected targets.

\paperpart{B}{A threshold for fixed polynomial programs}

\subsection{Model and conclusion}

Fix $0<p<1$. For a preselected sign Hadamard $H$, start with $O\circ H$ on the sign scale, using one independent Bernoulli($p$) mask array $O$. Allow fixed finite programs using the following operations.

\begin{itemize}
\item real linear combinations with coefficients independent of $n$ and the target, and restriction by $O$ or $1-O$,
\item pointwise products of any odd number of arrays,
\item alternating matrix products $X_1X_2^\top X_3\cdots X_{2k}^\top X_{2k+1}/n^k$.
\end{itemize}

The matrix products can have different inputs and reuse any prior outputs. Use the input caps of Part C Section~5 before each nonlinear gate. The statement concerns the limit for \textbf{successively sufficiently small fixed positive exponents}. Precisely, for any fixed program, in topological order take each cap exponent in $(0,a_*)$ for some $a_*>0$ that can depend on the program, $p$ and preceding choices. The limit asserted below is identical throughout that regime. No result for larger exponents, arbitrary depth growing with $n$, or removal of caps is being asserted.

The normalized squared error $\|X-H\|_F^2/n^2$ has a deterministic limit in probability for each such fixed program, uniformly over $H$. Let $D(p)$ denote the infimum of these limiting errors over programs. The loss here is a probability limit, without an assertion about expectations on rare events.

\textbf{Theorem.} There is an explicit variational threshold $p_*$ with
\[
 0.41<p_*\le 0.428 .
\]
For $p>p_*$ we have $D(p)=0$, and for $p<p_*$ we have $D(p)>0$. In fact $D(p)>0.426$ for $p\le 0.41$. Part F treats equality at the threshold. There is no lower bound here for a program using other gates, discontinuous final decisions, vanishing signals rescaled by growing coefficients, or a growing list of trials.

\subsection{Formal Hilbert space}

Use Parts T and C and the notation of Part R. There is one common orthonormal basis consisting of the unit, positive B atoms, and A words. All expansions in this proof have finite support.

In the matrix coordinates this is the full word basis on positive B letters and their negative orientations, with the prepend and remove rules of Part C. Negative singletons are A words. In the scalar coordinates the same labels are the orthonormal products of normalized Hermites on the independent standard normals indexed by A, and $1$ or the standardized multiplier. Positive B atoms account for the primitive and all higher products. Thus the two descriptions agree literally at the level of labels.

Here is why the formal computation applies even to arbitrary programs in Section~1. A finite linear combination of ideal labels can be rewritten to negative-power accuracy as a matrix polynomial of ideal B atoms by inverting the triangular prepend relation, starting with shorter strings. A single extra operation uses multiplication on the left by one controlled atom. The scalar Hermite relation gives the corresponding inversion into a scalar polynomial of ideal A words and the optional primitive (reduce $\xi^2$ by its two-point identity). All labels are controlled in both senses of Part C Section~1, and a finite polynomial in a single algebra is controlled in that algebra's norm. One may therefore substitute the inversions into a product in that algebra by telescoping. Evaluate the resulting ordinary monomials one factor at a time with the two rules of Part C, applying the matrix rule from right to left. Adjoint strings reverse and exchange orientations. The scalar mask is affine in the primitive in sign gauge. This proves that each gate on ideal inputs has the asserted expansion to a power saving. Part C Section~5 now gives the successive small-exponent assertion by induction on gates. The entry moment law and scalar inversion give the limiting squared norm of any finite expansion as its squared coefficient norm, including after subtracting the unit. These steps require no assumption of independence across stages.

\subsection{Two one-dimensional optimizations}

Call a vector pure B if it is a constant plus positive B, and pure A if it is a constant plus A. Variance denotes the squared norm after removing the constant. For a pure type with constant coefficient one refer to this as its input variance. Recall (1) in Part R. For $x=1+\sqrt v\,c$, $c$ any unit positive B direction, define $e_d(v)$ as the squared residual of projecting $1$ onto the span of $x(x^*x)^j$, $0\le j\le d$. For $d\ge1$ put
\[
 s_d(v)=\left(1/e_d(v)-1-1/v\right)^{-1}.
\]
This is the minimum variance of a pure A vector of mean one in this span. It is positive and finite by the leading-word argument and the admissible cubic in Part R (the cubic has finite variance and zero positive one-letter coefficient for every $v>0$). To remove the one positive letter is to be perpendicular to $x-1$. For $s>0$, $R=1+\sqrt s G$ with $G$ standard normal, let $M_k(s)$ be the squared residual of projecting one onto the span of $R,R^3,\ldots,R^{2k+1}$. Put
\[
 w_k(s,p)=\left(\frac1{(1-p) M_k(s)}-1-\frac1s\right)^{-1}.
\]
By the scalar projection of Part R this is the minimum variance of a pure B vector of mean one obtainable using the mask and odd polynomials in $R$ of degree at most $2k+1$ separately on each mask outcome, allowing also arbitrary polynomial use of the observed sign when available with the same odd total parity. In sign gauge the observed branch can simply be one before removal of the $G$ coefficient. The span includes $R$ itself, and the optimum is implemented by (1) there. The residual before this removal is $(1-p)M_k(s)$ because the two events are disjoint. These assertions also follow from the least-norm characterization. In particular $w_k(s,p)\le v_0=(1-p)/p$ by ignoring $R$.

Both transfer maps are nondecreasing in the variance argument. For the scalar one represent a noisier input as $1+\sqrt{s_1}G_1+\sqrt{s_2-s_1}G_2$, with $s_2>s_1$ and independent normals, and average over $G_2$. This is an orthogonal projection preserving the mean and leaving no first-order Gaussian coefficient. Indeed the original vector depends on $G_1,G_2$ only through the input $R=1+\sqrt{s_1}G_1+\sqrt{s_2-s_1}G_2$, other variables being independent of both, and the conditional mean of each $G_i$ given $R$ is proportional to $R-1$. The vector was perpendicular to $R-1$, the only Gaussian direction used, and hence to both $G_1$ and $G_2$. The unobserved polynomial remains odd in $1+\sqrt{s_1}G_1$ and of no larger degree. On the observed side the same polynomial substitution and averaging are allowed.

For the matrix one use $x_2=x_1+\sqrt{v_2-v_1}c_2$ with orthogonal positive directions $c_1,c_2$, and project away all tensor words containing either orientation of $c_2$. We may extend the alphabet for this algebraic argument. The remaining polynomial belongs to the span at $x_1$ of the same degree bound. Indeed on expanding an alternating monomial, every occurrence of the extra direction must contract with an opposite occurrence of that direction. In the word recursion contractions are noncrossing and enclose only fully contracted intervals, since removal acts at the front. Sum over the outermost pairs of the extra direction and their enclosed intervals. Each such interval including endpoints contributes a scalar and has even length. Outside those intervals, the unrestricted multiplication is that of the remaining $x_1,x_1^*$ letters in alternating order. This accounting also allows ordinary pairs enclosing deleted intervals. It preserves odd length and the initial orientation. The result has no positive one-letter coefficient because the original one had none. Both projections decrease norm, proving monotonicity.

\subsection{Why memory and multiple inputs cannot improve the threshold in this model}

Set
\[
 p_*=\sup_{v>0}\ \inf_{d\ge1,\ k\ge1}
           \left[1-\frac{e_d(v)}{M_k(s_d(v))}\right].                \tag{1}
\]
The inequality $w_k(s_d(v),p)<v$ holds exactly when $p$ exceeds the bracket, by the reciprocal formulas. If $p>p_*$ there is a descending pair of degrees at every positive $v$. From $v_0$ descend to any prescribed positive tolerance in finitely many steps. Indeed each pair gives continuous maps on positive variances by their finite nonsingular Gram formulas. On the compact interval between the tolerance and $v_0$ a finite selection gives a uniformly positive available decrease. All these operations are admissible as in Part R. This proves $D(p)=0$.

Now let $p<p_*$. Choose $v>0$ with $w_k(s_d(v),p)\ge v$ for all such degrees, so $v\le v_0$. Set $s_*=\inf_{d\ge1}s_d(v)$. This is positive since $w_1(s,p)\to0$ as $s\downarrow0$ by the scalar cubic. By continuity $w_k(s_*,p)\ge v$ for all $k$. We show that even the program with arbitrary intermediate linear combinations cannot cross these barriers.

Maintain two increasing finite spans of observable pure vectors, starting with the B span generated by $X_0=O/p$ in gauge, and empty A span. All computed quantities lie in their sum. Each A generator has been obtained by alternating matrix polynomials of B generators, and each B generator by scalar polynomials of A generators and the masked sign. These representations are kept for substitution. We prove inductively that every unit-mean member of the B span has variance at least $v$, and every unit-mean member of the A span has variance at least $s_*$.

For a matrix gate substitute the A generators into the alternating polynomial. The resulting expression is a linear combination of alternating odd monomials of the current B generators, by associativity and the adjoint reversal rule. All positive one-letter coefficients lie in the span of their noise vectors. Subtract a linear combination of the B generators canceling these coefficients, and adjoin the remaining pure A vector. To bound \textbf{any} pure A vector of mean one so produced, including linear combinations with earlier A generators, choose the minimum-variance unit-mean B vector in the current B span. Write it as $1+\sqrt{v'}c$. Other inputs can be expressed using it and pure zero-mean B noise directions orthogonal to $c$, by the minimizing property. Project onto words using only $c,c^*$. The same outermost-pair argument as in Section~3, now with any finite set of orthogonal noise directions, gives an alternating polynomial of the one input, with no positive one-letter term. Noise-only locations must be enclosed in the removed intervals or be endpoints of them. Its mean is one, and variance at least $s_d(v')\ge s_*$ for a sufficiently large finite $d$. Projection cannot increase variance. Thus the original vector meets the bound. The current B span always contains the initial input.

For a scalar gate substitute the B representations instead. On the unobserved event one obtains odd polynomials of the A generators (the initial masked sign vanishes), while on the observed event one can use the sign itself. Mask restrictions only select the branches. Subtract a combination of A generators to cancel the pure linear Gaussian part, which lies in the span of their noise directions, then adjoin the resulting B generator. For any unit-mean B combination thus obtained, choose the minimum-variance unit-mean vector of the A span if it exists. In the scalar model this is $R'=1+\sqrt{s'}G$ with $s'\ge s_*$. Other inputs reduce to it and independent centered Gaussian directions. Average over those directions. The remaining unobserved branch is still odd in $R'$ and no pure linear $G$ component occurs. Therefore variance is at least $w_k(s',p)\ge v$ for some sufficiently large degree. If the A span has no unit-mean vector all its inputs are centered and the unobserved branch has mean zero by symmetry, giving variance at least $v_0$ by Cauchy on the observed event. This also handles an empty span. These arguments cover linear gates by retaining the spans. The cancellations can use fixed deterministic coefficients because the bookkeeping takes place in a finite formal span.

Finally an arbitrary output splits into its two pure parts with means $a,b$. Their nonconstant coordinates are orthogonal. Its limiting squared error is at least
\[
 (1-a-b)^2+va^2+s_*b^2\ \ge\ (1+1/v+1/s_*)^{-1} >0.                     \tag{2}
\]
The proof only uses the formal observables of finite programs. It does not restrict arbitrary estimators of a Hadamard matrix.

\subsection{Explicit bracket}

The proof of Part R at $p=107/250$ gives $D(p)=0$, using the finite programs with arbitrarily many \textbf{fixed} extra steps and no final repair. The lower implication therefore gives $p_*\le107/250$.

For the other side take $v=1$. We calculate
\[
 e_\infty=\inf_d e_d(1)=5/3-\frac{9\sqrt3}{4\pi}.                    \tag{3}
\]
The following calculation derives the measure needed for this projection directly from the recurrence of Part R. Set
\[
 g=\sum_{k\ge0}h_{2k} z^{-2k-1},\qquad b=\sum_{k\ge0} h_{2k+1}z^{-2k-2}.
\]
The recurrence gives $zg=1+b+g^2$, $zb=g+gb$. With $w=z-g$ we obtain
\[
 g=\frac{w}{w^2-1},\qquad b=\frac1{w^2-1},\qquad z=w+\frac{w}{w^2-1}.
\]
These are Laurent series at infinity, with a convergent local inverse there. To integrate for the moments, substitute $z=z(w)$ in the contour formulas for the coefficient of $z^{-1}$ in $z^j g$ and $z^j b$. The resulting integrands are rational in $w$ with only possible finite poles at $\pm1$. Deform the large positive circle to the two lobes with upper sides
\[
 w=a+i y,\qquad a=\pm\sqrt{u(u+1)}/2,\qquad y=\sqrt{u(3-u)}/2,\quad 0\le u\le3
\]
and their conjugates. Each is a simple loop around the corresponding pole, oriented positively, touching the other only at zero, a regular point. There $z$ is real and equals $t=\pm u\sqrt{u/(1+u)}$ with the sign of $a$. On the upper sides $\operatorname{Im}g=-y$ and $\operatorname{Im}b=-y\,\lambda(t)$ with $\lambda(t)=\pm\sqrt{u/(1+u)}$. The upper sides run from right to left in $t$. Subtracting conjugates gives the even moments $h_{2k}$ of the symmetric probability measure $d\mu(t)=y\,dt/\pi$ on the two image intervals, and $h_{2k+1}=\int t^{2k+1}\lambda(t)d\mu(t)$. The mass is one by $h_0=1$.

The Gram problem therefore projects $\lambda$ onto the odd powers in $L^2(\mu)$ with the unit's original squared norm one. Odd polynomials approximate the continuous odd function $\lambda$ uniformly on this compact interval by polynomial approximation and symmetrization. Hence
\[
 e_\infty=1-\int\lambda^2\,d\mu
 =\frac1\pi\int_0^3\frac{u(u+3/2)\sqrt{3-u}}{(1+u)^{5/2}}\,du.
\]
Substitute $x=\sqrt{(3-u)/(1+u)}$. The integral becomes
\[
 \frac1{4\pi}\int_0^{\sqrt3}\left[-x^2-4+\frac{36}{1+x^2}
                              -\frac{32}{(1+x^2)^2}\right]dx,
\]
giving (3).

Here $s_*=(1/e_\infty-2)^{-1}$ at $v=1$. At any $s\ge s_*$, $M_k(s)$ is at least the least squared error of estimating a uniform sign $B$ from $B+\sqrt{s}G$, since the odd polynomial has the same error at both signs. At signal-to-noise ratio $a=1/s$ this latter error equals
\[
 e^{-a/2}\mathbb E[1/\cosh(\sqrt a\,G)]\ge e^{-a/2}/\sqrt{1+a}.
\]
Indeed the conditional mean in the unit-noise observation is $\tanh(\sqrt a\,y)$ and the mixture density is the standard density times $e^{-a/2}\cosh(\sqrt a\,y)$. Use $\cosh x\le e^{x^2/2}$. The bound increases with $s$. Take $p=0.411$. Since
\[
 (1-p)\, e^{-a_*/2}/\sqrt{1+a_*}>e_\infty,\qquad a_*=1/e_\infty-2,
\]
the monotonicity of $w_k$ gives $w_k(s_d(1),p)\ge w_k(s_*,p)>1$ for every $d,k$. This proves $p_*\ge0.411$. For numerical clarity $0.42617<e_\infty<0.42618$, $a_*<0.3465$, $e^{-0.3465/2}>0.8408$ and $\sqrt{1.3465}<1.161$. These elementary bounds follow from (3), squaring, and the alternating Taylor lower bound through degree three for the exponential. Equation (2) now gives $D(p)\ge e_\infty>0.426$ for $p\le0.41$ using $v=1$. This completes the bracket.

\paperpart{F}{Locating the threshold and reaching 17/40}

\textbf{Theorem.} The threshold of Part B satisfies
\[
                    0.42480\le p_*\le0.42499 .
\]
At $p=p_*$ the limiting error infimum in that class is strictly positive. For every fixed sampling density $\beta>p_*$ there is a randomized polynomial bit-time decoder for \textbf{every preselected real sign Hadamard}, uniformly with success probability $1-o(1)$, in either sampling model of Part R. In particular one may take $\beta=17/40=0.425$.

\subsection{Limiting transfer formulas}

Write $e(v)=\inf_d e_d(v)$, $s(v)=\inf_d s_d(v)$. The moment calculation of Part B Section~5 generalizes with
\[
 zg=1+b+v g^2,\qquad zb=g+vgb,\qquad w=z-vg,\qquad
 g=\frac{w}{w^2-1},\qquad b=\frac{1}{w^2-1}.
\]
For $v>0$ put
\[
 \begin{gathered}
 u_\pm=(4+v\pm\sqrt{v^2+8v})/2,\quad u_0=\max(v,u_-),\\
 \quad t(u)=(u-1)\sqrt{1-v/u},
 \quad H_v(u)=\frac{\sqrt{(u_+-u)(u-u_-)}}{u}.
 \end{gathered}
\]
Then
\[
              e(v)=\frac1\pi\int_{u_0}^{u_+} H_v(u)\,dt(u).            \tag{1}
\]

This is the square, unit singular spectrum case of the Gaussian spectral error formula of Troiani et al.~\cite{troiani}. We derive the integral here from the moment calculation to justify its use with the reused mask. In the Laurent coefficient contour calculation of Part B use $z=w+vg(w)$ and the upper arcs
\[
 w=\pm \tfrac12\sqrt{u(u-v)}+\tfrac i2\sqrt{(u_+-u)(u-u_-)},
 \qquad u_0\le u\le u_+ .
\]
Here $|w|^2=u-1$, $|w^2-1|^2=vu$ and $z=\pm t(u)$. For $v<1$ the two upper arcs each close with their conjugates around the corresponding pole (the smaller real endpoint has absolute value less than one). At $v=1$ the loops touch at zero. For $v>1$ the upper arcs meet on the positive imaginary axis and the conjugate arcs meet below, giving one loop around both poles. These contours are simple on each indicated piece by monotonicity of the absolute real part. The rational integrands have no other finite poles. On the upper arcs the ratio $\operatorname{Im} b/\operatorname{Im} g$ is $\lambda=\pm\sqrt{1-v/u}$ and $-\operatorname{Im} g=\operatorname{Im} w/v$. Thus the positive and negative bands have probability density $\operatorname{Im} w/(\pi v)$ in the real $z$ variable, in the sense of the Gram representation in Part B. The odd continuous function $\lambda$ on the bands admits a continuous odd extension across any gap, so the same polynomial-density argument gives $e=\int (1-\lambda^2)\,d\mu$. This yields (1). No step uses an upper bound on $v$, so (1) holds for every $v>0$; Part~G uses it at large $v$. In our convention the spectral shrinker of~\cite{troiani} is $z-2v\operatorname{Re}g=2\operatorname{Re}w-z=\lambda$ on the bands. In particular $s(v)=(1/e(v)-1-1/v)^{-1}$, positive and finite in the range used here.

For the scalar transfer at $a=1/s$, the limit of $M_k(s)$ is
\[
 M(a)=\sqrt{2/\pi}\int_0^\infty e^{-(x^2+a)/2}\operatorname{sech}(\sqrt a\,x)\,dx.  \tag{2}
\]
The Bayes lower bound in Part B is attained in the limit by odd polynomials. Indeed the symmetric mixture of the two translated Gaussians has polynomials dense in its $L^2$ space. For a function orthogonal to polynomials its product with the mixture measure has an entire Laplace transform by Cauchy and the exponential moments, with every derivative zero at zero. Vanishing Fourier transform implies the measure is zero (or convolve with Gaussian approximate identities). Symmetrization makes the approximants odd for the odd conditional mean. Here $M$ decreases in $a$ directly from (2). Use a different letter for its argument from the variance argument of $M_k$.

By monotonicity in Part B and continuity for every finite $k$, the infimum of the attainable next variances at a given $v$ is
\[
 W_p(v)=\left[\frac1{(1-p)M(a)}-1-a\right]^{-1},
 \qquad a=\frac1{e(v)}-1-\frac1v .                                   \tag{3}
\]
Indeed first take the infimum in $d$ at each $k$, then in $k$. The limiting scalar map is nondecreasing in $s$ as an infimum of nondecreasing functions. For the outer $v$ comparison the same statement holds for $W_p$. These monotonicities matter because simultaneous replacement of both occurrences of $a$ in (3) is not termwise monotone.

\subsection{Finite comparison tests}

Run \texttt{bracket.py} and \texttt{tailcheck.py} with assertions enabled. The complete descent record is \texttt{bracket.log}. The integer endpoints in that record are in units of $10^{-6}$ except for the initial lower comparison, in units of $10^{-8}$.

\begin{itemize}
\item At $v=21/25$ the spectral enclosure gives $0.36976366\le e(v)\le0.36976942$. With the \textbf{lower} endpoint of the unrounded enclosure form an upper bound on $a$, giving $M(a)\ge0.64287646$. Thus at $p=0.42480$ we have $(1-p)M(a)>e(v)$ and $W_p(v)>v$. This supplies a barrier for all finite degrees.
\item For $p=42499/100000$ start at the upper grid rounding of $(1-p)/p$. At each grid value use the \textbf{upper} enclosure endpoint for $e$ to form a lower bound on $a$. Evaluate the scalar transfer at this lower signal-to-noise ratio, with an upper bound for $M$ there. By the monotonicity just proved and positivity of the tested denominator this upper bounds $W_p$. Round the result upward on the grid. Each of 480 transitions decreases strictly, ending at $201570/10^6<1/4$. Each comparison has room to select finite degrees when progressing toward the next \textbf{strictly larger} upper target, or one may use the barrier argument below without extracting degrees.
\item From $1/4$ use $d=3,k=1$ in the finite rational transfers, rounding up on the same grid, giving successive numerators $152530,58511,8786,200$. The cubic tail in Part R now converges to zero.
\end{itemize}

For clarity on strictness, if any positive $v$ were a barrier at this upper test rate, meaning all finite next variances at least $v$, then $v\le(1-p)/p$ and $W_p(v)\ge v$. Monotonicity forces every grid upper bound to stay above or equal to $v$, including the reset up to $1/4$ and the infinite tail. This is impossible. Thus $p_*\le0.42499$ by (1) of Part B. The lower comparison gives $p_*\ge0.42480$.

The supremum in Part B is attained. The function being maximized is an infimum of continuous functions and hence upper semicontinuous. On $0<v\le10^{-3}$ it is nonpositive by the cubic estimates at every $p>0$. For $v\ge2$ it is at most $1/(1+v)$ by the initial mask-only candidate. Thus it achieves its positive maximum on $[10^{-3},2]$. The same barrier argument as Part B Section~4 applies at the maximizing $v$ for $p=p_*$ by non-strict inequalities. This proves the endpoint assertion.

\subsection{Checking the enclosures}

The code uses fixed-point scale $D=10^{22}$ for elementary evaluations, distinct from the grid scale $Q=10^6$. Floor square roots and directed division perform the rounding. All real variables in this paragraph refer to the integer quantities divided by their fixed-point scale.

\textbf{Spectral integral.} In (1) extend $H_v$ by zero beyond $[u_-,u_+]$. The floor and ceiling endpoints in the program enclose the integration range and are at least $v$. On this range $t$ is increasing (the lower endpoint is at least one for the tested grid, directly also from the formulas away from $v=1$ with grid spacing $10^{-6}$). At an endpoint use floors to $1/D$ for both $H_v$ and $t$. The floor of a square root of a nonnegative rational uses the floor of its radicand before integer square root when necessary. On each subinterval the minimum of the two $H_v$ floors is a lower bound. For an upper bound take the larger plus $1/D$, unless the subinterval contains $8/(4+v)$, in which case use one. Indeed $H_v^2=(4+v)/u-4/u^2-1$ on its support, and $H_v\le1$ since $4(u-1)\le u^2$ and $v\le u$ on the range of integration. The increment of $t$ differs from the difference of its floors by at most $1/D$. Summing these products gives the two bounds, without a smoothness assumption at an endpoint. Use $3.1415926535<\pi<3.1415926536$ and $0.7978845607<\sqrt{2/\pi}<0.7978845609$, for instance by the alternating arctangent series in $16\arctan(1/5)-4\arctan(1/239)$ and squaring.

\textbf{Scalar integral.} The program checks $0<a\le8$. On $[0,9]$ use composite Simpson with 2048 equal steps of length $t=9/2048$. The fourth derivative of the integrand before the constant factor is bounded by 20000. The derivatives of $e^{-x^2/2}$ through order four have magnitude at most three by its Gaussian characteristic function. The derivatives of $\operatorname{sech} x$ have bounds $1,1,1,11,57$ through order four by differentiation using $\tanh x$ and $1-\tanh^2 x$. Apply the product rule with $\sqrt a\le3$. Hence the absolute quadrature error is at most $9t^4\cdot20000/180$. The omitted integral is at most $e^{-81/2}/9<10^{-16}$.

For $0\le x\le4$ the helper decay encloses $e^{-x}$ at a fixed-point input by taking reciprocals of positive Taylor sums for $e^x$. The tail beyond term 60 is at most term 60 by a geometric comparison. Each term rounds outwards. For a rational input use its upper and lower roundings in reverse order. For mesh index $j$ use $z_j=\exp(-jt\sqrt a)$, $g_j=\exp(-(jt)^2/2)$, and $c=\exp(-a/2)$. The integrand is $2cg_j z_j/(1+z_j^2)$, increasing in each variable on the required unit intervals. Start $z_0=g_0=1$, multiply $z$ by a fixed decay each step, and multiply $g$ by a ratio that starts at $\exp(-t^2/2)$ and is multiplied successively by $\exp(-t^2)$. Fixed-point upward and downward products preserve enclosure. The code clips the upper $z$ to one. The final weighted sums and explicit errors are rational.

\subsection{From a strict rate to exact signs}

At any fixed $\beta>p_*$ use a rational internal rate $p$ strictly between them. The proof of Part B Section~4 gives a finite descent to $v<10^{-3}$. At this rate finite degree choices and the resulting variances use only rational arithmetic. If desired enumerate finite sequences of degree pairs and test the recursions until one reaches that tolerance. Some finite sequence exists by the strict improvement on a compact interval. It can be fixed in the algorithm. For $\beta=17/40$ choose $p$ in $(0.42499,0.425)$, for example $84999/200000$.

From there use the fixed additional cubic stages, cap enumeration, rounding, correction and validation of Part R Sections~2--4. Choose the minimum correction parameter and validation density to fit the smaller positive slack. For the stated example $2^{22}$ and $2^{-22}$ suffice, since $6/(64\cdot2^{22})+2^{-22}<0.000005$. All chosen pre-tail degrees are fixed constants. Even when very large they only change constants in the polynomial bit cost, since a fixed number of products of rational matrices with one common denominator per operand have polynomial bit size with a fixed exponent. The cubic tail runs round after each complete stage as in Part R. The limsup and coupling arguments apply unchanged. This proves the uniform decoder theorem.

\paperpart{D}{Optimal squared error and sign error}

Use the programs of Part B, with its successive small cap exponents. Part F Section~2 proves attainment of $p_*$. This result uses a Bernoulli mask of fixed density $0<p<1$. All limits of losses are in probability, uniformly over preselected real sign Hadamards. The infima are over \textbf{fixed} programs after taking this limit for each one.

For sign decisions take a single output of a program as a score, round to its sign on the unobserved entries with any tie convention, and fill the observed entries correctly. Require that the score in the formal sign gauge, conditional on a missing entry, be a polynomial of the independent normal coordinates that is \textbf{not identically zero}. The restriction rules out extracting signs from smaller-order errors after the leading score cancels. Let $L(p)$ denote the infimum of the limiting fractions of wrong signs among all $n^2$ entries for these decisions. Write $\Phi$ for the standard normal distribution function.

\textbf{Theorem.} For $p\le p_*$ let $b$ be the greatest $v>0$ satisfying
\[
 w_k(s_d(v),p)\ge v\qquad\text{for all }d,k\ge 1 .
\]
Set $S=\inf_d s_d(b)$ and $e(v)=\inf_d e_d(v)$. Then $0<S<\infty$ and
\[
 D(p)=e(b),\qquad L(p)=(1-p)\Phi(-1/\sqrt S).
\]
For $p>p_*$ both infima vanish. In particular, for $0<p\le 0.42480$,
\[
 D(p)\ge 0.36976366,\qquad L(p)>0.136.
\]
These conclusions do not bound the performance of general algorithms.

\subsection*{Squared error}

The defining set for $b$ is nonempty by Part B Section~4 and attainment at the endpoint. It is relatively closed on the positive axis by continuity of all finite maps and bounded above by $v_0=(1-p)/p$ since the initial masked sign can be used on its own. Thus it has a greatest element. The scalar cubic as in Part B Section~4 forces $S>0$ and any finite $s_d(b)$ gives an upper bound. The two-span lower bound (2) of Part B gives
\[
 D(p)\ge (1+1/b+1/S)^{-1}=e(b)
\]
by the definition of $s_d$.

There are attainable pure B estimates of mean one with variances arbitrarily close to $b$ from above, allowing equality. Start at $v_0$. On $[b+\delta,v_0]$ if nonempty, every variance has a strictly decreasing finite pair of degrees by maximality of $b$. A finite selection gives a uniform positive available decrease by continuity and compactness. No step from $v\ge b$ can go below $b$ by monotonicity. Thus finitely many steps give a variance in $[b,b+\delta]$. Now fix $d$ and use the unconstrained matrix projection $P$ of Part R Section~1 on this last input. This is a permitted output with limiting loss $e_d(v)$. Let $\delta$ decrease to zero with $d$ fixed, then take the infimum over $d$. Continuity gives the reverse bound. This argument only selects a sequence of fixed programs.

\subsection*{Decisions on missing cells}

For each fixed score, the empirical law in the sign gauge conditional on a missing entry converges weakly in probability to its formal polynomial law. Indeed use Part C on the finite vector of independent normal coordinates and the primitive, before evaluating the polynomial. Joint moments determine the law of that vector by exponential integrability. Convergence in probability of all moments implies weak convergence in probability by taking almost surely convergent further subsequences for the countable moment list. The two primitive values are separated and the missing mass tends to $1-p>0$. Apply the continuous polynomial map and use the normalized Frobenius approximation, which changes a vanishing fraction of cells by more than any fixed tolerance. All these arguments apply along any sequence of targets. A nonzero polynomial of independent normals has zero probability of being zero, by induction on the number of variables and the finite root bound in one variable. Thus the Hamming fraction converges to $1-p$ times the probability of a negative gauged score. Ties have negligible effect.

Use the finite spans from Part B Section~4 at the end of the program. After scalar substitution, on the missing branch the whole score is an odd polynomial in the pure A generators. Indeed the initial masked sign vanishes there, the other B generators have such scalar representations and the A generators themselves are linear inputs. If all A means vanish, symmetry gives conditional error $1/2$. Otherwise let $R=1+\sqrt{s'}G$ be the least-variance A combination of mean one. By Part B, $s'\ge S$. Subtracting appropriate multiples of $R$ from every generator leaves only centered Gaussian directions orthogonal to $G$, hence independent of it. In these coordinates the score is an odd polynomial $f(R,Z)$, where $Z$ lists independent standard normals independent of $G$. Oddness refers to simultaneous negation of all inputs.

Introduce an equiprobable auxiliary sign $J$ independent of $(G,Z)$. The probability that $f(1+\sqrt{s'}G,Z)$ is negative equals the average classification error of the sign of $f(J+\sqrt{s'}G,Z)$ for $J$, by symmetry and absence of ties. Comparing the two translated Gaussian densities shows the best classifier uses the sign of its first input, with error $\Phi(-1/\sqrt{s'})$. The independent $Z$ cannot improve it. This proves the lower bound since the error increases with $s'$. The auxiliary sign is a proof device and imposes no distribution on the target.

For equality use the same finite descent toward $b$ as above and the \textbf{constrained} final matrix projection of degree $2d+1$ from Part R. Its gauged limit is $1+\sqrt{s_d(v)}G$, independent of the mask. Take the sign, let $v$ approach $b$ for fixed $d$, then take the infimum over $d$. For $p>p_*$ descend to arbitrarily small positive input variance by Part B and use the cubic matrix step, which has $s_1(v)\to0$. This proves the sign assertion above threshold as well.

\subsection*{Numerical consequence}

The lower comparisons apply at \textbf{every} barrier variance, using the corresponding $S$ in the argument. At $p\le0.42480$ use $v=21/25$ by Part F Section~2. There $e(v)\ge0.36976366$, so $a=1/e(v)-1-25/21<0.717^2$. The sign loss is at least $(1-p)\Phi(-\sqrt a)$. Integrating $e^{-t^2/2}\le1-t^2/2+t^4/8$ and using $1/\sqrt{2\pi}<0.399$ gives the strict lower bound
\[
 0.5752\left[\tfrac12-0.399\left(x-\tfrac{x^3}6+\tfrac{x^5}{40}\right)\right]>0.136,\qquad x=0.717 .
\]

\paperpart{L}{Fixed Lipschitz networks with memory}

\subsection*{Theorem}

Start with the observed array $O\circ H$ from one Bernoulli mask of fixed density $0<p<1$. Use any fixed finite network with arbitrary reuse of earlier outputs. Parameters and functions can depend on $p$ and the network, independently of $n$ and the preselected sign Hadamard. Allow these operations on the sign scale.

\begin{enumerate}
\item Linear combinations and restriction by the mask or its complement.
\item An odd globally Lipschitz function of any finite list of inputs, applied at each cell. The function may differ between the observed and missing branches. Oddness means under simultaneous sign reversal. The original observed array may be among the inputs.
\item Singular-value transformation by any odd globally Lipschitz function $f$ on the real line. Specifically, for $X/\sqrt n=V\Sigma W^\top$ use $\sqrt n V f(\Sigma) W^\top$, applying $f$ to the diagonal.
\item Alternating odd matrix products as in Part B, where each operand is the result of a \textbf{bounded} transformation from item 3. The functions, bounds and original inputs can differ between operands.
\end{enumerate}

The joint empirical law of all scores, multiplied cell by cell by the true signs and accompanied by the mask, has a deterministic weak limit with convergence of second moments, in probability uniformly over preselected $H$. Over these networks the infimum of the limiting normalized squared errors is exactly $D(p)$ in Part D. For sign decisions overwrite observations correctly and require the limiting score on a missing cell to have no atom at zero. The infimum of the limiting Hamming fractions on the whole grid is exactly $L(p)$ in Part D.

Thus even with optimal choices of fixed Lipschitz functions and arbitrary finite memory the two losses jump from positive values to infimum zero as $p$ passes $p_*$. The sign statement excludes decisions that read smaller-order information from an atom at zero. The theorem does not cover programs whose architecture or weights vary with the order.

\subsection{Two facts about finite formal scores}

Call an expansion attainable if it is the formal output of a fixed Part B program. Finitely many such programs can be run together. Write $I_n(x)$ for the ideal realization of an expansion $x$. Use the normalized physical norm $\|X\|_{\rm av}=\|X\|_F/n$. For an array on matrix scale $Z=X/\sqrt n$ this is the normalized Schatten 2-norm, using trace divided by $n$.

\textbf{Entry law.} Ideal realizations of any fixed list have a joint gauged empirical limit given by the formal Gaussian and primitive coordinates. This holds for all continuous test functions of at most polynomial growth by joint moment convergence of the underlying Gaussian coordinates with the primitive, the moment determinacy and subsequence argument in Part D, and higher even moments for the tails. For clarity, the substitution errors in the scalar expansions have a power saving in normalized Frobenius norm and maximum at most $n^{o_{\Pr}(1)}$ by Part C. For each fixed $r>2$, the empirical $r$th absolute moment of such an error is at most its empirical second moment times its maximum to the power $r-2$, hence tends to zero in probability. In particular the limiting norm of any fixed difference is its formal Hilbert norm. At a finite list of attainable inputs, the two-span construction of Part B Section~4 supplies a common list of attainable pure A generators. Every input on the missing branch is an odd polynomial of the gauged A generators. On the observed branch it is a polynomial of them, since the observed sign is one in this gauge. The generators are available as formal program outputs by the indicated substitutions and subtractions in that construction.

\textbf{Singular moments.} For each finite expansion $x$, the empirical singular-value measure of $I_n(x)/\sqrt n$ converges in probability with all moments to a deterministic compactly supported measure. Indeed in the matrix algebra $x$ is a finite noncommutative polynomial of positive atoms and adjoints by triangular inversion, as in Part B Section~2. In the formal word representation each atom acts by a creation plus a deletion, of operator norm at most two in total. The polynomial acts by a bounded operator $A_x$. For any fixed $j$ the normalized trace of $(Z^\top Z)^j$, $Z=I_n(x)/\sqrt n$, converges to
\[
 \langle 1,(A_x^* A_x)^j 1\rangle\le\|A_x\|^{2j}.
\]
Indeed it is the inner product with the unit after passing to $U^\top Z$. Inversions and successive products on ideal inputs have the power-saving normalized norm errors of Part B Section~2 and Part C, so this calculation works for the ordinary products here. Equivalently each fixed ideal factor has scaled operator norm bounded by every positive power with high probability, preserving the power saving by telescoping. These moments are those of the spectral measure of $|A_x|$ at the unit on $[0,\|A_x\|]$. Even moments suffice by passing to squares. Tightness and higher moments give the asserted convergence, including integration against continuous functions of any fixed polynomial growth.

\subsection{Approximating a network by attainable expansions}

For every finite list of network outputs and every $\epsilon>0$ we can find joint attainable expansions whose ideal realizations differ from the outputs by at most $\epsilon$ in normalized norm with probability tending to one. For an induction on gates, each network operation is globally Lipschitz in those norms with a constant independent of $n$. For singular transformations use symmetric dilation and squared eigenbasis overlaps as in Part C Section~5. Treat an alternating product and its bounded spectral transforms as a single function of the inputs before transformation, duplicating transforms if needed. Telescope the product with all other transformed factors bounded in operator norm on matrix scale. Thus it suffices to approximate each gate on \textbf{ideal attainable} inputs to any requested fixed tolerance.

For an entry gate the target in the gauge is the same function of the gauged inputs by oddness. Substitute the common pure A generators above. Their joint law on either mask branch is a finite possibly singular translated Gaussian. Polynomials in those generators are dense in its $L^2$ space. For example restrict to the affine support, use independent normal coordinates obtained by linear combinations and translations, and use Hermite completeness or the exponential moment argument of Part F Section~1. On the missing branch approximate under the equal mixture of this Gaussian and its reflection, which also has all exponential moments. The desired function of the generators is odd there, so antisymmetrizing gives an odd polynomial with arbitrarily small error. On the observed branch any polynomial is implementable by padding each even-degree monomial with one factor of the observed sign in physical coordinates. Mask selectors combine the branches. These are attainable outputs. The entry law gives the desired normalized error because the fixed functions have at most polynomial growth after substitution. The ideal realization of the resulting formal polynomial agrees with the polynomial evaluated at ideal generators to vanishing normalized error by Part B Section~2.

For a singular gate approximate $f$ by an odd polynomial on a symmetric interval containing the limiting singular support and its reflection. This is possible by uniform polynomial approximation and antisymmetrization. Its physical operation is a linear combination of alternating odd matrix powers. By singular moment convergence the approximation error on matrix scale is arbitrarily small in any fixed normalized Schatten $q$-norm, $q\ge 2$, since the $q$th power of the scalar error is continuous with polynomial growth. For a product of $l$ transformed factors use $q=2l$. Hölder for normalized Schatten norms and telescoping give the approximation in normalized Schatten 2-norm, since exact bounded factors and their polynomial approximants have bounded $q$-norms with high probability. After expansion the matrix polynomial is attainable. Again Part B Section~2 applies to the ideal inputs. This proves the induction.

Take approximations for a sequence of tolerances tending to zero. Their formal expansions are Cauchy in the common Hilbert norm by the physical triangle inequality and convergence of ideal differences. Hence their joint scalar realizations converge in $L^2$ on the common Gaussian and primitive space. For bounded Lipschitz test functions, the normalized norm approximations and Cauchy--Schwarz now give the asserted deterministic weak limit for the network, jointly with the mask. The triangle inequality gives second moments as well, applying it to sums if needed. All estimates hold for any sequence of preselected targets.

Consequently every limiting squared error is at least $D(p)$. For an admissible final decision, the missing-branch sign errors of the approximating formal scores tend to those of the network by the no-atom condition. The approximants eventually have nonzero missing polynomial, since otherwise the limiting score would vanish there in $L^2$ along a subsequence. Their loss is at least $L(p)$ by Part D. This proves both lower bounds.

\subsection{Approximating attainable expansions by networks}

Conversely every attainable ideal output can be approximated to each fixed positive tolerance in the same sense by a network. Work with the formal operations of the Part B program. On ideal inputs, ordinary pointwise products and alternating odd matrix products implement the corresponding formal operation to vanishing normalized error by Part B Section~2. For entry products clip the arguments separately to a fixed large interval before multiplying. This is a globally Lipschitz odd function, and the entry law makes the limiting error as small as desired when the interval is enlarged. For matrix products clip each scaled singular value at a fixed level above its limiting support. The normalized Schatten $2l$ error tends to zero for $l$ factors, by the singular moment result. The unmodified factors have bounded normalized Schatten $2l$ norms with high probability. The same telescoping inequality handles the product. Choose these fixed gates for the desired ideal inputs first, then approximate their inputs to sufficient accuracy using their finite Lipschitz constants. This backward choice of tolerances terminates because the program is finite. Linear combinations and selectors need no approximation on ideal inputs. Thus the squared risk infimum is at most $D(p)$.

For sign loss one detail is needed. A network approximating a regular formal score might itself have a limiting atom at zero. There is an auxiliary network score $T$ whose missing law has no such atom. Apply the constrained cubic matrix step of Part R to $X_0=O\circ H/p$, replacing its odd polynomial on singular values by an odd Lipschitz function agreeing with it on a symmetric interval larger than the limiting support. The singular moment argument yields the exact formal limiting entry law $1+\sqrt{s_1(v_0)}G$, independent of the mask, with positive variance. Given an approximating score $Y$, use $Y+cT$. Its joint limiting distribution with $T$ exists by Section~2. Conditional on missing, $T$ is nonzero almost surely, so at most countably many constants $c$ create an atom at zero, by the distribution of $-Y/T$. Choose an arbitrarily small fixed $c$ outside this set. The added normalized error can be made arbitrarily small. For a nonvanishing formal polynomial target the missing law has no atom at zero, so these approximations approach its sign loss as the tolerance decreases, by bounding sign changes by the mass within a fixed margin plus the squared error divided by the squared margin. Taking the infimum proves the matching upper bound.

\paperpart{A}{Correcting a small global error fraction}

Part R Section~4 gives the sampling coupling and the order of limits. The failure bound below tends to zero as the correction parameter $t$ grows.

We give the details because a few entire lines can be wrong at this point. Use normalized $U=H/\sqrt n$, rounded $X$ on the same scale, and suppose the global error fraction is at most $\eta$. In three new independent masks of common density $b$ put
\[
 Y_l=X+M_l\odot(U-X)/b=U+E_l,\qquad
 Z'=Y_1+Y_3-Y_1Y_2^\top Y_3 .
\]
Round $Z'$ to normalized signs for the next stage. The scaled error is the negative of
$\sqrt n E_1U^\top E_3+\sqrt n Y_1E_2^\top Y_3$.
For the second term condition on both outside masks. All outside entries are bounded by $3/(b\sqrt n)$ and only $\eta n^2$ centered entries in the middle can vary. The sum of squared ranges in a scaled cell is at most $324\eta/b^6$. For the first term on a row with error fraction $\le\eta^{1/4}$ condition on $E_1$ only. That row of $E_1U^\top$ has squared norm at most $4\eta^{1/4}/b^2$, giving sum of squared ranges at most $16\eta^{1/4}/b^4$. For a good column transpose and reverse the conditioning. At most $\eta^{3/4} n$ rows and as many columns are bad. Outside their intersection Hoeffding at $1/2$ in the two conditionings bounds the error probability per cell by
\[
 4\exp(-c_0 b^6/\eta^{1/4})
\]
for an absolute $c_0>0$. Within the intersection charge all cells, at most fraction $\eta^{3/2}$.

Use $\eta_j=t^{-39(4/3)^j}$, $b_j=2^{-j-\lceil\log_2(64t)\rceil}$ for $j=0,1,\ldots$, stopping just after the first stage with $\eta_{j+1}<n^{-2}$. The schedule can instead stop after $4\lceil\log_2\log_2(n+2)\rceil+4$ stages regardless of the errors, which avoids noninteger powers in the algorithm. At every stage $\eta_j^{3/2}\le\eta_{j+1}/2$. By Markov the conditional failure probability is at most $8\eta_{j+1}^{-1}\exp(-c_0 b_j^6/\eta_j^{1/4})$. These bounds have sum $o(1)$ even over the infinite schedule. Indeed $b_j^6/\eta_j^{1/4}$ starts at least a constant times $t^{39/4-6}$ and increases by a factor at least $t^{39/12}/64$ each stage, whereas $\log(1/\eta_{j+1})$ grows by a factor $4/3$. Induction gives exact signs. Arithmetic on the sign scale replaces the cubic by a product divided by $n$ and uses dyadic masks.

\paperpart{N}{Noisy observations with known reliability}

\subsection{Which channels permit arbitrarily small error?}

Consider a binary-input memoryless symmetric channel in its posterior-mean representation. Draw a reliability $\lambda\in[0,1]$ with law $\nu$, then a sign $S$ with $\Pr(S=1\mid\lambda)=(1+\lambda)/2$. Put $Z=\lambda S$. Independently at each cell, report
\[
 X_{ij}=H_{ij} Z_{ij},\qquad q=\mathbb E\lambda^2\in(0,1).
\]
The magnitude of the report gives the reliability. For an auxiliary uniform sign $J$ independent of $Z$, $\mathbb E[J\mid JZ]=JZ$. Thus $q$ is the squared norm of the posterior mean, also called the $\chi^2$-capacity. No prior on $H$ is imposed. An erasure channel of observation probability $q$ has $\lambda\in\{0,1\}$. A binary symmetric channel has $\lambda=\sqrt q$ and flip rate $(1-\sqrt q)/2$. A sign in additive Gaussian noise of variance $\tau>0$ gives another example by reporting $\tanh((H_{ij}+\sqrt\tau\,G_{ij})/\tau)$ with independent standard normal $G_{ij}$.

Use the programs of Part B or the networks of Part L starting from $X$, without a separate mask or branch selectors. All operations use the observed scores. Keep the same cap convention for programs. Take the infima $D_\nu,L_\nu$ of limiting squared and sign errors, respectively, over each class as in Theorem~\ref{thm:risk}. Count sign errors everywhere and require the limiting gauged score to have no atom at zero. Write $\mathrm{E}(q)$ and $\mathrm{B}(q)$ for the erasure and binary symmetric reliability laws just specified.

\begin{theorem}[Comparison of observation channels]\label{thm:channels}
Each class gives the same $D_\nu,L_\nu$, with all limits in probability uniformly over preselected targets. The two infima vanish together. At fixed $q$,
\[
 D_{\mathrm{E}(q)}=D(q)\ \le\ D_\nu\ \le\ D_{\mathrm{B}(q)}.
\]
There is a threshold $q_{\rm B}$ with
\[
 0.510\le q_{\rm B}\le0.511
\]
such that $D_{\mathrm{B}(q)}=0$ precisely for $q>q_{\rm B}$. Thus at $q\le p_*$ every channel has positive limiting error infima, and at $q>q_{\rm B}$ every channel has zero infima. For $p_*<q\le q_{\rm B}$ the two extreme channels have different answers.
\end{theorem}

For example, at $q=1/2$, erasures allow exact recovery by Theorem~\ref{thm:recovery}, but independent flips at rate $(1-1/\sqrt2)/2$ force a limiting error fraction above $7.65\%$ for these fixed estimators. The flip transition lies between $14.257\%$ and $14.293\%$. At a fixed $14\%$ flip rate one can make the limiting error arbitrarily small by choosing a sufficiently large fixed estimator. Parts S and V turn this approximation into exact recovery for every preselected target.

The extremal role of these two channels at fixed $\chi^2$-capacity is classical in channel comparison, see Roozbehani and Polyanskiy~\cite[Lemma 2]{rp}. We give the short scalar argument in Section~4. What requires proof here is that the comparison survives optimization over the specified matrix algorithms with memory.

\subsection{The joint law with several primitive variables}

We first justify the extension of Parts T and C needed for nonbinary reports. Orthonormalize $1,Z,Z^2,\ldots$ in $L^2$ of the law of $Z$, skipping dependent powers. Denote the nonconstant basis elements by $\xi_c$. Every polynomial uses only finitely many of them, and every fixed basis element is bounded. Make a primitive leaf of type $c$ for each $H\circ\xi_c$, where $\xi_c$ is evaluated on the independent array of $Z$'s. A scalar product label still contains at most one primitive. Require all isomorphisms and automorphisms to preserve types. For any fixed finite list of distinct A words the conclusion of Theorem~\ref{thm:joint} now holds with $Z$ in place of $\xi$, independently of the limiting normals.

Here are the details of the extension. In the injective sums different leaves still use distinct \emph{cells}. Two evaluations with the same set of cells are orthogonal unless the type at each cell agrees. Thus the factorial second-moment estimate is unchanged. The coloring proof for each fixed ordered tensor uses independent cells after assigning separate colors to the leaf positions. For each position it requires a bounded centered multiplier, with constants now depending also on the finitely many types. Independence of variables of different types at the same cell is never used.

On an identified cell of two sums use the finite expansion
\[
 (H_{ij}\xi_c)(H_{ij}\xi_d)=
 \delta_{cd}+\sum_f \mathbb E[\xi_c\xi_d\xi_f]\,H_{ij}(H_{ij}\xi_f).
\]
An integrated pair therefore vanishes unless its types coincide. A retained pair has a bounded coefficient and one recorded variable, so the direct sum estimates of Part C apply term by term. All estimates on coefficient norms, collisions and partial matchings ignore types. For fully integrated comparisons, a surviving bijection preserves types on every matched leaf. Any untyped isomorphism among these bijections is then a typed isomorphism, so (2) and (3) of Part T apply without additional leading terms. The count in a surviving deletion is the typed automorphism count. This gives the same normalized creation and deletion rules. For an entry polynomial first multiply all primitive functions at one cell by ordinary polynomial multiplication in $Z$, expand in the basis, then multiply in the A factors as in Part C Section~3. There is only one primitive per summand at that stage. These arguments prove the two multiplication rules. Averaging the Hermite expansion as in Part C Section~5 proves the asserted joint moments. Boundedness of $Z$ gives moment determinacy jointly with the Gaussian coordinates.

In particular the formal scalar coordinates are independent normals and one independent $Z$. The matrix coordinates use the typed B atoms and their adjoints. The triangular inversions, perturbation estimates and cap choices of Parts B and C are unchanged. The resulting limits hold for each fixed program, including for sign errors under the no-atom condition.

\subsection{The scalar transfer and the obstruction with memory}

Use the matrix transfer $s_d(v)$ of Part B. The initial pure B estimate is $X/q$, with variance $v_0=(1-q)/q$, since $\mathbb E Z=\mathbb E Z^2=q$. For $R=1+\sqrt{s}G$ independent of $Z$, let $m_{\nu,k}(s)$ be the least squared residual for fitting one by a polynomial in $(R,Z)$ of odd total parity and degree at most $2k+1$. Set
\[
 w_{\nu,k}(s)=\left(1/m_{\nu,k}(s)-1-1/s\right)^{-1},\qquad
 W_\nu(v)=\inf_{d,k\ge1} w_{\nu,k}(s_d(v)).
\]
Each $w_{\nu,k}(s)$ is finite and positive. Indeed the noisy report alone has residual $1-q$, and adding it to the linear fit by $R$ strictly improves that fit since the residual has inner product $qs/(1+s)>0$ with $Z$. A zero residual is impossible even using all functions of the pair to estimate an auxiliary uniform sign from $(J+\sqrt{s}G,JZ)$, since $\Pr(\lambda<1)>0$ and the Gaussian densities overlap. The two risks for an odd polynomial agree by sign symmetry. The finite residuals are continuous for $s>0$. Polynomial relations on the support are independent of $s$ since each Gaussian has full support, so one may use a fixed independent basis of the span.

By Part R (1) the variance $w_{\nu,k}(s)$ is attained with mean one and zero pure linear Gaussian coefficient. The remaining noise is a combination of positive B atoms, since a Gaussian coordinate multiplied by a centered primitive belongs to B. Conversely that coefficient must vanish in a pure B output. These scalar polynomials are implementable on the physical pair because of simultaneous oddness. Ignoring $R$ and using $Z/q$ shows $w_{\nu,k}(s)\le v_0$. As in Part B, averaging away additional independent Gaussian noise preserves parity and the zero linear coefficient. Hence each scalar transfer is nondecreasing in $s$, and $W_\nu$ is nondecreasing in $v$.

Call $v>0$ a barrier if $W_\nu(v)\ge v$. If there is one, let $b$ be the largest. Indeed the barrier set is relatively closed by the finite inequalities and lies in $(0,v_0]$. Write $s(v)=\inf_d s_d(v)$ and $e(v)=\inf_d e_d(v)$ as before. At a barrier $s(v)>0$ since the scalar cubic ignoring $Z$ has transfer tending to zero as $s\downarrow0$. We claim
\[
 D_\nu=e(b),\qquad
 L_\nu=\Pr\{Z+\tanh((1+\sqrt{s(b)}G)/s(b))<0\}.                 \tag{1}
\]
Without a barrier both infima are zero.

To see the lower bound, keep the two spans of Part B Section~4. The matrix argument is identical on the larger alphabet. The pure A generators of unit mean and all unit-mean combinations in their span have variance at least $s(b)$ whenever the B bound is $b$. For the reverse implication, every scalar expression is an odd polynomial of $Z$ and the A generators after substituting the B representations. Subtract A generators to cancel the pure Gaussian linear component, as in Part B. For any resulting pure B combination of mean one, reduce the A span to its minimum-variance unit-mean element $R'$ and centered independent Gaussian directions. Averaging over the latter leaves an odd polynomial of $(R',Z)$ with no pure linear Gaussian coefficient. Its variance is at least $w_{\nu,k}(s')\ge w_{\nu,k}(s(b))\ge b$ with $s'=\operatorname{Var}(R')\ge s(b)$ for some $k$, using continuity at $s(b)$ and the barrier inequalities. If all A means vanish, averaging leaves an odd function $f(Z)$. Then
\[
 1=\mathbb E f(Z)=\mathbb E[Zf(Z)]\le\sqrt{q\,\mathbb E f(Z)^2}
\]
since both conditional expectations given $\lambda$ are $\lambda f(\lambda)$, also at zero. Thus its variance is at least $v_0$. This also initializes the induction. Orthogonality of the noise spans gives the lower squared error $(1+1/b+1/s(b))^{-1}=e(b)$.

For decisions, use the independent uniform sign $J$ as in Part D. After the same reduction, the available informative coordinates in the scalar model are $JZ$ and $J+\sqrt{s'}G$ with $s'\ge s(b)$, or just $JZ$ if all A means vanish. Indeed write $R'=1+\sqrt{s'}G$ and let $N$ collect the remaining orthogonal centered Gaussian directions. Reflecting all inputs by $J$ takes $(R',Z,N)$ to $(JR',JZ,JN)$. Conditional on $J$, the Gaussian noises retain their joint law. By oddness and absence of ties, classification error for $J$ equals the original probability of a negative gauged score. The extra directions convey no information. More Gaussian noise cannot lower the Bayes error. At variance $s(b)$ the posterior odds give the decision in (1), by adding the two log likelihood ratios, or by taking the sign of the sum of the two separate posterior means. At $|Z|=1$ the report decides. There is no tie, and the error is strictly positive because some reliabilities are less than one.

For equality, starting at $v_0$, descend by finite pairs of degrees to within any tolerance of $b$, or of zero if there is no barrier. Indeed on each compact interval above that target finite subcovers give a uniform available decrease as in Part D, and monotonicity prevents crossing a barrier. The unconstrained final projection approaches $e(b)$. The constrained one gives the Gaussian coordinate at variance approaching $s(b)$, independent of $Z$ in the limit. The decision in (1) is approached by odd polynomials approximating the hyperbolic tangent in the symmetric Gaussian mixture. Take nonconstant polynomials so that conditional on $Z$ there is no atom at zero. With no barrier the last matrix cubic alone suffices. All these approximations use successive fixed estimators.

The same infima hold for the networks. In Part L the only change in approximating an entry gate is to use the joint list of A generators and $Z$, with its law symmetrized by simultaneous sign reversal. This vector has exponential moments of every order. The Laplace transform argument of Part F gives polynomial density also for this vector, by restricting the transform to each real line. Antisymmetrization supplies odd approximants. For the transfer of sign loss, an approximating polynomial can now vanish on a set of positive probability even if its overall norm is positive. In either approximation direction add an arbitrarily small multiple of the constrained matrix cubic on $X/q$. Its gauged limit is a nondegenerate shifted Gaussian by Part C and the typed extension, and it is available also by the Lipschitz spectral cutoff of Part L. The ratio argument there avoids all atoms at zero for all but countably many multiples. For a regular target $F$ and an approximant $Y+cT$ using the auxiliary score $T$, sign disagreement has probability at most
\[
 \Pr(|F|\le\eta)+\eta^{-2}\mathbb E|Y+cT-F|^2.
\]
Take $\eta$ small, then the approximation error and $|c|$ small, avoiding the countable exceptional set. The remaining singular-moment, truncation and approximation arguments of Part L use only the word representation and joint entry law proved above. This proves (1) in both classes.

\subsection{Comparing channels at equal squared reliability}

Let $m_\nu(s)=\inf_k m_{\nu,k}(s)$. By the same density argument this is the Bayes squared error from $(J+\sqrt s G,JZ)$. Let $T=\tanh((J+\sqrt s G)/s)$ be the Gaussian posterior mean. Conditional on $T$ and $\lambda$, the report sign is $u=\pm1$ with probabilities $(1+u\lambda T)/2$, yielding posterior mean $(T+u\lambda)/(1+u\lambda T)$. At $\lambda=0$ either sign gives the same value. Averaging the posterior variance yields
\[
 m_\nu(s)=\mathbb E\frac{(1-T^2)(1-\lambda^2)}{1-T^2\lambda^2}.             \tag{2}
\]
For each $T$ the integrand is concave in $\lambda^2$. Its chord between zero and one gives the erasure lower bound, and Jensen gives the binary symmetric upper bound. The reliability is independent of $T$. In particular
\[
 (1-q)M(1/s)=m_{\mathrm E(q)}(s)\le m_\nu(s)\le m_{\mathrm B(q)}(s).
\]

For $s(v)>0$, put $a=1/s(v)=1/e(v)-1-1/v$. As in Part F, taking the infimum in $d$ before the infimum in $k$ gives
\[
 W_\nu(v)=\left(1/m_\nu(s(v))-1-a\right)^{-1}.
\]
Thus $v$ is a barrier exactly when $m_\nu(s(v))\ge e(v)$. If $s(v)=0$ there is no barrier for any channel. The barrier sets are therefore nested in the order of the scalar errors. Since $s(v)$ is nondecreasing, so is $e(v)=(1+1/v+1/s(v))^{-1}$ with the zero convention at $s(v)=0$. Equation (1) gives the claimed comparison of squared errors. The erasure barrier condition agrees exactly with Part F, including its initial variance. This also explains why omitting explicit mask selectors causes no loss here. We make no corresponding ordering claim for positive sign errors. Still $4L_\nu\ge D_\nu$. At a barrier, the Bayes sign decision used in (1) has squared error four times its sign error, and the posterior mean can only improve it. Its Bayes squared error is $m_\nu(s(b))\ge e(b)$ by the barrier inequality. Without a barrier the assertion is immediate. In particular at $q\le0.42480$, Theorem~\ref{thm:risk} gives $L_\nu\ge0.36976366/4>0.0924$ for every such channel.

For the binary symmetric channel (2) decreases with $q$, so the set of $q$ admitting a barrier is an initial interval. The endpoint belongs to it if it lies in $(0,1)$. Indeed near any such endpoint $v$ is bounded above by $(1-q)/q$ and bounded away from zero by the cubic estimates ignoring the report. The inequalities for each finite $d,k$ are closed jointly in $(v,q)$ there. For the scalar Gram use the odd powers of $R$ and $Z$ times the even powers of $R$, since $Z^2=q$. Both report signs have positive probability. Taking a convergent subsequence of barriers proves the assertion.

\subsection{Certifying the binary symmetric threshold}

For $\nu=\mathrm B(q)$ the integral in Part F (2) for $M(a)$ gives $m_\nu(1/a)$ upon replacing $\operatorname{sech}(y)$, $y=\sqrt a\,x$, by
\[
 K_q(y)=\frac{(1-q)\operatorname{sech} y}{1-q\tanh^2 y}
 =\frac{\sqrt{1-q}}2\big(\operatorname{sech}(y+h)+\operatorname{sech}(y-h)\big),
 \qquad h=\operatorname{arctanh}\sqrt q .
\]
This follows from (2) by averaging over the symmetric Gaussian mixture. The shifted form preserves the derivative and tail bounds used for Simpson integration in Part F Section~3. With $z=e^{-y}$, the rational expression used in \texttt{channels.py} is
\[
 K_q(y)=\frac{2(1-q)z(1+z^2)}{(1-q)(1+z^2)^2+4qz^2}.
\]
The numerator and denominator separately increase in $z\ge0$, so taking opposite endpoints encloses the quotient. For the check in \texttt{F.recheck.py}, the factor $(1+u)/((1+u)^2+4qu/(1-q))$ decreases in $u=z^2$. The two checks otherwise use the respective arithmetic of Part F. The following table gives the parameters of the two barrier tests and descending grids. The Gaussian test is explained in Section~6.
\begin{center}\small
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Channel & Lower test & Barrier $v$ & Upper test & Steps & End $v$\\
\midrule
Binary symmetric ($q$) & 0.510 & $27/40$ & 0.511 & 311 & 0.205890\\
Gaussian ($\gamma$) & 0.781 & $18/25$ & 0.783 & 193 & 0.074183\\
\bottomrule
\end{tabular}
\end{center}

At $q=0.510$, $v=27/40$, the first calculation gives
\[
 0.30606008\le e(v)\le0.30606539,\qquad m_{\mathrm B(q)}(s(v))\ge0.30618978.
\]
Use the unrounded lower spectral bound to upper bound $a$ as in Part F. This proves a barrier. In particular at $q=1/2$ the same $v$ remains a barrier for flips, so $D_{\mathrm B(1/2)}\ge0.30606008$ and $L_{\mathrm B(1/2)}>0.0765$. At $q=0.511$ start at $956948/10^6$, rounding $v_0$ upwards. Use the unrounded upper spectral bound at each step to lower bound $a$. Substituting that lower bound into the entire scalar transfer gives an upper bound by monotonicity in $s$. Bound the integral upwards there and round the next variance upwards. The 311 strict decreases recorded in \texttt{channels.log} reach $205890/10^6<0.21$. Starting again at $0.21$, ignore $Z$ at the scalar step and use $d=k=3$ in the matrix and scalar projections of Part R, setting the observed fraction to zero in the scalar residual. Rounding up in millionths gives $153091,56542,2268,1$. The cubic tail of Part R applies. A barrier would be at most $v_0$ and would bound every one of these upper iterates from below, which is impossible. This proves Theorem~\ref{thm:channels}.

\subsection{Additive Gaussian noise}

Suppose the raw observation is $H_{ij}+\gamma^{-1/2}G_{ij}$ with independent standard normal noise. The signal-to-noise ratio is $\gamma$ since each signal entry has squared magnitude one. The channel score is the hyperbolic tangent of $\gamma$ times the raw observation, by the Gaussian likelihood ratio for an auxiliary uniform sign. Its absolute value is independent of this sign and the conditional error probability given the absolute value $\lambda$ is $(1-\lambda)/2$. Hence this is the model of Section~1. Denote its reliability law by $\nu_\gamma$.

\begin{flipcor}[Gaussian threshold]\label{cor:gauss}
For $\gamma>0$ both error infima of Theorem~\ref{thm:channels} vanish precisely for $\gamma>\gamma_*$, where
\[
                      0.781\le\gamma_*\le0.783 .
\]
For the Lipschitz class this conclusion and the risk formulas also hold starting directly from the raw observations.
\end{flipcor}

\begin{proof}
Two conditionally independent Gaussian observations of one sign, with precisions $\gamma$ and $1/s$, have a sufficient statistic of precision $\gamma+1/s$ by adding their log likelihood ratios. The score preserves this statistic since the hyperbolic tangent is invertible. Thus
\[
 m_{\nu_\gamma}(s)=M(\gamma+1/s),\qquad
 v_0=\frac{M(\gamma)}{1-M(\gamma)}\le\frac1\gamma .
\]
The inequality follows from the linear estimator on the raw observation. The barrier test is $M(\gamma+1/s(v))\ge e(v)$, decreasing in $\gamma$ on the left. The set of positive precisions with a barrier includes its positive finite supremum when nonempty and bounded. Indeed the same compactness argument as for flips applies. For closedness one may fix $d$ and impose $M(\gamma+1/s_d(v))\ge e_d(v)$ for every $d$. These continuous inequalities are equivalent to the finite barrier tests after taking the infimum in the scalar degree.

At $\gamma=0.781$ and $v=18/25$ the enclosures give $0.32393745\le e(v)\le0.32394291$ and $M(\gamma+1/s(v))\ge0.32413546$. At $\gamma=0.783$ start at $\lceil 10^6/\gamma\rceil/10^6$. Use the same directed computation as in Section~5 with reciprocal next variance
\[
                  1/M(\gamma+a)-1-a,\qquad a=1/s(v).
\]
Only the residual uses the additional precision. More explicitly the lower check uses the upper endpoint for $a$ obtained from the lower spectral enclosure, and the upper check uses the lower endpoint for $a$ from the upper spectral enclosure, exactly as in Section~5. The 193 transitions in \texttt{gaussian.log} reach $74183/10^6$, below the starting point $0.21$ of the same rational tail. This proves the bracket.

For a raw-input network, clip the raw entries to $[-K,K]$. This clipped array is an odd Lipschitz function of the score, using the inverse on the truncated range and a constant continuation at either end. The limiting squared input perturbation is $\mathbb E[(|1+\gamma^{-1/2}G|-K)_+^2]$ by the law of large numbers, uniformly in $H$. It tends to zero as $K\to\infty$. Every fixed network has a dimension-independent Lipschitz bound by Part L. Thus the approximations give the same limiting laws and risks in the limit $K\to\infty$, by the Cauchy and sign-margin arguments in Section~3. For the atom correction the auxiliary score is available by first computing the posterior mean from the raw input. Conversely the posterior mean itself is an odd Lipschitz function of the raw input.
\end{proof}

\section*{One cubic step under sign flips}
\addcontentsline{toc}{section}{One cubic step under sign flips}
\label{sec:flips}

Suppose every entry is reported but some signs are wrong. Kolpakov's cubic score~\cite{kol} corrects all signs with high probability for sufficiently small flip rates of order $1/\log n$. Theorem~\ref{thm:joint} gives its limiting error at a fixed positive rate. It also tells us how to use the reported sign together with the score.

\begin{flipcor}[Cubic score at a fixed flip rate]\label{cor:flip}
Let $X=H\circ S$, where the $S_{ij}$ are independent signs with $\Pr(S_{ij}=-1)=r\in(0,1/2)$ fixed. Put $\mu=1-2r$, $\sigma^2=1-\mu^2$ and
\[
 Y=\frac{(2n-1)X-XX^\top X}{n},\qquad
 m=\mu^3,\qquad V=\mu^4\sigma^2+3\mu^2\sigma^4+\sigma^6 .
\]
The empirical law of $(H_{ij}X_{ij},H_{ij}Y_{ij})$ converges weakly in probability to $(S_0,m+\sqrt V G)$, uniformly over preselected $H$. Here $S_0$ has the law of one flip multiplier and $G$ is an independent standard normal. Rounding $Y$ gives limiting error fraction $\Phi(-m/\sqrt V)$, where $\Phi$ is the standard normal distribution function. Rounding $Y+tX$ with
\[
 t=\frac V{2m}\log\frac{1-r}{r}
\]
gives a limiting error fraction strictly smaller than both $r$ and $\Phi(-m/\sqrt V)$.
\end{flipcor}

\begin{proof}
Already at finite $n$, $Y_{ij}$ is independent of $S_{ij}$. In $(XX^\top X)_{ij}$ the $2n-1$ terms using the target cell each equal $X_{ij}$, and all others omit that cell. The issue is the joint empirical limit across the grid. Write $X=\mu H+\sigma B$ with $B=H\circ((S-\mu)/\sigma)$ the primitive, using the indicator of a correct sign as the Bernoulli variable. In the algebra of Part C, $X\diamond X^*\diamond X=XX^\top X/n$. Write $W_s$ for the ideal word on copies of $B$ with orientation string $s$. The matrix rule gives
\[
 Y=mH-\mu^2\sigma W_{-}
       -\mu\sigma^2(W_{+-}+W_{++}+W_{-+})
       -\sigma^3 W_{+-+}+o_{\Pr}(1)
\]
in $\|\cdot\|_{\rm av}$. Indeed the two opposite pairs in the quadratic terms contribute $2\mu\sigma^2H$, and the two adjacent deletions in the cubic term contribute $2\sigma^3 B$. Thus the positive singleton cancels since $\mu^2+\sigma^2=1$. The term $-X/n$ is negligible. The five remaining words are distinct. Theorem~\ref{thm:joint} gives the stated limit, since the normalized Frobenius error vanishes also in empirical mean absolute value.

There is no limiting mass at a tie. At weight $u$ the error tends to
\[
 R(u)=(1-r)\Phi\big((-m-u)/\sqrt V\big)+r\Phi\big((u-m)/\sqrt V\big).
\]
The derivative has the sign of $r\exp(2mu/V)-(1-r)$. Hence $R$ strictly decreases up to $t>0$ and strictly increases thereafter, with $R(0)=\Phi(-m/\sqrt V)$ and $\lim_{u\to\infty}R(u)=r$.
\end{proof}

\input{squares}
\input{flips}
\input{adaptive}

\section*{Scope and open problems}
\addcontentsline{toc}{section}{Scope and open problems}
\paragraph{Can the observation density vanish?}
Theorem~\ref{thm:recovery} uses a positive constant density. The known uniqueness bound is $O(1/\log n)$. In the range of Theorem~\ref{lower}, fitting polynomial scores to the same observations gains only $p^3+O(p^4)$ over the squared loss $1-p$ as $p\to0$. An efficient decoder at the uniqueness scale remains open.

\paragraph{How many hidden flips can a polynomial-time algorithm correct?}
The converse in Part N concerns limiting average error in two fixed classes. The exact decoder uses an increasing list of candidates, a convex program and validation. Neither Part N nor Part G supplies an upper bound for such decoders. In particular we do not settle exact recovery at $r_{\rm B}$ or above it.

\paragraph{Which restrictions matter?}
Part G controls the expanded degree of raw polynomials and allows spatial coefficients only in the final additive fit. Can one allow intermediate row and column operations, or clipping at growing depth? The order of limits also matters in Part V. For each strict rate bound one fixed polynomial path suffices. The list size and truncation radii grow with $n$. No convergence theorem for arbitrarily many successive denoising steps is used.

\section*{Verification materials}
The accompanying \texttt{verification} directory contains the integer and rational calculations. The script \texttt{certify.py} evaluates the direct descent by Gram elimination. The second calculation, \texttt{R.independent.py}, uses determinants. For the sharper threshold, \texttt{bracket.py} generates the proposed transitions in \texttt{bracket.log} and \texttt{tailcheck.py} continues the descent at finite degrees. The checker \texttt{F.recheck.py} reads the transitions and verifies their inequalities using different enclosures. The calculation in \texttt{sign\_bound.py} recomputes the lower spectral enclosure used in Part D and checks its last comparison. Part N uses \texttt{channels.py}, \texttt{channels.log} and \texttt{gaussian.log}, with a second check of the integral comparisons in \texttt{F.recheck.py}. In \texttt{verification/flips}, \texttt{check.py} checks the degree-nine polynomial, its covariances and the conditional means in the validation split, \texttt{descent.py} verifies the four pairs at $10\%$, and \texttt{diagrams.py} tests finite instances of the square reductions. The script \texttt{sparse.py} checks low moments and the cubic loss identity at rational inputs in Part G. The finite tests neither prove the asymptotic estimates nor implement the full algorithms.

\section*{Formal verification}
\addcontentsline{toc}{section}{Formal verification}
The release repository contains a Lean~4 formalization with Mathlib (directory \texttt{lean/}). Its build compiles every Lean file in it; the source contains no unproved statement and declares no axioms, and the axiom report for the 95 audited theorems lists only Lean's standard axioms (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}). It proves Proposition~\ref{prop:diagram} for every diagram with the connectivity conditions of Part~S and every real sign Hadamard matrix of every order, and Corollary~\ref{cor:one}; explicit examples show that both values $a_D=1$ and $a_D=0$ occur. It also proves Theorem~\ref{mom} for the class of outputs of Part~S, with independent, identically distributed cell vectors whose fixed law has finite moments of every order. Table~\ref{tab:lean} lists its coverage; the repository's README names the formal declarations.

\begin{center}\small\inlinetable
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{>{\raggedright}p{.36\textwidth}>{\raggedright}p{.12\textwidth}>{\raggedright\arraybackslash}p{.44\textwidth}}
\hline
Result & Proof in the paper & Formalized in Lean~4\\
\hline
Proposition~\ref{prop:diagram}, Corollary~\ref{cor:one}, Theorem~\ref{mom} & yes & yes\\
Theorem~\ref{lower}, Lemma~\ref{op} & yes & partial: Proposition~\ref{prop:diagram} and Corollary~\ref{cor:one}, which both proofs use\\
Theorems~\ref{thm:recovery}, \ref{thm:risk} and~\ref{thm:channels} & yes & partial: four exact rational steps in each of two threshold descents, before the cubic tail (see the README)\\
Theorem~\ref{thm:main} & yes & partial: Theorem~\ref{mom}, which its proof uses, and four steps of the margin and rounding argument (see the README)\\
Lemmas~\ref{geom}, \ref{cov} and~\ref{fall} & yes & partial: algebraic and numerical steps, and Theorem~\ref{mom}, which the proof of Lemma~\ref{cov} uses (see the README)\\
Theorem~\ref{thm:joint}; Corollaries~\ref{cor:gauss} and~\ref{cor:flip}; Lemmas~\ref{lines}, \ref{clip} and~\ref{tilt} & yes & no\\
\hline
\end{tabular}
\caption{Coverage of the Lean formalization.}\label{tab:lean}
\end{center}

Lean formalizations of nearby material already existed and were not used. Mathlib defines Hadamard matrices and proves that Kronecker products of Hadamard matrices are Hadamard. Google DeepMind's formal-papers repository builds further results on that definition, and it and the TauCeti project formalize homomorphism densities; formal-papers also proves density bounds for one fixed sign kernel of order~4. A bounded search of public repositories found no formal bound for sums over labelings of pinned square diagrams for an arbitrary Hadamard matrix.

\section*{Role of AI}
AI assisted the derivations, the computer verification, the literature search and the exposition under the author's direction. Process-separated AI reviews checked the proofs and certificates; they are not independent expert peer review, and no independent human expert has examined the proofs. The release repository records the sources, the reviews and their dispositions.

\section*{Release history}
Version 1.0.0 was released publicly at {\def\UrlBreaks{\do\/\do-}\url{https://github.com/jeff-kline/hadamard-matrix-recovery}} on 25 December 2026 at 15:01 UTC, and its DOI, \href{https://doi.org/10.5281/zenodo.25633195}{doi:10.5281/zenodo.25633195}, was registered the same minute. It contains every result stated here; this copy differs from it only in the version line, the running head, the release dates and this section.

\end{document}

%% file: hadamard-matrix-recovery-v1.0.0/squares.tex
\paperpart{S}{A square expansion for the bias of polynomial scores}\label{square}
Part C gives empirical averages. Here we bound the matrix of expectations, using only the Hadamard identities and independence across cells. Parts V and G use this bound.

Write $S(Y)=H\circ Y$. The target $H$ may vary with $n$ and is available only in the proof.
Consider arrays $H\circ W^{(a)}$ with independent identically distributed real cell vectors $(W^{(a)}_{ij})_a$, having fixed finite moments of every order. Include the constant multiplier one. Use fixed linear combinations, odd entrywise products, and matrix products $AB^\top C/n$. Longer alternating odd products with the corresponding normalization follow by composition. All coefficients and program sizes are fixed.
\begin{theorem}[Bias at any fixed polynomial depth]\label{mom}
For any such output $Y$, there is a scalar $m$ independent of order and target such that
\[
 \norm{\E S(Y)-m\one}_F=O(n^{1/4}),\qquad
 \norm{\E S(Y)}_{\max}=O(1).
\]
The same estimates hold for the expectation of any fixed polynomial in the gauged entries of several outputs at the same cell, relative to its own scalar. In particular every fixed absolute moment is uniformly bounded.
\end{theorem}

Even entry products in the gauge reduce to odd physical products by appending $H$. For an output $Y$ and a $0/1$ coordinate $O$ of the cell vector, the restriction of $Y$ to the cells where $O=1$ is the odd product $(H\circ O)\circ(H\circ O)\circ Y=O\circ Y$, and appending the coordinate $1-O$ gives the restriction to the cells where $O=0$. So the mask restrictions of Part~B are included. The estimate permits order-one deviations on $O(\sqrt n)$ cells.

\subsection{Diagrams and reductions}
A diagram has row vertices and column vertices, a connected bipartite graph of allowed corners, a distinguished corner with row $i$ and column $j$ (the pins), and $k$ squares. One square $(x,y\,\vert\,a,b)$ uses its four corners with multiplicity, and contributes the sign
\[
 H_{xa}H_{xb}H_{ya}H_{yb}.
\]
Here and below a vertex also denotes its assigned index. Repeated vertices on either axis are allowed within a square. For each row $x$, make a multigraph on its corner neighbors by adding an edge $ab$ for each occurrence of $x$ on a square $(x,y\,\vert\,a,b)$. Count both occurrences if $x=y$. Require this link graph to be connected, including the convention that a singleton is connected. Require the same for column links. In particular the graph on rows with one edge $xy$ per square is connected, since rows sharing a column are connected through its link. The same holds for the column graph.

With $r$ free rows and $c$ free columns define $f(i,j)$ as the sum of the product of square signs over all assignments of the free vertices, divided by $n^k$. All labels are unrestricted, including coincidences. Equivalently it is $n^e$ times the uniform average, where $e=r+c-k$.

\begin{proposition}[A bound for one pinned diagram]\label{prop:diagram}
For each diagram $D$ with the connectivity conditions above there exist $a_D\in\{0,1\}$ and a finite $C_D$ such that for every order $n$ and every real sign Hadamard $H$ of that order,
\[
     \max_{i,j}|f(i,j)|\le1,\qquad
     \sum_{i,j}\big(f(i,j)-a_D\big)^2\le C_D\sqrt n .
\]
\end{proposition}

\begin{flipcor}[Constant one]\label{cor:one}
In Proposition~\ref{prop:diagram} one can take $C_D=1$. Moreover $f\equiv1$ for every $H$ when $a_D=1$.
\end{flipcor}

\paragraph{\texorpdfstring{Proof of Corollary~\ref{cor:one}.}{Proof of Corollary 3.}}
This is the tensor power trick. If $H$ and $K$ are sign Hadamard matrices of orders $n$ and $m$, so is $H\otimes K$, of order $nm$. Index its rows and columns by pairs. Each square sign for $H\otimes K$ is the product of the corresponding signs for $H$ and $K$, the free labels range over pairs and $(nm)^{-k}=n^{-k}m^{-k}$. Hence $f_{H\otimes K}((i,i'),(j,j'))=f_H(i,j)f_K(i',j')$, so the sums $\Sigma_1(H)=\sum_{i,j}f_H(i,j)$ and $\Sigma_2(H)=\sum_{i,j}f_H(i,j)^2$ are multiplicative. For $n=1$ every square sign is one and $f=1$. Fix $H$ of order $n\ge2$ and apply Proposition~\ref{prop:diagram} to the $t$-fold power $H^{\otimes t}$, of order $n^t$. If $a_D=0$ this gives $\Sigma_2(H)^t\le C_Dn^{t/2}$ for every $t$, so $\Sigma_2(H)\le\sqrt n$. If $a_D=1$, put $\mu=\Sigma_1(H)/n^2$ and $\sigma=\Sigma_2(H)/n^2$, so that $|\mu|\le1$ and $0\le\sigma\le1$ by the first bound. Expanding the square gives $n^{2t}(\sigma^t-2\mu^t+1)\le C_Dn^{t/2}$, so $\sigma^t-2\mu^t+1\to0$ as $t\to\infty$. This is impossible if $|\mu|<1$, since the left side is then at least $1-2|\mu|^t$, and impossible if $\mu=-1$, since then $\sigma=1$ and the left side is $4$ for odd $t$. Thus $\mu=1$, and $f_H\equiv1$ because $|f_H|\le1$.

For sums of products of entries of general matrices indexed by a graph, Mingo and Speicher~\cite{ms} give sharp bounds in terms of operator norms. Proposition~\ref{prop:diagram} concerns the signs of a Hadamard matrix and uses its orthogonality identities.

\paragraph{From programs to diagrams.}
Every expected signed output is a fixed finite linear combination of these functions. Start at the pinned corner. Expanding a cubic matrix product attaches a square at the current corner, with one fresh row, one fresh column and an expense $1/n$. Its other three corners carry the three gauged inputs. Odd entrywise products expand at the same corner without a sign. Attaching a square preserves all link connectivities. At the leaves use the ordinary moment--cumulant formula on the multiplier variables. A joint cumulant vanishes unless all its cells are equal, and otherwise is constant. For each block identify its rows and its columns. There is no distinctness constraint between blocks. Identifying two corners preserves connected links since each pair of united links shares the opposite neighbor after the identifications. This gives exactly the stated diagrams.

\paragraph{\texorpdfstring{Proof of Proposition~\ref{prop:diagram}.}{Proof of Proposition 1.}}
The parity graph keeps corners used an odd number of times by the squares. Each vertex has even parity degree, equal to the number of odd-degree vertices of its link. A free vertex of parity degree two can be averaged by orthogonality, identifying its two distinct neighbors. Indeed $n^{-1}\sum_u H_{ua}H_{ub}=\mathbf 1_{\{a=b\}}$ and at most one neighbor is pinned. Keep that vertex as a formal isolate in parity. In the sum convention the factor $n$ from its summation is exactly its free label. The new links are connected by the common neighbor just used. Continue to exhaustion.

If a free row $x$ is isolated in parity, choose an incident square with another row $y\ne x$ using connectivity of the row graph. Set $x=y$ everywhere and erase that square. This preserves $f$. The product was independent of $x$, and the factor $n$ from summing $x$ cancels the erased normalization. Keep the quotient of the full corner graph. In the merged row link the two old links each lose their copy of $ab$. The link at $x$ was connected and even, so deleting one edge preserves connectivity on its entire support. It therefore restores the removed connection in the other link and attaches the two parts. For $a=b$ these are loops and the shared vertex suffices. The column links only lose loops after identification. The argument for a column is identical. These operations leave a diagram in which each free vertex has parity degree at least four, or just the two pins. In the latter case write $k'$ for the number of remaining squares. Then $f=n^{-k'}$. Take the order-independent constant to be one when $k'=0$ and zero otherwise. In the second case the residual is at most $1/n$ in each cell and has Frobenius norm at most one. Thus no term depending on $n$ enters the scalar $m$.

\subsection{Counting the gain from a row order}
For the reduced diagram with free vertices, both axes have free vertices. Put $d_x$ equal to the number of square occurrences of row $x$, and $s_x$ equal to the size of its corner neighborhood. Then $\sum_x d_x=2k$, $s_x\le d_x+1$, and a free row has $d_x\ge3$.

Averaging a free column first gives a factor bounded by one. At each of its parity row neighbors, as a function of that row's label alone with all others fixed, this factor has normalized $L^2$ norm $n^{-1/2}$ by orthogonality. Average free rows successively in any order. At a row use up to two still available incident parity factors by Cauchy--Schwarz and discard the other factors incident in parity to that row, bounding them by one. A pin column gives only signs. Since the normalized $L^2$ norm is exactly $n^{-1/2}$ for every fixed value of the other labels, the iterated Cauchy--Schwarz bound gains $n^{-1/2}$ for each factor used, including when just one is used at a row.

For bookkeeping mark columns seen on their first appearance in the \emph{full} corner neighborhoods along the order. If a free row sees $u$ free columns for the first time, of which $v$ are parity neighbors, we can charge a loss of $u-\min(2,v)$ unused factors. Previously seen factors need never be counted for a gain. If this row has a square to a previously visited row, the loss is at most $d_x-3$. Indeed $u\le d_x-1$ since two neighbors are already seen, or one is seen and the link contains a loop. When $v<2$, use instead the bound $s_x-4\le d_x-3$ on all even neighbors. The first free row without that adjacency has loss at most $d_x-1$ by the same reasoning.

Assume $r\ge c$, transposing if necessary. Start with the pinned row, then follow a connected row order. The pinned row loses at most $d_i$ since the pinned column is excluded. From the $c$ free factors we therefore earn at least
\[
        c-2k+3r=2e+r-c.
\]
This proves $\abs{f}\le1$, also when the displayed lower bound is negative.

\subsection{The squared estimate}
Glue two copies just at their pinned corner, and now average both pins too. The resulting unpinned diagram has
\[
 R=2r+1,\quad C=2c+1,\quad K=2k,\qquad
 n^{-2}\norm f_F^2=n^{2e}\ \E_{\rm labels}\prod\text{square signs}.
\]
Call the glued row the root. All other rows still have parity degree at least four. Write $h=d_i$, $s=s_i$, $p$ for the original parity degree there. The doubled root has $d=2h$ occurrences and $2s-1$ neighbors. Its odd neighbors are exactly the two separate copies of the original odd neighbors other than $j$.

Starting at the root costs at most $d-1$ unused columns. Indeed if $p>0$ there are at least two odd neighbors in the double. If $p=0$, $s\le h$ since a connected nonempty even link contains a cycle. The connected-order gain is therefore at least
\[
                  C-2K+3R-2=4e+2(r-c)+2 .
\]
If $r>c$ this already gives $\norm f_F=O(1)$. For $r=c$ we want just one more unit of gain, giving $\norm f_F\le n^{1/4}$. We can work on either axis. In particular a gain $4e+3$ gives $n^{-2}\norm f_F^2\le n^{-3/2}$, with no assumption of independence between two evaluations at the same pins.

Suppose we visit a component of the original row graph minus $i$ in the first copy, in connected order, then the root, then the rest in connected order. The initial row costs at most its usual $d_x-3$ plus two. It suffices that the root now lose at most $d-4$. Let $b$ be the number of distinct columns in the root squares joining that component to $i$, and let $w$ count the odd neighbors of $i$ other than $j$ in the original diagram. At least $b$ columns have been seen and the second copy supplies at least $w$ new odd columns. The desired saving follows whenever
\begin{equation}\label{test}
                2(h+1-s)+b+\min(2,w)\ \ge\ 5 .
\end{equation}
Here the first term is the deficit of the doubled neighborhood size from $d+1$.

We detail the cases where this test is needed. Take a representation minimizing the sum of the two pinned occurrence counts among reduced representations of the same function, identically for all targets and orders, with the same $r,c,k$. The following local change will be used at either pin. If the link at $i$ runs through $a,t,b$ with $t\ne j$ of degree two and distinct edges to $a,b$, replace
\[
 (i,x\,\vert\,a,t),\ (i,y\,\vert\,t,b)
 \quad\longrightarrow\quad
 (i,x\,\vert\,a,b),\ (x,y\,\vert\,t,b)
\]
where $x,y\ne i$, possibly equal. The products of signs agree. For $a\ne b$ the link at $i$ shortens, that at $x$ replaces $at$ by $ab,bt$, and that at $y$ keeps $tb$, with both changes combined if $x=y$. At $t$ splice $x,i,y$ into $x,y$, deleting the corner $(i,t)$. At $b$ the connection from $i$ to $y$ goes via $x$, and at $a$ nothing changes. All links and the corner graph remain connected. When $b\ne j$ this change lowers the sum of pinned counts. The case $a=b=j$ below does not lower it and is treated separately. In particular a path starting at $j$ with at least two edges can always be shortened in this way.

\begin{itemize}
\item If $s\le h-1$, any component gives \eqref{test}. If $s=h$ and $p>0$, some component has $b\ge2$. Otherwise every square joining $i$ to another row gives a loop in the link, and at least one such square exists because the row graph is connected and contains a free row. Squares with both rows $i$ give pairs of identical edges. A connected link with just one excess edge over a tree cannot have both a loop and a repeated nonloop edge. With loops alone it has a single vertex and $p=0$. Thus $b\ge2$ is available and $w\ge1$ suffices.
\item If $s=h$ and $p=0$, the link is a cycle, allowing lengths one and two. Indeed each degree is positive and even and their sum is twice the vertex count. A cycle of length at least three shortens as above, starting at $j$. For length two, on $j,t$, both squares involve another row since the row graph is connected. Apply the change with $a=b=j$. The column link at $j$ replaces $x,i,y$ by two copies of $ix$ and one $xy$, so it remains connected. This leaves just one square at $i$, of the form $(i,x\,\vert\,j,j)$, exactly as for length one. Delete it and $i$, taking $(x,j)$ as new pins. The deleted row was a leaf in the corner graph and its link at $j$ used only the neighbor $x$ in the row graph. The link at $x$ loses a loop. The original $f(i,j)$ is the average over $x$ of the smaller function $g(x,j)$ because the expense $1/n$ averages that label. This averaging preserves constants and contracts Frobenius norm on copying the average to every $i$.
\item Otherwise $s=h+1$, so the link is a tree. No square uses $i$ twice. If some component has two or more incident squares to $i$, then $b\ge3$. For $w\ge2$ this gives \eqref{test}. If $w<2$, the tree has exactly two odd vertices, one of them $j$. Such a tree is a path with endpoint $j$ and would shorten. In the remaining case every incident square is a bridge of the row graph.
\end{itemize}
Apply the same alternatives to the other axis. Thus unless we have the desired bound or a reduction to fewer squares, every square at the pinned row is a row bridge and every square at the pinned column is a column bridge.

\subsection{Cutting a square}
We finish by induction on $k$, with an inner reduction on the number of free vertices for fixed $k$. The inductive assertion is $f=a\one+E$ with $a$ fixed and $\norm E_F=O(n^{1/4})$, together with the uniform bound already proved. The case of just pins, the reductions and the squared bound give all cases except the simultaneous bridges. The pinned corner occurs in some square, since otherwise the connected links at its two endpoints would both be singletons with no incident squares, leaving no other vertices. Choose such a square $(i,x\,\vert\,j,y)$. Here $x\ne i$ and $y\ne j$, since in the tree case no square uses $i$ twice and the link at $i$ has no loop.

Deleting its two projected bridge edges separates the row graph and the column graph each into two components. Every remaining square is in one of the four rectangles. Each rectangle gives a smaller diagram rooted at its corresponding corner of the cut square. Here are details ensuring that this is a factorization. A row other than $i,x$ can use only one column component by connectivity of its link, and likewise for columns other than $j,y$. At $i$ and $x$ deleting the link edge $jy$ leaves a connected link on each side containing its corresponding endpoint, since no other link edge crosses the split. The column argument is identical. Keep the four cut corners even for a singleton link. A component of a rectangle's corner graph disjoint from its cut corner would contain neither boundary endpoint of that rectangle, so could not be joined to the rest of the original corner graph. Thus all four diagrams meet the connectivity conditions, with no shared free variables except the two new pins $x,y$.

Let their functions be $f_{00}, f_{01}, f_{10}, f_{11}$ in the order indicated by the two splits. Summing $x,y$ gives exactly
\[
 f=f_{00}\circ S\left(\frac{S(f_{01}) S(f_{11})^\top S(f_{10})}{n}\right).
\]
Here $f_{00}$ uses the old pins, $f_{01}$ uses $(i,y)$, $f_{10}$ uses $(x,j)$ and $f_{11}$ uses $(x,y)$. There is one new factor $1/n$ for the removed square. Each $S(f_{ab})$ is a constant times $H$ plus an error of Frobenius norm $O(n^{1/4})$, hence has operator norm $O(\sqrt n)$. Telescoping the triple product preserves the Frobenius error, since the other two operator norms cancel $n$. Multiplying entrywise by $f_{00}$ preserves it by the uniform bound. The constant parts compose by $HH^\top H/n=H$. Thus the new constant is the product of the four child constants and still belongs to $\{0,1\}$. This closes the induction and proves Proposition~\ref{prop:diagram}.

For Theorem~\ref{mom} sum the finitely many diagrams with their cumulant coefficients. Their weighted constants give $m$, and the triangle inequality gives the Frobenius bound. Applying the same expansion to even powers bounds the absolute moments of all lower orders.\hfill$\square$

%% file: hadamard-matrix-recovery-v1.0.0/flips.tex
\paperpart{V}{Exact recovery from hidden sign flips}
We prove Theorem~\ref{thm:main}. Fix $0\le r_0<r_{\rm B}$. We first design the score for a single independent channel. We then give a decoder that simulates this channel to sufficient accuracy without knowing the original rate. As in Part S write $U=H/\sqrt n$, $S(X)=H\circ X$ and $\norm X_{\av}=\norm X_F/n$.

\subsection{The raw iteration and its truncations}\label{raw}
\paragraph{Which moment constants occur.}
For a bounded multiplier the ideal polynomial calculation of Parts C and N identifies the constants in Theorem~\ref{mom} also for the \emph{uncapped} programs used here. We give the justification since normalized Frobenius errors alone cannot be composed freely. Every physical intermediate $Y$ has, with probability tending to one,
\[
    \norm Y_{\max}+\norm Y_{\op}/\sqrt n\le n^\delta
\]
for every fixed $\delta>0$. For the first term use the uniform high moments. For the second, the expected normalized trace of $(YY^\top/n)^l$ is bounded for every fixed $l$, since it is the expected cell average of
$Y\circ\{Y(Y^\top Y/n)^{l-1}\}$, covered by Theorem~\ref{mom}. Apply Markov's inequality with $l$ sufficiently large. Constants in the norm bound can be absorbed by reducing $\delta$.

Compare each step to the corresponding ideal step in Parts C and L. On ideal inputs entry and matrix polynomials have the stated formal expansion up to a negative-power error in normalized Frobenius norm with probability tending to one. Those inputs obey the same subpower norm bounds by Part C and the typed extension in N. Telescoping a fixed polynomial between raw and ideal inputs costs at most $n^{O(\delta)}$ on these events, using the maximum norm for entry multiplications and operator norm on matrix scale for matrix multiplications. Choosing $\delta$ small enough at each step preserves a negative power through any fixed finite list. Thus the empirical limits in probability agree. The high moments just proved give uniform integrability both for cell averages and normalized spectral moments (square a moment and use a higher moment). Consequently expected limits agree too. In particular the constant for an expected signed output is its formal mean. This reasoning only uses the ideal rules for the single-input spectral and scalar steps below and their moment tests.

\paragraph{Fixed channel.}
Choose rationals $0<\theta<1-2r_0$ and $0<\gamma<1$ so that
$q=\theta^2(1-2\gamma/3)>q_{\rm B}$. The core experiment starts with independent signs of correlation $\theta$ with the truth. At each cell independently take $w=1$ with probability $1-\gamma$ and otherwise draw $w$ uniformly on $[0,1]$. Multiply the report by an independent conditional sign of mean $w$ and by $\theta w$, obtaining $X$. Then $\E S(X)=q\one$ and the entry second moment is $q$. The gauged law has a continuous part of density at least $\gamma(1-\theta)/(2\theta)$ on $[-\theta,\theta]$. Its Gaussian quantile representation, with possible flat intervals, is Lipschitz. Gaussian coordinates are for proof only. The same representation works after fixed sign changes.

\paragraph{Polynomial path.}
Start at $X/q$. Since $q>q_{\rm B}$, the comparison in Theorem~\ref{thm:channels} allows arbitrarily small limiting error. A fixed finite path of alternating odd spectral polynomials and odd-total-degree entry polynomials in the latest score and $X$ reaches a pure B input $1+\sqrt v\,c$ of mean one and variance $v\le10^{-3}$. Here $c$ is a unit combination of positive letters, as in Part R. At each spectral input the variance is at most $(1-q)/q<1$, the formal singular support on matrix scale lies in $[0,3]$, and the gauged spectral output has law $1+\sqrt s G$ independent of the original multiplier in that law. These facts use the constrained projections of Parts B and N and the finite descent in Part N, Sections 3 and 4. The finite projection problems may be solved over the rationals. In the spectral basis the Gram entries are word pairings at rational variance, and the coefficient of the positive singleton is tested by pairing with the centered input. The scalar basis uses polynomial moments of $X$ and a shifted normal at rational variance, with the linear constraint tested against the centered normal coordinate. All these inner products are rational. Discard dependent columns or solve the consistent constrained normal equations by elimination. This keeps each new variance rational.

Append $t$ repetitions of the following cubic pair, fixing $t$ before taking the limit in $n$.
\[
 Z=2(1+v)Y-YY^\top Y/n,\quad s=v+3v^2+v^3,\qquad
 Y_{\rm next}=\tfrac12\big((3+3s) Z-Z^{\circ3}\big).
\]
The scalar expansion has mean one and centered terms $-\tfrac32s(G^2-1)-\tfrac12s^{3/2}(G^3-3G)$. Thus $v_{\rm next}=\tfrac92s^2+\tfrac32s^3\le24v^2$. The untruncated final output $Y_*$ has
\begin{equation}\label{bias}
 \norm{\E Y_*-H}_F=O_t(n^{1/4}),\qquad
 \limsup_n \E\norm{Y_*-H}_{\av}^2\le .024^{2^t}/24.
\end{equation}

\subsubsection{A four-pair calculation for ten percent}\label{ten}
A separate calculation avoids the numerical threshold enclosure and the existence argument for the initial path at $r_0=.10$. Take $\theta=.799$, $\gamma=.001$, with $q=956963099/1500000000$. This leaves strict room for the splits since $.799<.8$. In each of four pairs use the mean-one minimum-variance constrained spectral polynomial through degree 13 and the constrained entry polynomial through total degree 9. Starting from $v_0=(1-q)/q\le .567459$, the following are upper bounds in millionths.
\[
\begin{array}{c|rrrr}
\text{Pair}&1&2&3&4\\\hline
10^6 s&980930&502960&220340&43858\\
10^6 v_{\rm next}&366545&189479&42466&304
\end{array}
\]
Thus the four pairs already meet the starting condition for the cubic tail. This is an average-variance calculation. The exact decoder still uses the tail, truncations, fallback and convex program.

Here is the calculation in \texttt{descent.py}. The variance for a step with Gram matrix $G$, mean vector $b$ and constraint column $l$ is
\[
  \frac{l^\top G^{-1}l}{(b^\top G^{-1}b)(l^\top G^{-1}l)-(b^\top G^{-1}l)^2}-1
\]
by minimizing squared norm with the two prescribed pairings $1,0$. For the spectral step put $m_0=1$ and
\[
 m_k=m_{k-1}+v\!\!\sum_{\substack{2\le d\le k\\d\text{ even}}}m_{d-2}m_{k-d}.
\]
This is the constant coefficient for an alternating product, by leaving the initial unit or pairing the first letter to an opposite letter and contracting the intervening interval. At odd indices through 13 take $G_{ij}=m_{i+j}$, $b_i=m_i$, $l_i=m_{i+1}-m_i$ by pairing against the centered input. For the scalar step take the monomials in $(Z,W)$ of odd total degree at most 9. Here $Z=1+\sqrt{s}G_0$ for a standard normal $G_0$ independent of the gauged report $W$ with
$\E W^k=\theta^a(1-\gamma+\gamma/(a+1))$ for $a=k+(k\bmod 2)$. Use their ordinary second moments, means and pairings with $Z-1$. Both step variances are nondecreasing in their input variance by Parts B and N, so rounding up after each minimization is valid. The actual filters are chosen at the actual formal variances. The rounded bounds are used only for verification.

\subsubsection{Truncation levels}
At level $j\ge0$ clip every spectral input to singular values at most $R_j=2^{t+j}$ on matrix scale (divide by $\sqrt n$ first), and clip each spectral output used in an entry gate to $[-R_j,R_j]$. Do not change $X$ in the entry gates. Denote the resulting final scalar output by $Y_j$. Each level is computed from the same $X$. For some integer $D_*$ independent of $t,j,n$, putting $A=D_*(t+1)^2$ gives
\begin{equation}\label{lip}
  \Lip(Y_j)+\sup\norm{Y_j}_{\max}\le 2^{A(j+1)} .
\end{equation}
Here and below Lipschitz costs use ordinary Frobenius distance in independent standard Gaussian inputs. Indeed singular clipping is Frobenius projection, the spectral polynomial costs at most its maximum absolute derivative on the clipped interval by symmetric dilation, and scalar polynomials have polynomial costs on the scalar box. There are $O(t+1)$ gates of bounded degrees with bounded coefficients, with constants allowed to depend on the initial path. The final gate is scalar.

Let $J=J(n,t)$ grow so that $2^J$ is a sufficiently large fixed power of $2+\log n$, rounded up to a power of two. Except with probability smaller than every fixed inverse power of $n$, $Y_J=Y_*$ everywhere. To see this, the raw intermediate means have bounded maximum norm and operator norm $O_t(\sqrt n)$ by Theorem~\ref{mom}. Inductively truncate each previous step at a sufficiently large power of $2+\log n$ so that the preceding intermediate inputs agree with the raw ones outside a superpolynomially small event. The next polynomial, evaluated with those truncations, is polylogarithmically Lipschitz, and its mean differs negligibly from the raw mean by deterministic polynomial range bounds. Concentration for its coordinates and for bilinear tests on two $1/4$-nets of size at most $9^n$ gives both next norm bounds at a larger polylogarithmic level. In the bilinear tests use a deviation of $\sqrt n$ times the Lipschitz cost times $2+\log n$. The initial bounded input satisfies the same argument. For example, when all previous truncations use exponent $b$, and the entire list has at most $m$ polynomial gates of degree at most $d$, the next cost is at most $C_t(2+\log n)^{(b+1)(m+1)(d+1)}$. One may start at $b=2$ for the initial input and replace $b$ by $(b+1)(m+1)(d+1)+3$ after each gate. Take the maximum of the finitely many exponents. On their common event the single largest level makes no changes. The power can be chosen as an integer depending only on the gate degrees and count. In particular \eqref{bias} holds with $Y_J$ too.

\begin{lemma}\label{lines}
Increase $D_*$ if needed so $A\ge100$. Write $\Delta_j=Y_j-Y_{j-1}$ for $j\ge1$ and define for every row or column $\ell$
\[
 e_\ell=\frac1n\sum_{a\in\ell}\E|(Y_0-H)_a|^2,\quad
 Q_\ell^2=\frac1n\sum_{a\in\ell}\sum_{j=1}^{J}2^{100A(j+1)}|(\Delta_j)_a|^2,\quad
 q_\ell^2=\E Q_\ell^2 .
\]
For sufficiently large fixed $t$, for all sufficiently large $n$, the average of $e_\ell+q_\ell^2$ on either axis is at most $2^{-1000A}$. Simultaneously $\max_\ell |Q_\ell-q_\ell|\le n^{-1/8}$ except with superpolynomially small probability.
\end{lemma}
\begin{proof}
For fixed $t,j$, compare $Y_j$ to $Y_*$ by telescoping one gate at a time with raw inputs and clipped downstream gates. The intrinsic normalized root mean square cost of clipping a spectral input and applying the polynomial tends to zero for $t\ge2$, by the limiting singular support and convergence of arbitrarily high moments. At a scalar gate the argument clipped has a limiting Gaussian law of mean one and bounded variance in the gauge. The other argument is bounded. The limiting upper bound on the intrinsic root mean square cost is $C\exp(-c4^{t+j})$ by Gaussian tails, with fixed positive $c,C$ for the entire path. The use of these laws for the clipping costs follows by the empirical ideal comparison above, truncation and uniform integrability. Downstream costs give
\[
 \limsup_n\big(\E\norm{Y_j-Y_*}_{\av}^2\big)^{1/2}
 \le \exp(C'(t+1)(t+j+1)-c4^{t+j}).
\]
For passing to the sum, at fixed $t$ each raw intrinsic error is bounded in normalized root mean square by $C_{t,B}2^{-Bj}$ for every fixed $B$, uniformly in $n$, by higher raw entry and spectral moments and polynomial growth beyond the cutoff. This also holds for the final discrepancy by raising $B$ to absorb the downstream costs. Thus the weighted sum is dominated at fixed $t$, even if extended over all $j\ge1$. Use the triangle inequality on successive discrepancies. The terms $4^{t+j-1}$ in the exponential dominate $100A(j+1)+1001A$ uniformly in $j\ge1$ as $t$ grows, with a summable geometric majorant after extracting $2^{-1001A}$. Equation~\eqref{bias} gives the assertion for $e_\ell$ as well. Finally $Q_\ell$ is the norm of a weighted direct sum, with Lipschitz cost at most $(2+\log n)^{O_t(1)}/\sqrt n$ by \eqref{lip}. Its mean differs from $q_\ell$ by at most its standard deviation. Gaussian concentration proves the simultaneous estimate.
\end{proof}

\subsection{The geometry of feasible directions}\label{obj}
Recall $\cK=\{A:\norm{A}_{\max}\le1,\ \norm A_{\op}\le\sqrt n\}$. In the next lemma $A$ denotes a competitor. In the truncation estimates the same letter denotes the exponent in \eqref{lip}.
For $A\in\cK\setminus\{H\}$ define
\[
  d=\frac{H\circ(H-A)}{\norm{H-A}_1},\qquad
  \cH(X)=\sup_{d}\ip{X}{d}.
\]
Every $d$ is a probability vector on the cells by the box constraint. Thus $\cH$ is convex, nondecreasing in each entry, and bounded in magnitude by $\norm X_{\max}$. It is also subadditive, and $\cH(X+a\one)=\cH(X)+a$ for the all-ones matrix $\one$.

Let $U=H/\sqrt n$, $S(X)=H\circ X$ and
\[
 QX=S\big(U S(X)^\top U\big),\qquad
 B(X)=\frac{S(X) U^\top+ U S(X)^\top}{\sqrt n}.
\]
The map $Q$ is a self-adjoint orthogonal involution on Frobenius space. Each of its coefficients in cell coordinates is $\pm 1/n$.

\begin{lemma}\label{geom}
Every direction satisfies $\norm d_F\le\sqrt{3/n}$. For arbitrary real arrays $X,Z$,
\begin{equation}
 \cH(X)\le \norm{X-Z}_{\max}+\lambda_{\max}(B(Z))+\cH(-QZ).       \label{transfer}
\end{equation}
\end{lemma}
\begin{proof}
Let $C=S(d)U^\top$. Its symmetric part $(C+C^\top)/2$ is positive semidefinite, since $C$ is a positive multiple of $\sqrt n I-AU^\top$ and $\norm{AU^\top}_{\op}\le\sqrt n$. Its trace is $1/\sqrt n$. Also $S(d+Qd)U^\top=C+C^\top$, so $\norm{d+Qd}_F\le 2/\sqrt n$. Flatness and $\norm d_1=1$ give $|\ip d{Qd}|\le1/n$. Squaring the Frobenius bound now gives $2\norm d_F^2\le 6/n$.

For the second assertion,
\[
 \ip Z{d+Qd}=\ip{S(Z)U^\top}{C+C^\top}
  =\sqrt n\,\ip{B(Z)}{(C+C^\top)/2}\le \lambda_{\max}(B(Z)).
\]
Split $\ip Xd=\ip{X-Z}d+\ip Z{d+Qd}+\ip{-QZ}d$ and take the supremum.
\end{proof}

In particular $\cH$ has Frobenius Lipschitz constant at most $\sqrt{3/n}$. Below we use $\lambda_{\max}(B(Z))\le2\norm{S(Z)}_{\op}/\sqrt n$.
\subsection{Fluctuations of a score and its transform}
A line means a row or a column. We use Gaussian concentration and the Gaussian Poincar\'e inequality~\cite{blm}. The following estimates allow the Lipschitz bound to increase with the truncation level. They implement a sequence of clipping and redistribution steps, related to those in frame representations~\cite{lv}. All these steps belong to the proof of the margin.
We record the constants for the two applications. Let $100\le B\le C_t(1+\log\log n)$ for fixed $C_t$ and write $\mathring V=V-\E V$.
\begin{lemma}\label{clip}
Suppose $\Lip(V)\le 2^{2B}$, $\norm V_F\le n2^{2B}$ surely and the mean variance on every line is at most $2^{-40B}$. Then
$\E\cH(\pm\mathring V)<.004$ for large $n$, uniformly over $B$ in this range. Also, if $V$ has the same size and Lipschitz bounds but is supported on a fixed set of at most $2^{-16B}n^2$ cells, then $\E\cH(\pm Q\mathring V)<.004$.
\end{lemma}
\begin{proof}
Let $V'$ be an independent copy and set $X_0=V-V'$. Conditional Jensen bounds the two expectations by those for the differences. The swap of the two copies absorbs either overall sign. Put
\[
 L=2^{2B+1},\quad\eta_0=2^{-16B},\quad\eta_l=\eta_0\,256^{-l},\quad
 \tau_0=.001,\quad \tau_l=.001\cdot2^{-l}\quad (l\ge1).
\]
In the first case set $Z_0=\operatorname{sgn}(X_0)(|X_0|-\tau_0)_+$ entrywise. In the second case put $Z_0=X_0$ and start the transfer at $X_1=-QZ_0$. In both cases set
\[
 X_l=-QZ_{l-1},\qquad Z_l=\operatorname{sgn}(X_l)(|X_l|-\tau_l)_+
 \quad(l\ge1).
\]
Stop at the first $T$ with $16^T\ge\log n$. The arrays are odd under the swap, $L$-Lipschitz and bounded in Frobenius norm by $nL$.

\paragraph{Support of the iterates.}
Let $E_l$ require that each line of $Z_l$ has at most $n\eta_l$ nonzero entries. At stage zero of the second case use the sure event of containment in the prescribed support instead. We show $\Pr(E_l^c)\le n^{-10}$ and mean activation probability at most $\eta_l$ on each line, with the latter assertion omitted at stage zero of the second case.

In the first case use a ramp rising from zero at $.0005$ to one at $.001$ on the absolute difference. The average of its expectation on a line is at most $8\cdot10^6\,2^{-40B}<\eta_0/2$ by the variance assumption. Its line average has Lipschitz constant at most $2L/(\tau_0\sqrt n)$. Gaussian concentration and a union bound give the initial assertion.

On $E_{l-1}$ a cell of $X_l$ has restricted Lipschitz constant $L\sqrt{2\eta_{l-1}}$. The difference of two eligible inputs to $Q$ is supported on at most $2n^2\eta_{l-1}$ cells, so this follows by flatness and Cauchy--Schwarz. Extend the scalar test to all inputs by the infimum of cones with this slope and antisymmetrize under the swap. This preserves its values on the good set and makes it centered. Hence
\[
 \Pr\{|(X_l)_{ik}|>\tau_l/2\}
 \le n^{-10}+2\exp\left(-\frac{(\tau_l/2)^2}{4L^2\eta_{l-1}}\right).
\]
The magnitude of the exponent is at least
\[
 \frac{10^{-6}\,64^{l-1}}{64 L^2\eta_0}>10^5 B\,64^{l-1}.
\]
The probability is below $\eta_l/2$ uniformly through $T$. Apply the same ramp argument on $[\tau_l/2,\tau_l]$. The line average has Lipschitz constant at most $2L/(\tau_l\sqrt n)$. All of $L,1/\eta_l,1/\tau_l$ are at most fixed powers of $2+\log n$ times constants. Thus the concentration exponent dominates $\log n$ at every stage. At $T$ the cell exponent is at least a constant times $(\log n)^{3/2}$, giving $\Pr(Z_T\ne0)=O(n^{-8})$.

\paragraph{Operator norm on the active sets.}
For every $j<T$ at which a clip is applied, we claim
\[
 \norm{S(Z_j)}_{\op}\le 1.1 L\sqrt{n\eta_j}\log(1/\eta_j)
\]
simultaneously except on an event of probability $O(n^{-8})$.
Fix $j$, abbreviate $D=S(Z_j)$, $\eta=\eta_j$, $\ell=\log(1/\eta)\ge82$, and $a=L\sqrt{n\eta}$. For every fixed unit vector $u$, $\E\norm{Du}^2\le a^2$. Indeed each row pairing is centered by the swap. Its squared gradient is bounded by $L^2$ times the sum of $u_k^2$ over the active positions in that row. This follows by projecting the differential onto active coordinates. Each Lipschitz component has zero gradient almost everywhere on its zero set, including for $Z_0$. Apply Gaussian Poincar\'e and sum using the column averages of the activation probabilities.

Let $m=\lceil2n\eta\rceil\le2.01 n\eta$ for large $n$. We need two simultaneous bounds.

\paragraph{Largest coordinates.}
For all unit vectors on at most $m$ coordinates,
\[
              \norm{Du}\le 2.5a\sqrt\ell+.05\norm D_{\op}.
\]
Indeed take a $.05$-net on the unit sphere of each $m$-support of combined size at most $(41en/m)^m$. Each norm test is globally $L$-Lipschitz with mean at most $a$. A union bound with excess $L\sqrt{2m\log(41e^2n/m)}$ costs $e^{-m}$. The total bound on the net is at most $2.5a\sqrt\ell$ since $\log(41e^2n/m)\le\ell+5.1$. Approximating costs the remaining term.

\paragraph{Signed level sets.}
Let $s_k$ have exactly $k$ entries equal to $\pm1$, the rest zero, with $m\le k\le n$. Simultaneously for all such choices,
\[
 \norm{Ds_k}\le a f(k),\qquad
 f(x)=\sqrt{x}\left(1.1+2\sqrt{\log(2e^2n/x)}\right).
\]
On $E_j$ the norm test at $s_k/\sqrt k$ has restricted Lipschitz constant at most $L\sqrt{2n\eta/k}$. Indeed each row of the difference has at most $2n\eta$ active coordinates. Apply Cauchy--Schwarz on each such support, then sum the squares. Extend the test to all Gaussian inputs and clip the extension to $[0,nL]$. The mean is at most $a+Ln^{-9}\le1.1a$. There are at most $(2en/k)^k$ choices, so Gaussian concentration with excess $2a\sqrt{\log(2e^2n/k)}$ costs at most $e^{-k}$ for the whole level. Charge the common excluded set once.

\paragraph{Combining the bounds.}
Order the magnitudes of a unit vector $u$ as $c_1\ge\dots\ge c_n\ge c_{n+1}=0$. Split off the excess above $c_m$, a vector of norm at most $\beta=(\sum_{i\le m}c_i^2)^{1/2}$ on at most $m$ coordinates. The remainder is exactly $\sum_{k=m}^n(c_k-c_{k+1})s_k$ with appropriate signs and nested supports. Its image has norm at most
\[
 a\left(c_m f(m)+\sum_{k=m+1}^n c_k(f(k)-f(k-1))\right).
\]
Since $\log(2e^2n/m)\le\ell+2$, we have $f(m)\le 2.4\sqrt{\ell m}$ and $0\le f'(x)\le(\sqrt{\log(2e^2n/x)}+.55)/\sqrt x$ on $[m,n]$. By Cauchy--Schwarz on unit intervals and integration with $u=\log(2e^2n/x)$,
\[
 \sum_{k=m+1}^n(f(k)-f(k-1))^2
 \le\int_0^{\ell+2}(\sqrt u+.55)^2\,du\le .64\ell^2 .
\]
Since $c_m\le\beta/\sqrt m$, adding the two pieces gives
\[
 \norm{Du}\le .05\norm D_{\op}+a(4.9\sqrt\ell\,\beta+.8\ell\sqrt{1-\beta^2}).
\]
Now $\sqrt{4.9^2/\ell+ .64}<.95(1.1)$. Take the supremum and absorb the first term. Summing failure probabilities over the stages proves the claim since $n\eta_T$ grows faster than $\log n$.

\paragraph{Total cost.}
Apply \eqref{transfer} with $X=X_j$ and $Z=Z_j$ at each clipped stage, including $T$. On the good event the last remainder vanishes. The cost of the discarded events in expectation is $O(n^{-8}nL)=o(1)$. Using $\log(1/\eta_j)=(16B+8j)\log 2\le 16B+6j$, the spectral costs sum to at most
\[
 2.2 L\sqrt{\eta_0}\sum_{l\ge0}(16B+6l)16^{-l}+o(1)<.001.
\]
The thresholds sum to at most $.002$, proving both bounds.
\end{proof}

\subsubsection{The main score on reliable lines}
Let $a_\delta$ be one up to $\delta$, zero from $2\delta$ on, and linear between. Put the weight
\[
                 a_{2^{-60A}}(e_\ell)\,a_{2^{-30A}}(q_\ell)
\]
on each line and let $\Omega$ be the product of row and column weights. These weights are deterministic for now. By Lemma~\ref{lines}, on each axis at most $\beta n$ weights are below one, where $\beta=2^{-800A}$. For $\Omega\circ S(Y_0)$ the line-average variance is at most $2^{1-60A}$ by comparison to $H$, since the variance on a line is at most the mean of $|Y_0-H|^2$ there. Apply Lemma~\ref{clip} with $B=A$. For $j\ge1$ apply it to
$2^j\Omega\circ S(\Delta_j)$ with $B=A(j+1)$. The line-average variance is at most $2^{2j+2-60A-100A(j+1)}$ on every line since positive weight implies $q_\ell<2\cdot 2^{-30A}$ and hence $q_\ell^2<2^{2-60A}$. Equation~\eqref{lip} gives both remaining hypotheses, including the scaling. By subadditivity and $\sum_{j\ge1}2^{-j}=1$,
\begin{equation}\label{maincost}
       \E\cH(-\Omega\circ S(\mathring Y_J))<.008.
\end{equation}
Although the last truncation level grows, this estimate has constant cost.

\subsubsection{A fixed fallback on the discarded lines}
At each entry add independent uniform noise on $[-a,a]$ to $X/q$, where $a^2=3(1-(1-q)/q)$. Call the result $D_0$. Its gauged entries have mean one and variance exactly one. The new component is symmetric and has a Lipschitz Gaussian representation. Let $D$ be $D_0$ projected to operator norm $100\sqrt n$. This changes nothing except with exponentially small probability. Indeed the centered entries are independent, bounded by $5$, and Hoeffding on two $1/4$-nets of size $9^n$ gives the claim with room. Use
\[
 P(z)=\frac{11259z-11382z^3+4503z^5-785z^7+49z^9}{1351},\qquad
 Y=.72D+.28 P[D],\qquad E=\mathring Y ,
\]
where $z^{2l+1}$ acts as $D(D^\top D/n)^l$. This $Y$ has fixed Gaussian Lipschitz cost $L_f$ and deterministic Frobenius bound $C_f n$. Take $D_*$ in the definition of $A$ in \eqref{lip} large enough to dominate these fixed costs on the logarithmic scale.

\begin{lemma}\label{cov}
We have $\norm{\E Y-H}_F=O(n^{1/4})$, and in operator norm
\[
  \frac{\E EE^\top}{n}=V I+o(1),\qquad
  \frac{\E E^\top E}{n}=V I+o(1),\qquad
  \frac{\E E U^\top E}{n}=\kappa U+o(1),
\]
where
\[
 V=\frac{92821}{120625},\qquad \kappa=-\frac{8807798}{23280625},\qquad
                 \frac{(V-\kappa)^2}{-4\kappa}<.934^2.
\]
\end{lemma}
\begin{proof}
One can drop the projection for moments because failure is exponentially rare and raw sizes are polynomial. Use the matrix word rule of Part C at variance one. In the coordinates with $H$ as unit, $D_0$ acts as $1+x_+$ with a positive primitive of squared length one. To evaluate a word, $x_\pm$ prepends its sign and also deletes the initial opposite sign when present. For the alternating powers in $P$ the constant is one after summation, the positive singleton coefficient is zero and the negative singleton coefficient is $-1$. The centered coefficients have squared sum $4327/1351$ and inner product with their reversed, sign-interchanged vector $578950/1825201$. Combining with $.72D_0$ gives the displayed $V,\kappa$. The script \texttt{check.py} performs these finite word calculations exactly.

To promote the trace calculation to operator estimates, use Theorem~\ref{mom} on $Y$ and on the three raw products
\[
 (Y-H)(Y-H)^\top H/n,\quad H(Y-H)^\top(Y-H)/n,\quad
               (Y-H)H^\top(Y-H)/n .
\]
Their signed empirical means are exactly the normalized traces giving $V,V,\kappa$ in the limit. They use only the one bounded primitive and $H$, so the ideal word comparison in Section~\ref{raw} applies. For each product the expected physical matrix differs from the indicated constant times $H$ by $O(n^{1/4})$ in Frobenius norm. Divide by $\sqrt n$ and remove the exterior orthogonal factor where appropriate. Replacing $H$ by $\E Y$ in the centering changes the scaled expectations by $O(n^{-1/2})$ in operator norm by the first estimate.
\end{proof}

\begin{lemma}\label{fall}
For sufficiently large fixed $t$ and then sufficiently large $n$,
$\E\cH(-(\one-\Omega)\circ S(E))<.955$.
\end{lemma}
\begin{proof}
Put $P_0,P_1$ equal to the diagonal matrices of one minus the row and column weights respectively, and $P_2=UP_1U^\top$. Set
\[
 T=(P_0 E U^\top+U P_1 E^\top)/\sqrt n .
\]
Apply the transfer with no first clip, taking $X=Z=-(\one-\Omega)\circ S(E)$. The first spectral cost is at most
$\norm{T+T^\top}_{\op}+2\norm{P_0 E P_1}_{\op}/\sqrt n$ by expanding the union weight. The transformed remainder has expected cost below $.004$ by Lemma~\ref{clip}, second assertion, with $B=A$, since its pre-transform support fraction is at most $2\beta$. By Lemma~\ref{cov},
\[
 \E TT^\top=V(P_0^2+P_2^2)+\kappa(P_0P_2+P_2P_0)+o_{\op}(1)
 \preceq (V-\kappa)(P_0+P_2)+\kappa(P_0+P_2)^2+o(1)I .
\]
Both matrices are positive contractions. The scalar quadratic is at most $.934^2$ on the whole real line.

Let $\Pi$ be projection onto the sum of their ranges, of dimension at most $2\beta n$. For each unit $z$ there, $\E\norm{T^\top z}\le .934+o(1)$, with Lipschitz cost at most $2L_f/\sqrt n$. A $.005$-net gives $\norm T_{\op}\le(.934+.002)/.995$ with exponentially small failure. On $1/4$-nets, centered bilinear tests give $\norm{\Pi T\Pi}_{\op}\le.001$ and $\norm{P_0 E P_1}_{\op}/\sqrt n\le.001$, using coordinate supports for the latter. For example take $t$ so large that $4\beta\log401<.0004^2/(8L_f^2)$. The range of $T$ lies in the range of $\Pi$, so the off-diagonal blocks of $T+T^\top$ together have norm at most $\norm T_{\op}$, and the remaining block costs at most $.002$. Polynomial ranges make excluded events negligible. The total is bounded by $(.934+.002)/.995+.004+.004+o(1)<.955$.
\end{proof}

\paragraph{Margin.}
Take the physical score $C=\Omega\circ Y_J+(\one-\Omega)\circ Y$. The estimate \eqref{bias} for $Y_J$ and Lemma~\ref{cov} imply $\norm{\E C-H}_F=O_t(n^{1/4})$. Its entire bias costs $O_t(n^{-1/4})$ by the direction bound. Using \eqref{maincost} and Lemma~\ref{fall},
\[
                 \E\cH(-S(C))\le-1+.008+.955+o(1).
\]
The functional on Gaussian inputs costs at most $(2+\log n)^{O_t(1)}/\sqrt n$. The expectation is at most $-.037+o(1)$. Gaussian concentration therefore gives, except on an event of probability smaller than every inverse polynomial,
\begin{equation}\label{gap}
               \ip C{H-M}\ge .025\norm{H-M}_1\qquad(M\in\cK).
\end{equation}

\subsection{Implementation, unknown rates and counts}\label{implementation}
\paragraph{Two splits.}
Splitting one observation into an estimation part and a validation part is the idea of data fission~\cite{fission} and data thinning~\cite{thinning}. For a Bernoulli observation, Leiner et al.~\cite[Proposition~10]{fission} release a randomly flipped copy and then the observation itself, and data thinning does not apply~\cite[Remark~5]{thinning}. We route one sign to one of two destinations, supplying a fresh fair sign to the other. We will use conditional independence across cells.

Initially suppose the flip law is independent, with true sign correlation $\nu\ge1-2r_0$. Use a dyadic $\rho$ of order $1/\log(n+2)$, for example the reciprocal of the least power of two at least $\lceil\log_2(n+2)\rceil$. At each cell pass its sign to training and an independent fair sign to validation, interchanging the two destinations with probability $\rho$. Hide the selector. Save the first validation signs, never using them in candidate generation. For each $l=0,\ldots,n^2$ multiply the first training signs by independent signs of mean $l/n^2$, then split once more in the same way to get $T_1,V_1$. Use $T_1$ as reports for the core. All randomizations use independent cells.

For all large orders the grid point nearest $\theta/((1-\rho)^2\nu)$ is available. In that designated trial the correlation entering the second split is $\nu'=\theta/(1-\rho)+O(n^{-2})$, and the correlation of $T_1$ is $\theta+O(n^{-2})$. Its entire product likelihood ratio relative to the fixed core is bounded by $(1+C_\theta/n^2)^{n^2}=O_\theta(1)$. All small failure estimates for training and its private randomizations therefore transfer with the same fixed-core deterministic weights. No rate of convergence in a varying channel is needed.

\paragraph{Observable weights.}
Compute $Q_\ell$ directly. Estimate $e_\ell$ by the line average of $Y_0^{\circ2}+\one-2Y_0\circ Z_{\rm obs}$, where
\[
       Z_{\rm obs}=\theta T_1+
             (1-\theta^2)\frac{V_1}{\rho\,\theta/(1-\rho)} .
\]
Indeed at a cell with true sign $h$ the conditional mean of the validation sign given training sign $u$ is $\rho\nu'h/(1+(1-\rho)\nu'hu)$, by the split probabilities. Thus the conditional mean of the displayed estimate of a sign is $h+O(n^{-2})$, uniformly. The cells are conditionally independent given training and the private randomness, with magnitude $O_\theta(\log n)$. Conditional Hoeffding makes the line estimates close to the realized losses. Those losses concentrate at their fixed-core expectations by Gaussian concentration and the likelihood bound, since \eqref{lip} makes each line loss $O_t(n^{-1/2})$-Lipschitz. Together with Lemma~\ref{lines} the errors are $O_t(n^{-1/8})$ simultaneously outside superpolynomially small failure. The ramps have fixed slopes. By \eqref{lip} and the fixed Lipschitz cost and bounded entry means of the fallback, the maximum score perturbation is $o(1)$, as the fallback maximum is $O_t(\log n)$ on such events. Use the actual computed weights throughout the score.

\paragraph{Optimization and selection.}
Cap the final coefficients at $n^2$ in absolute value, eventually inactive in the designated trial on the preceding events. Maximize the score pairing on $\cK$ to additive error $.0002$ with feasible rational output.

For the polynomial bit-time claim, minimize $-\ip CA$ using the rational semidefinite lift
\[
 \mathcal X(A)=\operatorname{diag}\left(
       \begin{pmatrix}nI&A\\A^\top&I\end{pmatrix},
       (1+A_{ij})_{ij},(1-A_{ij})_{ij}\right)\succeq 0 ,
\]
where the scalar entries are individual diagonal blocks. The first block implements the operator constraint by the Schur complement. This affine subspace is specified by polynomially many rational equalities. The rational point $\mathcal X(0)$ is positive definite. Distances in the lift are twice the original Frobenius distances, so in the affine subspace an inner radius of one and an outer radius of $2n$ about this point suffice. Each upper-triangular coordinate other than one free copy of each $A_{ij}$ can be defined by one independent equality. The rational cost matrix $-(\mathcal X(C)-\mathcal X(0))/4$ gives the desired objective by the polarization identity. Capping bounds the objective range by $2n^4$. With relative range tolerance $.0001/n^4$, the rational SDP theorem of de Klerk and Vallentin~\cite[Theorem 7.1]{dkv} gives a feasible rational point in polynomial bit time with the required additive error.

Even after reducing \eqref{gap} to $.01$, the absolute entry errors sum to at most $.02$. Round by sign and keep only sign Hadamards, verifying the identities exactly. Select a retained candidate of maximum agreement with the first validation signs, defaulting arbitrarily if necessary. Conditional on first training signs and downstream randomness, these validation signs are independent with signed means at least $\rho\nu/2$. If a different Hadamard matrix disagrees on $m$ cells, its normalized direction has Frobenius norm $1/\sqrt m$. Lemma~\ref{geom} gives $m\ge n/3$. Apply Hoeffding on the disagreement set of each competitor. Conditional on a list containing $H$, the error probability is at most the list length times $\exp(-n\rho^2\nu^2/24)$.

\paragraph{Bit costs.}
For a fixed prescription take a dyadic mesh at most $n^{-100}$ for uniforms and scalar rounding. Mixture and sign decisions can be coupled to the ideal ones by common uniforms with probability of any mismatch $O_t(n^{-80})$ even across the grid. On agreement entry errors are $O_t(n^{-100})$, using bisection for square roots. Round after each rational polynomial gate, first using exact arithmetic. All levels are evaluated separately. Their radii and derivative bounds are polylogarithmic and their depths are fixed. Each input to singular clipping has operator norm below $n^3$ eventually, even allowing small rounding errors, by the scalar caps and input bounds. On $[-n^3,n^3]$ use the Bernstein polynomial for the odd clipping function on the symmetric dilation. Choose the sampled values in opposite pairs so that the polynomial is odd. After affine rescaling, its value is the mean of the sampled clipping function at a binomial grid point. The function is $1$-Lipschitz and the grid point has standard deviation at most $n^3$ divided by the square root of the degree. Degree $n^{100}$ gives scalar error at most $n^{-47}$ by the binomial variance bound. Dyadic odd samples to precision $n^{-100}$ suffice. Exact rational evaluation before rounding costs polynomially many bit operations by common denominators. The Frobenius error per projection is $O(n^{-46})$. Propagation through the clipped polynomials on slightly enlarged intervals costs polylogarithmic factors only. This is also true for the weighted direct sums, norms, line losses and interpolations. Thus the numerical errors cost $o(1)$ in maximum score in the designated trial.

For one algorithm independent of $r_0$, use the common first split above. Enumerate finite binary descriptions of rational channels, polynomial lists and integer parameters $t,A$ and the exponent defining $J$ in length order, trying at most the first $n$ descriptions with the entire grid. Only fixed descriptions eventually need succeed. One explicit way to ensure a common polynomial time bound is to skip lists of more than $n$ terms or gates, powers above $n$, parameters or rational bit lengths above $n$, and levels $J>n$. Encode exponents literally or check them before expansion. Use the prescribed fixed meshes, rounding at each gate. Guard numerical magnitudes before projections as above and skip any trial exceeding $n^{300}$ bits in any rational arithmetic operand before optimization. Every fixed valid prescription eventually fits in the designated trial. Indeed the rounded gate inputs have $O_t(\log n)$ bits, and powers in one Bernstein evaluation with common denominators require $O_t(n^{100}\log n)$ bits. Polynomial gates of fixed degree use $O_t(\log n)$ bits before rounding. Weighted sums use only $O_t(\log n)$ bits with the common mesh, or $O_t((\log n)^2)$ with separate denominators. Cap and round the score before the common polynomial-time optimization. Invalid descriptions or failed checks can be discarded. All lists use only first training data and private randomness, so validation still applies to at most $n(n^2+1)$ candidates. This is an existence construction, with no useful assertion about feasible computational scale.

The independent-model failure probability is $O_{r_0}(n^{-6})$ uniformly. For a prescribed count $k\le r_0n^2$, the independent law at probability $k/n^2$ has mass at least $1/(n^2+1)$ at its mode $k$. Conditioning yields the uniform-count assertion and proves Theorem~\ref{thm:main}.

%% file: hadamard-matrix-recovery-v1.0.0/adaptive.tex
\paperpart{G}{Lower bounds for adaptive erasure scores of growing degree}
Theorem~\ref{thm:risk} optimizes over fixed estimators after passing to the limit. Here we take the infimum on the realized data, allow the degree to grow and permit separate row and column coefficients in the final estimate. We work with uncapped polynomials. The proof uses the two products of Part C and the square expansion in Part S.

\subsection{Model and bounds}
Fix $H\in\mathcal H_n$ and write $S(X)=H\circ X$, $U=H/\sqrt n$ and $\norm X_{\av}=\norm X_F/n$.

Observe $X=O\circ H$ under independent Bernoulli sampling of density $p$ or uniform sampling of $\lfloor pn^2\rfloor$ entries. The following degree counts leaves in an expanded expression.
\begin{itemize}
\item Start with $X$ of degree one. A linear combination uses the maximum degree of its terms. Restricting to observations or erasures adds one.
\item An entrywise odd product or a normalized alternating odd product $X_1X_2^\top X_3\cdots X_{2l}^\top X_{2l+1}/n^l$ uses the sum of the degrees. Inputs may be reused. These are raw products with no truncations.
\item In the final output one may sum scores $T$ of degree at most $d$ with coefficients $u_{T,i}+v_{T,j}$ at cell $ij$. In particular arbitrary row fits and arbitrary column fits are allowed together. These spatial coefficients are only allowed at readout.
\end{itemize}
All scalar weights, programs and readout coefficients may depend arbitrarily on the data, with no magnitude bounds. The lower bounds even allow oracle choice. A final sign decision uses one global sign on ties and fills observations correctly. We do not cover arbitrary internal spatial coefficients, general tensor contractions, the SDP, or general algorithms for recovery.

\begin{theorem}[Adaptive polynomial scores]\label{lower}
Let $p\ge(\log n)^{-K}$ for fixed $K>0$, $p\le p_*$, where $.42480\le p_*\le .42499$ is the threshold in Theorem~\ref{thm:risk}. With probability tending to one uniformly in $H$ and such $p$, the following assertions hold simultaneously over the indicated class.
\begin{enumerate}
\item For $d=o(\log n/\log\log n)$, every output has squared error per cell at least $D(p)-O(n^{-c})$ for some absolute $c>0$, with the variational $D$ of Part D. For $p\le .42480$ this gives $.36976366-o(1)$. If $p\to0$ and $d\ge4$, the infimum on the realized data is
\[
                    1-p-p^3+O(p^4).
\]
\item For $1\le d=o(\log n/(\log\log n)^2)$, every sign decision makes errors on at least $\exp(-C d)n^2$ cells for an absolute constant $C$. In particular no exact sign recovery is possible in this class, even along a growing list of trials on the same data.
\end{enumerate}
\end{theorem}
In the second assertion the fraction can tend to zero. For example, when $d=o(\log\log n)$ the lower bound exceeds $(\log n)^{-A}$ for any fixed $A>0$ eventually. The claim concerns direct sign decisions and does not rule out subsequent error correction. In the first assertion a bound on squared loss alone would say little about scores whose magnitudes tend to zero.

\subsection{Simultaneous control of polynomial features}\label{uniform}
Work in the sign gauge for entry products. Use the raw realization of the word labels of Parts T, C and B, specified here to make arbitrary coefficient choices legitimate. The primitive is $\xi=(O-p)/\sqrt{p(1-p)}$ in the gauge. The unit is $H$ physically. A positive letter is the primitive or a normalized Hermite product of matrix words of type A, with optionally one primitive, having at least two factors counting multiplicities. Type A consists of oriented strings of positive letters of length at least two, and negative singletons. The formal entry law has independent standard normals for the A coordinates and an independent copy of $\xi$. A label's weight is its total primitive leaf count. The unit has weight zero.

\paragraph{Exact realization.}
Use the two unital products on physical arrays
\[
          P\bullet Q=H\circ P\circ Q,\qquad
          P\star Q=PH^\top Q/n,\qquad P^*=HP^\top H/n .
\]
The star product and adjoint are ordinary multiplication and transposition in $U^\top P/\sqrt n$ coordinates. Define a scalar Hermite label by literally evaluating the normalized Hermites on its A children using the entry gauge. Define a matrix string $aw$ by multiplying the oriented letter $a$ by the realization of $w$ using $\star$, then subtracting the realization of the tail of $w$ if $w$ starts with the opposite orientation of that same letter. Negative letters use $*$. This recursion is well founded by leaf count and string length.

These definitions give \emph{exact} polynomial identities at finite order. The mask in the gauge is $p+\sqrt{p(1-p)}\,\xi$, so its branch selectors use at most one leaf. The scalar identities use the two-point relation for $\xi$ and ordinary Hermite multiplication. The string recursion expands as the sum over disjoint adjacent opposite pairs of matching letters deleted in the original string, with sign $(-1)$ per pair and the surviving letters multiplied in order. This follows by deciding whether the first letter is deleted. Hence the adjoint reverses and changes orientations. Prepending a letter obeys the word rule by construction, and repeated prepending suffices since every string is a polynomial in letters. Ordinary alternating products use $\star$ with adjoints in the even positions. Thus every program score is exactly a combination of raw labels of weight at most its degree, with precisely its formal coefficients. Identically zero formal combinations cannot hide finite-order signals. Orthogonality of the resulting features is only approximate.

\paragraph{Quantitative consequence of the square proof.}
For a fixed monomial of ordinary physical gates with at most $k$ occurrences of normalized cubic products and bounded primitive inputs, each leaf-cumulant term in Part S is a pinned diagram $f$. With its scalar coefficient omitted, Proposition~\ref{prop:diagram} and Corollary~\ref{cor:one} give
\begin{equation}\label{diagram}
   |f|\le1,\qquad f=a\one+E_f,\qquad |a|\le1,\qquad
                       \norm{E_f}_F\le C_0^{k+1} n^{1/4}.
\end{equation}
Indeed Corollary~\ref{cor:one} gives the last bound with $C_0=1$ and $a\in\{0,1\}$. The first bound in \eqref{diagram} also holds for any diagram with the connectivity conditions of Part~S, pinned at any one of its corners. In particular its unrestricted sum, still paying $n^{-1}$ for each square, is at most $n^2$ in absolute value.

For any product of a bounded number of gauged raw labels of total weight $L$ (also allowing a single mask selector), the error and moment estimates below incur factors at most
\[
            \exp\{O((L+1)\log((L+2)/p))\}.
\]
Here and below constants can depend on each fixed moment order. To see this, ordered rooted trees with bounded choices of orientation and type encode the labels. Every internal node has at least two children except negative singletons, which cannot be stacked without intervening branching. Thus there are $C^{L+1}$ labels through weight $L$. In a full expansion each matrix node uses at most its arity many cubic products and adjoints up to a constant, and the disjoint-pair formula has at most $2^{\rm arity}$ terms. Scalar Hermite coefficients count signed partial pairings, with normalization at most one. Their combined absolute mass over the tree is at most $(C(L+1))^{C(L+1)}$. No branch duplicates a child. Products in the gauge use extra copies of $H$ only. Finally a partition of the leaves enforces whole-cell equalities. The number of partitions, and the absolute coefficient sums of the moment--cumulant formulas, have the same bound, with the additional factor $(C/p)^{O(L+1)}$ from the inputs. The constant in \eqref{diagram} has the required size as well. The centered primitive costs at most $1/\sqrt{p(1-p)}$, which is $O(1/\sqrt p)$ here.

Thus for every such entry test its mean equals the formal one up to a Frobenius error bounded by the stated factor times $n^{1/4}$. We identify the constant separately for each finite list and $p$. Freeze the expression and the density, then send an auxiliary order to infinity as in Part V, Section~\ref{raw}, using the ideal rules of Part C and the raw subpower norms. Section~\ref{raw} writes out the single-input steps; the same telescoping between raw and ideal inputs applies to each fixed product of labels here, with the general rules of Part C. This identifies the diagram constant exactly for each choice. The quantitative error comes only from \eqref{diagram}. No uniform convergence rate in the ideal comparison is needed.

\begin{lemma}\label{op}
Let $1\le L=o(\log n/\log\log n)$. Simultaneously for all products of at most four raw gauged labels through weight $L$ and either mask branch, the test array $F$ of those values satisfies
\[
                 \norm{F-\mu\one}_{\op}/n\le n^{-1/7}
\]
with failure probability $O(n^{-3})$ in the independent model. Here $\mu$ is the formal expectation including the branch indicator.
\end{lemma}
\begin{proof}
Write $A=F-\E F$. We prove for each fixed positive integer $m$
\[
            \E\left[\left(n^{-4}\tr\big((AA^\top)^2\big)\right)^m\right]\le n^{-m+o(1)},
\]
where the trace is of the squared Gram matrix and the expectation is of the $m$th power. Expand this as $m$ four-cycles with distinct formal row and column variables for each cycle, averaging all $4m$ variables independently. Numerical coincidences are allowed. Expand each centered monomial product by multiplier cumulants. Connect occurrence positions if a block meets both positions. Every isolated position cancels by centering, by inclusion-exclusion over positions at which the mean was taken. In each remaining component the product of square diagrams is connected by the whole-corner identifications of these blocks. Initially take a separate pinned corner for each occurrence, evaluating it at the prescribed arguments of its position. Internal summation labels are separate before the block equalities.

Let a component occupy $b\ge2$ positions involving $v$ of the formal variables on the cycles. Write $K$ for its kernel on these $v$ arguments, including any equality indicators and the square normalizations, omitting scalar cumulants. Then
\[
                            \Eav |K|^2\le n^{2-v}.
\]
Start with the \emph{sum} of squares over the $v$ arguments. Relax the repeated cycle arguments to separate pairs for all $b$ positions. This can only increase the sum, since it adds squares of real numbers. Keep every equality required by the cumulant blocks inside the kernel. The enlarged sum is a connected unrestricted diagram obtained by gluing two copies along all their corresponding marked corners. These are exclusively whole-corner identifications, so the connected-link property holds. Each equality indicator just restricts the summation, with no multiplicity for arguments that are thereby identified. Apply the $n^2$ bound above and divide by $n^v$. Relaxing the arguments before gluing avoids an unsupported connectivity assumption at a shared row alone.

Every cycle variable occurs in at most two component kernels. Cauchy--Schwarz in each variable bounds the average absolute product by the product of the normalized $L^2$ norms. Indeed replace each of the at most two factors by its root mean square in that variable and continue. A subset of $b$ edges of disjoint four-cycles uses at least $b$ vertices and uses at least $b+1$ unless it consists of complete cycles. Thus $v-2\ge b/2$ in all cases with $b\ge2$. Multiplying gives a saving of $n^{-m}$ as claimed, with $n^{o(1)}$ total coefficient cost. Apply Markov's inequality with $m=14$ to the fourth power of the normalized operator norm, using the trace bound. Take a union bound over $n^{o(1)}$ tests and add the mean error from \eqref{diagram}.
\end{proof}

Conditioning at the binomial mode $\lfloor pn^2\rfloor$ or an adjacent integer multiplies failure probabilities by a factor $O(n^2)$, uniformly in the stated range. Indeed the mode has mass at least $1/(n^2+1)$ and the adjacent ratio tends uniformly to one if needed. The lemma therefore also supplies events of probability tending to one for the uniform model.

\paragraph{Consequences for lines.}
All uses below are simultaneous on the event of Lemma~\ref{op}. A matrix error of normalized operator norm $n^{-1/7}$ has row means and column means of root mean square at most $n^{-1/7}$. Discard the rows and columns with any such discrepancy above $n^{-1/20}$. The discarded fraction on either side is at most $n^{-1/6}$ eventually by the union bound. We may also use tests expanded with $n^{o(1)}$ coefficient mass in this basis, losing factors $n^{o(1)}$. For degree $d$ features, fourth moments on the remaining lines are also at most $n^{o(1)}$. Restricting first and second moments to the rectangle of retained lines therefore introduces at most $n^{-1/12+o(1)}$ further error by Cauchy--Schwarz. The spectral discrepancy of any first or second moment matrix persists on any subrectangle with at least half the lines on each side by compression. In particular the global average of any such test on such a rectangle differs from its formal mean by $n^{-1/7+o(1)}$.

\subsection{Squared loss and the sparse limit}\label{g-loss}
Use the joint raw label coordinates of weight through $d$, including the unit. By the exact realization, the vector of coefficients of the gauged error at cell $ij$ is $c_{ij}=u_i+v_j$, subtracting the unit in one summand. Every $c_{ij}$ is a formal observable minus the unit. Thus $\norm{c_{ij}}^2\ge D(p)$ by the two-span argument of Parts B and D. This is a statement about any one finite formal expression and applies at each $n,p$. Coefficients varying across the final output need not be observables when viewed together.

On the retained rectangle choose the additive decomposition with $v$ averaging to zero by shifting the two summands by opposite constants. Let $F_{ij}$ denote the vector of gauged features there, so
\[
 \Eav_{ij}(c_{ij}\cdot F_{ij})^2
  =\Eav_{ij}\norm{c_{ij}}^2+
       O(n^{-1/25})(\Eav_i\norm{u_i}^2+\Eav_j\norm{v_j}^2).
\]
Indeed the pure terms use the row and column second moment matrices, close to identity by the line estimates. In the mixed term use the operator discrepancy for each pair of coordinates on the rectangle, then Cauchy--Schwarz over the $n^{o(1)}$ labels. The parenthesis equals the mean squared coefficient norm by the centering of $v$. Dropping the loss outside the rectangle proves the first lower bound. A score with explicitly overwritten observations costs at most one extra degree.

\subsubsection{Why one cubic captures the leading improvement}
Here $p\to0$. We derive the asymptotic form of the barrier, including its leading coefficient. Write $e(v),s(v)$ for the limiting spectral projection error and the constrained outgoing variance of Part F. Put $a(v)=1/s(v)=1/e(v)-1-1/v$. In the notation of that spectral calculation, for $v>1$ the signed spectral variable $t$ satisfies
\[
   t=(u-1)\lambda,\qquad \lambda^2=1-v/u,\qquad v\le u\le v+4 .
\]
Expectations here are under its spectral law. We have $\E t^2=v+1$, $\E t\lambda=1$, $\E\lambda^2=1-e(v)$. Hence
\begin{align*}
 1-e(v)-1/(v+1)
 &=\E\left(\lambda-t/(v+1)\right)^2\\
 &=v^{-3}\E\left[x^2(2-x^2)^2\right]+O(v^{-4}),\qquad x=t/\sqrt v.
\end{align*}
Indeed $x$ is bounded, $x^2=(u-v)(u-1)^2/(uv)=u-v+O(1/v)$, and the difference of reciprocals is $(v+2-u)/((u-1)(v+1))$. The alternating moment recurrence gives $\E x^{2j}=1,2,5$ respectively up to $O(1/v)$ for $j=1,2,3$. These are the leading coefficients of the even moments, by the noncrossing pair recurrence. The combination is $4-8+5=1$, so
\[
         e(v)=1-\frac1{1+v}-v^{-3}+O(v^{-4}),\qquad
         a(v)=v^{-3}+O(v^{-4}).
\]

Take $q=p+4p^4$ and $v=(1-q)/q$. At precision $a=a(v)$ the scalar Bayes error $M$ on the missing branch satisfies $M=1-\E\tanh^2(a+\sqrt a G)$, so $M\ge 1-a-a^2$ by $|\tanh z|\le |z|$ applied to $a+\sqrt a G$. Now
\[
 (1-p)M-e(v)\ \ge\
 (1-p)(1-a-a^2)-\frac{1-q}{1+(1-q)a}
 =3p^4+O(p^5)>0 .
\]
This is the barrier test of Part F, giving $D(p)\ge e(v)=1-p-p^3+O(p^4)$.

For attainment set $B=X/p$, $v_0=(1-p)/p$, $Z=2(1+v_0)B-BB^\top B/n$. On observed cells keep $X$, and elsewhere use $Z/(1+s_1)$, with $s_1=v_0+3v_0^2+v_0^3$. The formal gauged law of $Z$ is $1+\sqrt{s_1}G$ independent of the mask by Part R. The restriction to the missing branch adds one to the degree, giving total degree four. Since $p^3(1+s_1)=1-2p^2+2p^3$, the formal error is
\[
  \frac{(1-p)s_1}{1+s_1}
   =1-p-\frac{(1-p)p^3}{1-2p^2+2p^3}
   =1-p-p^3+O(p^4).
\]
 Lemma~\ref{op} transfers this fixed-degree calculation to the realized average with polynomially small error since the coefficients grow at most polylogarithmically. This proves the squared-error assertions.

\subsection{Rounding with no prescribed score scale}\label{sign}
On missing cells consider the vector space of restrictions of all formal program scores of degree through $d$. This space uses the scalar representation, so its members are polynomials $P(Z)$ in independent standard normals $Z_\alpha$ indexed by type A labels of weight $w_\alpha\le d$. The weighted degree is at most $d$, since scalar Hermites count multiplicities and the primitive specializes to a constant. Choose an orthonormal basis $P_1,\ldots,P_h$ for this space under the standard Gaussian law. Its dimension is at most $C^d$. The identically zero space is allowed. By the exact realization, evaluating at the actual raw gauged A features $Z_{ij}$ gives the score restrictions exactly. Write $F_{ij}=(P_b(Z_{ij}))_{b=1}^h$ on missing cells and zero elsewhere. Outside the formal calculation $Z_{ij}$ denotes actual features, with no assumption of normality.

\paragraph{A common center.}
There is a vector $a$ with $\norm a\le B_0$ for an absolute $B_0$ such that
\begin{equation}\label{odd}
                 P(-a+z)=-P(-a-z)
\end{equation}
for all members of this space. To see this, run a finite list spanning the space through the two-span construction of Parts B and D. All missing scores are odd polynomials of the common pure A generators $m_l+b_l\cdot Z$. If cancellations in substitution require extra coordinates, first work in their full finite space. At $p_*$ use a barrier variance from the endpoint attainment in Part F. The same variance is a barrier at every smaller $p$ by monotonicity of the missing-branch error formula. Write $s_*>0$ for the corresponding lower bound on the pure A variance at mean one. Then
\[
               |\textstyle\sum_l t_l m_l|
                  \le s_*^{-1/2}\norm{\textstyle\sum_l t_l b_l}
\]
for every linear combination. Represent this functional by an inner product with $a$ of norm at most $B_0=s_*^{-1/2}$. Substituting $Z=-a+z$ gives \eqref{odd}. Projecting $a$ to the coordinates actually used preserves that identity. The center is for the entire span, independently of any subsequent fitting.

\subsubsection{A positive polynomial translation}
\begin{lemma}\label{tilt}
For independent normals $Z$ with the weights above there is a positive polynomial $W$ of weighted degree $O(d\log(2d))$ such that for every polynomial $P$ of weighted degree at most $d$,
\[
    \E W(Z)P(Z)=\E P(Z-a),\qquad
    W(z)\ge e^{-C d}\quad\text{for all real }z,\qquad
    \norm W_{L^8}\le e^{C d}.
\]
Constants may depend on $B_0$ only.
\end{lemma}
\begin{proof}
First take one normal $G$, displacement $b$ with $|b|\le B_0$, and ordinary degree $k\ge1$. The exact density ratio is $T(x)=\exp(-bx-b^2/2)$. Take an even $M$ between $C_1 k$ and $C_1 k+2$, with $C_1$ sufficiently large. Let $R(x)=e^{-b^2/2}\sum_{l=0}^M(-bx)^l/l!$. Add to $R$ the orthogonal projection $D$ of $T-R$ on degrees through $k$. This enforces all the required moment identities.

We give uniform bounds to verify positivity even far in the tails. Taylor's remainder, Cauchy--Schwarz and the Gaussian moments give
\[
 \norm{T-R}_{L^2}\le
 \frac{|b|^{M+1}\norm{e^{|bG|}}_4\norm{G}_{4M+4}^{M+1}}{(M+1)!}
 \le (C_2 |b|/\sqrt M)^{M+1}.
\]
Normalized Hermites through $k$ are bounded at $x$ by $(C_3(1+|x|))^k$ by the coefficient formula, or by $\mathrm{He}_j(x)=\E(x+\mathrm i G)^j$ and the factorial denominator. With $z=|bx|$ this gives
\[
             |D(x)|\le(C_4/\sqrt M)^M(1+z)^k.
\]
The factor $|b|^{M+1}$ absorbs the division by $|b|^k$, and $b=0$ needs no correction. For $z\le M$, $R\ge e^{-B_0^2/2-M}$ by even Taylor truncation. For $z>M$ it is at least $c_{B_0}(z/2)^M/M!$, and the ratio $(1+z)^k/(z/2)^M$ decreases in $z$ there, so the case $z=M$ is the worst. For the negative argument use
$\sum_{l=0}^M(-z)^l/l!=e^{-z}+\int_0^z e^{-s}(z-s)^M\,ds/M!$
and restrict to $s\le1$. For the positive argument retain the last term. In both ranges $|D|\le R/2$ by taking $C_1$ large, since $(C_5/\sqrt M)^M(1+M)^k$ beats every fixed exponential in $M$ for $k\le M/C_1$ and $C_1>4$. Thus $R+D\ge e^{-C_6 k}$. The $L^8$ bound follows from $|R|\le e^{|bG|}$ and the same correction estimate using $\norm{1+|bG|}_{8k}=O_{B_0}(\sqrt k)$.

Group coordinates by $2^j\le w_\alpha<2^{j+1}$. Within each group rotate its displacement to a single axis, and use the one-dimensional construction with $k_j=\lfloor d/2^j\rfloor$ there, using one if the displacement is zero. Multiply these independent factors. The ordinary degree of the tests within each group is at most $k_j$ and remains so after rotation. Conditioning on the other variables proves the translation identity successively. The weight cost is $\sum_j O(2^{j+1}k_j)=O(d\log(2d))$ and $\sum_j k_j\le2d$ proves the two bounds.
\end{proof}

\paragraph{What the estimates give on each line.}
Set $G_{ij}=W(Z_{ij})F_{ij}$. The formal expectation of $G$ is zero by \eqref{odd}. Its formal second moment matrix $M$ satisfies
\[
    e^{-C d} I\preceq M=(1-p)\E[W^2 P P^\top]\preceq e^{C d} I,
\]
where $P$ lists the basis polynomials. Its fourth moment of Euclidean length is at most $e^{Cd}$. For the latter bound, a normalized Hermite of degree $l$ has $L^8$ norm at most $C^l$ by the representation using $\mathrm iG$ above and the factorial bound. Independence, the $C^d$ possible Hermite terms, Cauchy--Schwarz and Lemma~\ref{tilt} give the assertion. The count of terms follows also from the label encoding, since any Hermite product is a label or the unit.

Each component of $G$ is a linear combination of raw gauged labels of weight $O(d\log(2d))$ with a missing-branch selector. Indeed expand $W P_b$ in normalized Hermites. Its formal $L^2$ norm bounds the coefficient vector and the number of labels is exponential in the weight bound. The coefficient mass is $n^{o(1)}$. This is why the second degree regime in Theorem~\ref{lower} suffices. On the good lines of Section~\ref{uniform}, for all sufficiently large $n$, with $R=e^{C_7 d}$ enlarged to be at least 10, we have
\begin{equation}\label{g-lines}
 \norm{\Eav G}\le n^{-1/30},\qquad
 \norm{\Eav GG^\top-M}_{\op}\le n^{-1/30},\qquad
                       \Eav\norm G^4\le R ,
\end{equation}
where the average runs over the entire line. Take $C_7$ large enough that $M\succeq 2I/R$. We also have the global operator discrepancies for each coordinate of $G$ and $GG^\top$ from its formal mean, at most $n^{1-1/8}$ eventually.

\subsubsection{Two fitted families of coefficients}
On any good line, for any unit $z$, let $Y=z\cdot G$ on the line. Then $\Eav |Y|\ge(\Eav Y^2)^{3/2}/(\Eav Y^4)^{1/2}\ge R^{-2}$. Since its average is negligible, $\Eav (-Y)_+\ge R^{-2}/3$. The contribution from $\norm G>R^3$ is at most $R^{-8}$. Consequently on at least $R^{-6}$ of the entire line,
\begin{equation}\label{many}
                    z\cdot G<-R^{-3},\qquad \norm G\le R^3 .
\end{equation}
These positions must be missing. These estimates are uniform in $z$.

Suppose a decision has total error fraction less than $R^{-100}$. Delete bad lines and lines with error fraction above $R^{-20}$. The discarded fraction on either side is below $2R^{-80}$ eventually. On the remaining rectangle the signed score multiplied by the positive weights on missing cells, and set to zero on observations, is
\[
                       T_{ij}=(u_i+v_j)\cdot G_{ij}.
\]
Center $v$ on the retained columns. If $\Eav_i\norm{u_i}+\Eav_j\norm{v_j}=0$ all missing scores on the rectangle are zero. A global sign tie cannot be correct on almost all those cells. Indeed the two signs of $H$ each occupy $1/2+O(n^{-1/2})$ of the grid by the operator bound, and deleting all observations costs at most $.425+o(1)$ of it with high probability. Otherwise rescale the summands by a common positive factor so that this sum is one.

No retained row can have $\norm{u_i}>R^{16}$. By \eqref{many} in its direction, at least $R^{-6}$ of the line would give negative projections of size greater than $R^{-3}\norm{u_i}$. Removing deleted columns and those with $\norm{v_j}>R^8$ still leaves more than $R^{-20}$ of the full line, since the latter fraction is at most $R^{-8}$. On these positions the perturbation is at most $R^{11}$ and the score stays strictly negative. This contradicts the retained line condition. Interchanging the roles gives $\norm{v_j}\le R^{16}$ as well.

On this rectangle the first two line moment bounds in \eqref{g-lines} now have errors $O(n^{-1/30}+R^{-39})$, by the fourth moment bound and the deleted fractions. In this estimate for the second moments one can center by $M$ before restricting, using $\norm M_{\op}\le 2\sqrt R$. Expand the global second moment as in Section~\ref{g-loss}, controlling the mixed term by the operator discrepancy on each coordinate pair. Thus
\[
  \Eav T^2\ge R^{-1}(\Eav_i\norm{u_i}^2+\Eav_j\norm{v_j}^2)
       \ge (2R)^{-1},\qquad \Eav T^4\le 32 R^{65}
\]
eventually. The first moment has the sharper bound
$|\Eav T|\le O(n^{-1/30}+R^{-59})$ by the normalized average summand norms and H\"older on deleted positions in \eqref{g-lines}. Hence $\Eav|T|\ge R^{-37}$ and $\Eav(-T)_+\ge R^{-38}$ for large enough $C_7$. H\"older gives a strictly negative fraction at least $(R^{-38}/(32 R^{65})^{1/4})^{4/3}>R^{-80}$ on the rectangle. Negatives are wrong irrespective of ties. This contradicts the assumed total error and proves Theorem~\ref{lower}.